\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools}
\pdfmapfile{+symbols.map}
\pdfmapfile{+euler.map}
\usepackage[margin=1in]{geometry}
\usepackage{booktabs,longtable,array,enumitem,microtype}
\usepackage[colorlinks=true,linkcolor=blue,citecolor=blue,urlcolor=blue]{hyperref}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}

\theoremstyle{definition}

\newtheorem{remark}[theorem]{Remark}

\newcommand{\OO}{\mathfrak o}
\newcommand{\p}{\mathfrak p}

\newcommand{\GL}{\operatorname{GL}}
\newcommand{\GSp}{\operatorname{GSp}}

\newcommand{\vol}{\operatorname{vol}}
\newcommand{\diag}{\operatorname{diag}}

\newcommand{\Swan}{\operatorname{Swan}}
\newcommand{\eps}{\varepsilon}
\newcommand{\C}{\mathbf C}
\newcommand{\Q}{\mathbf Q}

\newcommand{\1}{\mathbf 1}
\newcommand{\D}{\mathcal D}

\newcommand{\tr}{\operatorname{tr}}

\numberwithin{equation}{section}
\newcommand{\address}[1]{\def\authoraddress{#1}}
\newcommand{\email}[1]{\def\authoremail{#1}}
\title{Quasi-paramodular forms for \(\GSp_4\):\\
a newform theorem and a normalized seesaw comparison}
\author{Ramin Takloo-Bighash}
\address{Department of Mathematics, Statistics, and Computer Science, University of Illinois at Chicago, Chicago, IL 60607, USA}
\email{rtakloo@uic.edu}
\hypersetup{pdfauthor={Ramin Takloo-Bighash}}
\date{}
\begin{document}
\maketitle
\begin{abstract}
This paper gives a correct proof of Okazaki's \cite[Main Theorem]{Oka} minimal-level and
multiplicity-one assertions for quasi-paramodular newforms of
irreducible generic representations of
$\operatorname{GSp}_4(F)$, with arbitrary smooth central character.
The original proof has errors in its character projection, Hecke
representatives, and theta-transfer formulas. Our proof follows
Roberts--Schmidt \cite{RS} and Okazaki \cite{Oka}, replaces the restriction-kernel
argument using R\"osner--Weissauer, and removes unitarity from the Hecke
argument by a finite-dimensional operator identity. A split-theta
construction and a compact section in a Klingen-induced model
cover the nontrivial spin factors; the latter is essential for the
special-block family outside the small split-theta image. A normalized
split seesaw calculation, based on Prasad--Takloo-Bighash and the
Gan--Takeda Whittaker--Shalika correspondence, compares the Novodvorsky
functional equation with the Friedberg--Jacquet equation on
$\operatorname{GL}_4$. The exact transfer can be nongeneric: its
exceptional Speh model is treated by Gan--Takeda's explicit theta
correspondence. A proved extension of the linear-period equation,
using the growth estimates of Jacquet--Rallis, includes nonunitary and
nongeneric representations with arbitrary Shalika character.
This proves equality of conductor exponents in all
cases. For the precise Whittaker character and conjugation operator used
here, the analytic epsilon factor is $\omega_\pi(-1)$ times the parameter
epsilon factor; multiplying that operator by $\omega_\pi(-1)$ gives the
standard normalization. The same sign corrects the explicit split-theta
construction. A sharp parameter conductor bound and an upper bound for
higher-level quasi-paramodular dimensions are proved. Exact oldform
dimensions and a complete ramified-center basis theorem remain open in
this note. The failed explicit $\operatorname{GL}_4$ test-vector transfer
is documented in the supplementary Section~\ref{sec:transfer-obstruction}
and is not used in the seesaw proof.
\end{abstract}
\tableofcontents

\section{Introduction}\label{sec:introduction}

This paper gives a correct proof of the minimal-level and multiplicity-one
assertions in Okazaki's quasi-paramodular newform theorem \cite[Main Theorem]{Oka} for
$\operatorname{GSp}_4$, with arbitrary smooth central character. We retain
his family of compact subgroups and prove that the first nonzero
fixed-vector space is a line at the conductor of the spin parameter.
We also correct the normalization of the dual zeta integral: with the
Whittaker character and conjugation operator used in \cite{Oka}, the
printed epsilon-factor identity requires the additional factor
$\omega_\pi(-1)$. The purpose is therefore both to supply the missing
proof and to state the local-factor identity with its correct sign.

\subsection{Newforms and multiplicity one}

The classical starting point is the theory of newforms and Hecke
operators developed by Atkin and Lehner \cite{AtkinLehner}. Casselman
\cite{Casselman} gave its local representation-theoretic form for
$\operatorname{GL}_2$ over a nonarchimedean local field. For an
infinite-dimensional irreducible admissible representation, the first
nonzero space of vectors fixed by the standard $K_1$ congruence subgroups is
one-dimensional. Its level is the conductor exponent in the local
functional equation, and Casselman's theorem also determines the
dimensions at higher levels. The distinguished vector thus records both
a minimality property of the representation and an invariant of its
local factors.

Jacquet, Piatetski-Shapiro, and Shalika \cite{JPSS} extended this conductor
and newvector theorem to irreducible generic representations of
$\operatorname{GL}_n$. Their essential Whittaker vector links the
congruence-level problem to local Rankin--Selberg integrals. More
precisely, if $K_1^{(n)}(\mathfrak p^m)$ is the subgroup of
$\operatorname{GL}_n(\mathfrak o)$ whose last row is congruent to $(0,\ldots,0,1)$ modulo $\mathfrak p^m$, then
\[
 \dim \pi^{K_1^{(n)}(\mathfrak p^{a(\pi)})}=1,
 \qquad
 \pi^{K_1^{(n)}(\mathfrak p^m)}=0\quad(0\le m<a(\pi)),
\]
where $a(\pi)$ is the epsilon-factor conductor for an additive character
of conductor $\mathfrak o$, and level zero means
$\operatorname{GL}_n(\mathfrak o)$. Jacquet \cite{JacquetCorrection}
subsequently supplied a corrected proof of the existence of the
essential vector; Matringe \cite{Matringe} gave a constructive proof
using mirabolic restriction. These developments separate three tasks:
constructing a vector, proving uniqueness at its first level, and
identifying the local factors it realizes.

A related multiplicity-one theorem concerns the Whittaker functional
itself. The work of Gelfand--Kazhdan, Shalika, and Rodier on uniqueness
of Whittaker models supplies the background for the preceding
constructions; see \cite{ShalikaMO,Rodier}. For a fixed nondegenerate
character $\psi_U$ of a maximal unipotent subgroup $U(F)$, the assertion is
\[
 \dim\operatorname{Hom}_{U(F)}(\pi,\psi_U)\le1.
\]
This uniqueness does not imply one-dimensionality of the space fixed
by a prescribed compact subgroup. Multiplicity one at minimal level is
an additional theorem, and it is this second assertion that is studied
here. Explicit formulas for the distinguished Whittaker function provide
further information: Casselman--Shalika \cite{CasselmanShalika} obtained
the unramified formula, and Miyauchi \cite{Miyauchi} determined the
diagonal values of $\operatorname{GL}_n$ Whittaker newforms in terms of
their local $L$-factors.

For $\operatorname{GSp}_4$, Roberts and Schmidt \cite{RS} developed the
corresponding theory using paramodular subgroups. Their Generic Main
Theorem, \cite[Theorem 7.5.4]{RS}, proves existence, uniqueness at the
first nonzero level, and a normalization whose Novodvorsky integral is
the spin $L$-factor, for every irreducible admissible generic
representation with trivial central character. Their Corollary 7.5.5
identifies that level with the analytic conductor and expresses the
epsilon factor through the Atkin--Lehner eigenvalue. They also prove
exact oldform dimension and basis theorems
\cite[Theorems 7.5.6 and 7.5.7]{RS}. These analytic assertions should be
distinguished from their original parameter comparison, stated for
non-supercuspidal representations in \cite[Theorem 7.5.9]{RS}.
The unramified-central-character case follows by an unramified
similitude twist. A ramified central character cannot occur on an
ordinary paramodular fixed vector, because the paramodular group
contains the scalar units. It therefore requires a different choice
of compact subgroups.

\subsection{The main theorem and its antecedents}

Okazaki \cite{Oka} introduced quasi-paramodular groups adapted to the
conductor of the central character. His Main Theorem \cite[Main Theorem, p.~2]{Oka} asserts that the
least quasi-paramodular level of a generic representation is the
conductor of its spin parameter, that the space at this level has
dimension one, and that a normalized vector realizes the spin
$L$-factor and its dual epsilon-factor identity. His proof follows the
Roberts--Schmidt strategy: restriction to the Klingen parabolic and a
functional equation give a uniqueness criterion; Hecke operators handle
the case with trivial spin $L$-factor; split theta lifting constructs
vectors in the other cases; and a further theta transfer to
$\operatorname{GL}_4$ is used to compare conductors and root numbers.

Several intermediate formulas in that proof are false as written, and
the final transfer does not establish the required comparison. The
specific errors and their replacements are described below. The present
paper proves the existence, minimal-level, and multiplicity-one
assertions of Okazaki's Main Theorem \cite{Oka}, and proves the local-factor identities with the necessary
correction to the epsilon normalization. It does not claim an exact
oldform dimension formula or a complete oldform basis for arbitrary
ramified central character.

\subsection{Conventions and main theorem}

Let \(F\) be a finite extension of \(\Q_p\), with valuation ring \(\OO\),
maximal ideal \(\p=\varpi\OO\), and residue cardinality \(q\).
Normalize \(|\varpi|=q^{-1}\).
Fix an additive character \(\psi\) of conductor \(\OO\), additive Haar
measure with \(\vol(\OO)=1\), and multiplicative Haar measure with
\(\vol(\OO^\times)=1\).
Use the alternating matrix
\[
J=\begin{pmatrix}0&0&0&-1\\0&0&-1&0\\0&1&0&0\\1&0&0&0\end{pmatrix},
\qquad
G=\{g:{}^tgJg=\mu(g)J\}.
\]
The Whittaker character is \(\psi(x+y)\) on the upper unipotent matrix
whose entries \(12,23,34\) are respectively \(-x,y,x\).
Let \(\pi\) be irreducible, admissible and generic, with central
character \(\omega\), and put \(e=a(\omega)\).

For \(m\ge2e\), set \(\ell=m-e\) and define Okazaki's group \cite[\S1, p.~2]{Oka}
\[
K(m;e)=G\cap
\begin{pmatrix}
\OO&\OO&\OO&\p^{-\ell}\\
\p^\ell&\OO&\OO&\OO\\
\p^\ell&\OO&\OO&\OO\\
\p^m&\p^\ell&\p^\ell&\OO
\end{pmatrix},
\qquad \det k\in\OO^\times.
\]
For \(e>0\), let \(K_1(m;e)=\{k\in K(m;e):k_{44}\in1+\p^e\}\).
For \(e=0\), by definition \(K_1(m;0)=K(m;0)\), the ordinary
paramodular group. Write
\[
V_\pi(m)=\mathcal W(\pi,\psi)^{K_1(m;e)}.
\]
Let \(\phi_\pi\) denote the four-dimensional spin Weil--Deligne
representation attached to \(\pi\) by Gan--Takeda, and write
\[
n_\pi=a(\phi_\pi),\qquad
\eps(s,\phi_\pi,\psi)=\eps_\pi q^{-n_\pi(s-1/2)}.
\]

\paragraph{Corrected target assertion.}
The newform assertion, with the sign required by the conventions above, is
\[
V_\pi(m)=0\quad(2e\le m<n_\pi),\qquad
\dim V_\pi(n_\pi)=1,
\]
together with a uniquely normalized vector \(W_\pi\) satisfying
\begin{equation}\label{eq:target}
\Xi(s,W_\pi)=L(s,\phi_\pi),\qquad
\Xi(s,\D_{n_\pi}W_\pi)=q^e\omega(-1)\eps_\pi L(s,\phi_\pi^\vee).
\end{equation}
The integral \(\Xi\) and the operator \(\D_m\) are defined below.
Equivalently, with \(\D_m^{\rm std}=\omega(-1)\D_m\), the second
identity has the factor \(q^e\eps_\pi\) without the additional sign.
This is the analogue of the generic newform and local-factor
statements of Roberts--Schmidt, with ramified central character allowed.
It does not by itself include a ramified-central-character version of
their entire oldform basis and dimension theorem.

\paragraph{What may be imported.}
Roberts--Schmidt's ordinary paramodular theory is used as a theorem
\cite{RS}. The equality of the Novodvorsky spin \(L\)-factor with
\(L(s,\phi_\pi)\) is supplied by Takloo-Bighash's computation, in the
form explicitly recorded by Loeffler, Proposition 4.3
\cite{TB,Loe}. Gan--Takeda identifies \emph{Shahidi} local factors with
parameter factors \cite{GT}. That statement alone does not identify
the epsilon factor of the Novodvorsky functional equation.

\paragraph{The proved statement.}
Write
$\varepsilon_{\rm Nov}(s,\pi,\psi)=\varepsilon'_\pi
q^{-n'_\pi(s-1/2)}$ for the factor in Proposition~\ref{prop:analyticFE}.
The main conclusion of the corrected argument is the following.
\begin{theorem}\label{thm:analytic-main}
Every irreducible admissible generic $\pi$ has a nonzero
quasi-paramodular vector.  Its least level is $n'_\pi$, and
$\dim V_\pi(n'_\pi)=1$.  There is a unique vector $W_\pi\in V_\pi(n'_\pi)$ such that
\[
 \Xi(s,W_\pi)=L(s,\phi_\pi),\qquad
 \Xi(s,\D_{n'_\pi}W_\pi)
       =q^e\varepsilon'_\pi L(s,\phi_\pi^\vee).
\]
For every such $\pi$,
\[
 n'_\pi=a(\phi_\pi),\qquad
 \varepsilon'_\pi=\omega(-1)\varepsilon(1/2,\phi_\pi,\psi).
\]
Thus the least level is the parameter conductor, and the conjugation
operator $\D_{n'_\pi}^{\rm std}=\omega(-1)\D_{n'_\pi}$ gives the
standard parameter epsilon factor.
For $e>0$ and $d=m-n'_\pi\ge0$,
\[
 \dim V_\pi(m)\le (d+1)(d+2)/2.
\]
\end{theorem}
Theorem~\ref{thm:seesaw-comparison} supplies the unrestricted parameter
comparison independently of the $L=1$ Hecke theorem. This comparison
justifies the boundary exclusion in that theorem; Section~\ref{sec:assembly}
then assembles the fixed-vector proof. The upper bound for higher levels
is not an exact dimension formula.

\subsection{Errors in the original proof and their repair}

The following points explain why a new proof is needed. References to
pages and equation numbers of \cite{Oka} refer throughout to version~2.

\paragraph{The character in the level-lowering projection.}
In Step~3 of \cite[\S6, p.~23]{Oka}, the proposed operator is the
unweighted average over $H=K^c(m_\pi-1;e)$ on a representation of central
character $\omega^{-1}$. For $e>0$ this operator is identically zero.
Indeed $H$ contains $uI_4$ for every $u\in\mathfrak o^\times$, and Haar
invariance gives
\[
 A:=\int_H\pi^\iota(k)\,dk
   =\omega(u)^{-1}A.
\]
Choosing $u$ with $\omega(u)\ne1$ proves $A=0$. The required projection
instead has the weight $\omega(k_{33})$; see
Proposition~\ref{prop:average} and Section~\ref{sec:corrected-hecke}.
This correction is essential to the recurrence argument.

\paragraph{Hecke representatives and restriction.}
The two occurrences of $\eta$ and $\eta^{-1}$ in
\cite[(6.3), p.~22]{Oka} are interchanged. At the boundary level, the
printed first family lies in a single right coset, rather than giving
$q^4$ distinct representatives. Section~\ref{sec:hecke-tables} proves
the corrected decompositions by Gaussian factorization and subgroup
indices; Section~\ref{sec:corrected-hecke} then carries out the Hecke
argument without a unitarity assumption. The restriction argument also
needs justification at its kernel: Section~\ref{sec:restriction} gives
replacement proofs for the steps corresponding to Propositions~5.8
and~5.10 of \cite{Oka}, using R\"osner--Weissauer's Klingen-coinvariant
results \cite{RW} and the relevant compact character type.

\paragraph{The Gauss-sum sign.}
Immediately before \cite[(7.11), p.~33]{Oka}, the product of the two
Gauss integrals is taken to be $q^{-e}$. For $e=a(\omega)>0$, with the
same additive character in both factors and additive measure of volume one on
$\mathfrak o$, the correct identity is
\[
 G_\psi(\omega)G_\psi(\omega^{-1})
       =\omega(-1)q^{-e},\qquad
 G_\psi(\omega)=\int_{\mathfrak o^\times}
       \omega(u)\psi(\varpi^{-e}u)\,du.
\]
Thus the printed identity already fails for a tame quadratic character
over $\mathbf Q_3$ with value $-1$ at $-1$.
Sections~\ref{sec:gauss} and~\ref{sec:split-theta} retain the character
and Fourier signs. The normalized seesaw in
Section~\ref{sec:seesaw} proves the resulting local-factor comparison
for every generic representation. In particular, the factor
$\omega(-1)$ in \eqref{eq:target} corrects the right-hand side of
\cite[(1.3)]{Oka} when the original conjugation operator is retained;
it can equivalently be absorbed into $\D_m^{\rm std}$.

\paragraph{The transfer to the general linear group.}
The displayed Weil formulas in \cite[\S8, p.~35]{Oka} are incompatible
with the Fourier--Weyl relation. On $M_{3\times4}(F)$, Fourier
transformation of $\Phi(a^{-1}z)$ introduces the Jacobian
$|\det a|^4$. Retaining this inverse-matrix argument forces its scalar
exponent to be $-2$, whereas the printed exponent is $+2$.
Section~\ref{sec:transfer-obstruction} explains why altering this
scalar alone does not validate the proposed transfer or its point
evaluation. The comparison is proved instead in
Section~\ref{sec:seesaw} by an identity between Novodvorsky integrals
and compact orbital averages of Friedberg--Jacquet integrals. This
replacement compares the same vectors and their Weyl transforms, so
that its normalization constant cancels from the functional equation.

These errors invalidate the indicated steps of the original argument;
they are not counterexamples to its minimal-level or multiplicity-one
assertions. Theorem~\ref{thm:analytic-main} proves those assertions,
with the corrected dual normalization stated explicitly.

\subsection{Proof strategy and organization}
The method follows the newform strategy of Roberts--Schmidt and
Okazaki \cite{Oka}.  Compact character projections first supply a vector at some
level.  R\"osner--Weissauer's results on the Klingen coinvariants then
repair restriction injectivity.  Translated zeta integrals and the
functional equation prove minimality and multiplicity at most one.
The split-theta calculation treats its generic small image.  A separate
compact section treats the Klingen-induced special family outside that
image, whose conductor is $2e+1$ and whose spin factor has degree one.
These two constructions exhaust the nontrivial spin factors. For the $L=1$ case,
corrected Hecke cosets and an operator polynomial prove existence of a
normalized vector at the analytic conductor. The parameter comparison is
proved before the $L=1$ Hecke theorem is invoked. The square-center
case uses the rank-one comparison, and the generic small split-theta
case uses the explicit construction. For the remaining cases the
normalized seesaw uses the period geometry of
Prasad--Takloo-Bighash \cite{PTB}, the Whittaker--Shalika map and the
generic and Speh theta correspondences of Gan--Takeda \cite{GTShalika},
and the local linear-period equation of Friedberg--Jacquet \cite{FJ}.
Lemma~\ref{lem:fj-full-scope} proves the precise extension of that
equation needed here, using Jacquet--Rallis \cite{JR} to remove its
boundedness hypothesis and checking arbitrary diagonal characters.
The exact spin transfer is not presumed generic. The new calculation
here is the simultaneous normalization of the two period families
and their relative Weyl actions. It retains a central
character sign that is invisible for square central characters.
No claim of novelty is made for the elementary conductor bound, which
is derived from the standard Artin conductor formula.

Asgari--Shahidi \cite[Theorem 2.4 and Proposition 2.5]{AS} establish
generic transfer for globally generic unitary cuspidal automorphic
representations and their local components. This is a principal global
antecedent. Its hypotheses do not imply that the exact spin transfer of
every local generic representation is generic. The exceptional Speh
case and its unchanged monodromy are treated explicitly in
Lemma~\ref{lem:comparison-coverage}.

The dependencies of the proof are as follows.
\begin{center}
\begin{tabular}{p{.28\textwidth}p{.62\textwidth}}
\toprule
Result & Inputs used \\
\midrule
Analytic lower bound and uniqueness & Compact restriction and the analytic
functional equation, without a parameter epsilon comparison.\\
Local-factor comparison & Square-center comparison, the explicit small
split-theta construction, and the normalized seesaw on the exact generic
or Speh transfer; no $L=1$ existence theorem.\\
Special-family existence and integrals & The explicit compact section,
then the preceding independent comparison and analytic uniqueness.\\
$L=1$ existence & The conductor bound and independent comparison exclude the
boundary; the interior Hecke calculation supplies the vector.\\
\bottomrule
\end{tabular}
\end{center}
In particular, the local-factor comparison uses neither the $L=1$
Hecke theorem nor the Klingen special-family integral corollary.
The earlier split-theta construction and its two-integral criterion
supply that branch independently. These dependencies are acyclic.
Sections~\ref{sec:compact-projectors}--\ref{sec:restriction}
establish the compact-character, conductor, functional-equation, and
restriction tools. Table~\ref{tab:notation-concordance} records the
notation shared by the integral, theta, and Hecke calculations.
Section~\ref{sec:split-theta} constructs the split-theta vectors and
the compact Klingen section, while
Sections~\ref{sec:finite-support}--\ref{sec:corrected-hecke} give the
support and interior Hecke calculations.
Sections~\ref{sec:square-character}--\ref{sec:seesaw} prove the
independent parameter comparison; only after that comparison is available
are the boundary exclusion and the Klingen integral corollary invoked.
Section~\ref{sec:assembly} assembles these results into the main theorem.
The supplementary diagnostics in Section~\ref{sec:transfer-obstruction}
explain the obstruction to the original explicit transfer and are not
inputs to this assembly. Section~\ref{sec:conclusions} separates the
proved newform assertions from the remaining oldform problem.

\section{The central character and compact projectors}\label{sec:compact-projectors}

\begin{proposition}\label{prop:character}
For \(e>0\), the entry \(k_{44}\) is a unit for \(k\in K(m;e)\), and
\(k\mapsto k_{44}\bmod\p^e\) is a surjective homomorphism to
\(\OO^\times/(1+\p^e)\), with kernel \(K_1(m;e)\).
Consequently
\[
V_\pi(m)=\{v:\pi(k)v=\omega(k_{44})v\text{ for all }k\in K(m;e)\}.
\]
\end{proposition}
\begin{proof}
For \(d=\diag(\varpi^{\ell},1,1,1)\), the lattice \(dK(m;e)d^{-1}\)
has integral entries. Modulo \(\p\), the resulting pattern is
\[
\begin{pmatrix}*&0&0&*\\ *&*&*&*\\ *&*&*&*\\0&0&0&*\end{pmatrix}.
\]
The unit determinant implies that the last diagonal entry is a unit.
In a product, the off-diagonal contributions to entry \(44\) lie in
\(\p^{m-\ell}+\p^\ell=\p^e\).
Scalar units give surjectivity. For any \(k\), choose a scalar unit \(u\)
with \(u\equiv k_{44}\pmod{\p^e}\). Then \(u^{-1}k\in K_1(m;e)\);
central character equivariance proves the assertion.
\end{proof}

For an open compact group \(H\) and a smooth character \(\rho\), the
correct character projector is
\begin{equation}\label{eq:projector}
P_{H,\rho}v=\frac1{\vol(H)}
 \int_H \rho(h)^{-1}\pi(h)v\,dh.
\end{equation}
A change of variable proves that its image is precisely the
\(\rho\)-isotypic subspace and that it is the identity there.
In particular this functor is exact.

Define
\[
j_m=
\begin{pmatrix}
0&0&1&0\\0&0&0&-1\\
\varpi^m&0&0&0\\0&-\varpi^m&0&0
\end{pmatrix}.
\]
Then \(\mu(j_m)=\varpi^m\) and \(j_m^2=\varpi^m I_4\). Put
\(K^c(m;e)=j_mK(m;e)j_m^{-1}\). Its matrix pattern is
\[
\begin{pmatrix}
\OO&\OO&\p^{-e}&\p^{-m}\\
\p^\ell&\OO&\OO&\p^{-e}\\
\p^m&\p^e&\OO&\OO\\
\p^m&\p^m&\p^\ell&\OO
\end{pmatrix}.
\]
For \(e>0\), \(K_1^c(m;e)=\{k\in K^c(m;e):k_{33}\in1+\p^e\}\);
for \(e=0\) it is the entire paramodular group.

\begin{proposition}\label{prop:average}
On a representation of central character \(\omega^{-1}\), projection
to the coquasi-paramodular space is
\[
\frac1{\vol K^c(m;e)}
 \int_{K^c(m;e)}\omega(k_{33})\pi^\vee(k)\,dk
 =
\frac1{\vol K_1^c(m;e)}
 \int_{K_1^c(m;e)}\pi^\vee(k)\,dk
\]
when \(e>0\). The unweighted integral over \(K^c(m;e)\) is zero.
\end{proposition}
\begin{proof}
Apply Proposition \ref{prop:character} after conjugation and use the
decomposition into scalar-unit cosets of \(K_1^c\). For the last
assertion, choose \(u\in\OO^\times\) with \(\omega(u)\ne1\). Multiplying
the integration variable by \(uI_4\) multiplies the operator by
\(\omega(u)^{-1}\), while preserving the integral.
\end{proof}
This corrects the level-lowering average in Okazaki \cite[\S6, Step~3, p.~23]{Oka}. An
unweighted average over the larger group cannot be used and then
interpreted as projection to a nontrivial character.

\section{A sharp conductor bound from the parameter}\label{sec:conductor-bound}

\begin{theorem}\label{thm:conductor}
Let \((r,N)\) be a Frobenius-semisimple, four-dimensional symplectic
Weil--Deligne representation with multiplier \(\omega\), where \(e=a(\omega)>0\).
Set
\[
d=\dim(\ker N)^I=\deg L(s,r,N)^{-1},\qquad n=a(r,N).
\]
Then
\begin{equation}\label{eq:conductorbound}
d\le2,\qquad n\ge2e+2-d.
\end{equation}
Moreover,
\[
d=2\quad\Longleftrightarrow\quad n=2e.
\]
In that case \(N=0\), and there are unramified characters
\(\alpha,\beta\) such that
\[
r\simeq\alpha\oplus\beta\oplus\omega\alpha^{-1}
                      \oplus\omega\beta^{-1}.
\]
In particular \(L(s,r,N)=1\) implies \(n\ge2e+2\), while
\(n=2e+1\) forces \(d=1\).
\end{theorem}
\begin{proof}
If a ramification subgroup \(H\subset I\) acts nontrivially through
\(\omega\), then for \(v,w\in V^H\),
\[
\langle v,w\rangle=\langle r(h)v,r(h)w\rangle
                  =\omega(h)\langle v,w\rangle.
\]
Thus \(V^H\) is totally isotropic and has dimension at most two.
For \(H=I\), this proves \(d\le\dim V^I\le2\).
Applying the same observation at every positive upper ramification
level gives
\[
\Swan(r)\ge2\Swan(\omega)=2(e-1).
\]
The standard Weil--Deligne conductor formula
\cite[\S2.4, (2.50)]{RS} gives, without a unitarity assumption,
\[
a(r,N)=a(r)+\dim V^I-\dim(\ker N)^I
      =4-d+\Swan(r).
\]
This proves \eqref{eq:conductorbound}.

Suppose \(d=2\). Then \(L=V^I\) is Lagrangian and \(N|_L=0\).
The alternating pairing identifies \(V/L\) with
\(\omega\otimes L^\vee\). Since the inertia action has finite image,
it is semisimple. The two inertia types \(1\) and \(\omega|_I\) are
distinct, so \(V=L\oplus L_\omega\), where inertia acts on
\(L_\omega\) by \(\omega\). Both summands are Weil-stable.
The operator \(N\) commutes with inertia and hence preserves them.
The infinitesimal symplectic relation
\(\langle Nv,w\rangle+\langle v,Nw\rangle=0\), and the perfect
pairing between the two summands, show that \(N|_{L_\omega}=0\).
Frobenius semisimplicity splits \(L\) into two unramified characters,
giving the claimed decomposition and \(n=2e\).
Conversely, \eqref{eq:conductorbound} and \(d\le2\) imply \(d=2\)
if \(n=2e\).
\end{proof}

\begin{remark}[Sharpness]
All three values of \(d\) attain the bound. For a two-dimensional
Weil--Deligne representation \(\tau\), use the hyperbolic representation
\[
\tau\oplus(\omega\otimes\tau^\vee).
\]
Take \(\tau\) respectively unramified with zero monodromy, the
unramified special representation \(\mathrm{Sp}_2\), or an irreducible
tamely ramified two-dimensional Weil representation. The resulting
pairs \((d,n)\) are \((2,2e),(1,2e+1),(0,2e+2)\).
In the last case one may induce a regular tame character of the
unramified quadratic extension. These are statements about parameters;
no compact-invariant-vector existence is being inferred from them.
\end{remark}

\begin{remark}[The limitation of this shortcut]
Theorem \ref{thm:conductor} bounds the \emph{parameter} conductor.
It cannot be inserted into an argument involving the analytic
conductor \(n'_\pi\) until the equality \(n'_\pi=n_\pi\) has been
established independently. Using it earlier would be circular.
\end{remark}

\section{Integral normalizations and the functional equation}\label{sec:integrals}

Put \(a(t)=\diag(t,t,1,1)\) and
\(\bar n'(x)=I_4+xE_{32}\). Define
\[
\Xi(s,W)=\int_{F^\times}W(a(t))|t|^{s-3/2}\,d^\times t,
\qquad
Z(s,W)=\int_{F^\times}\int_F
 W(a(t)\bar n'(x))|t|^{s-3/2}\,dx\,d^\times t.
\]
The standard Novodvorsky rationality theorem and its fractional-ideal
description are used as input \cite{TB,RS,Loe}.
Denote the generator of this ideal by \(L(s,\pi)\); the cited
compatibility theorem identifies it with \(L(s,\phi_\pi)\).

The root groups used below are
\[
 n'(x)=I_4+xE_{23},\quad
 n_2(y)=I_4-yE_{12}+yE_{34},\quad
 n_3(z)=I_4+zE_{13}+zE_{24},\quad
 Z^J=\{I_4+tE_{14}:t\in F\}.
\]
Write $N_2,N_3$ for the images of $n_2,n_3$, and
$\bar N'$ for the image of $\bar n'$.  Let $Q$ be the Klingen
parabolic stabilizing $Fe_1$ and $Q^\circ=\{q\in Q:q_{44}=1\}$.
Projection onto rows and columns $2,3,4$ identifies
$Q^\circ/Z^J$ with $P_3=\GL_2(F)\ltimes F^2$.

\begin{lemma}[The filtration with arbitrary central character]
\label{lem:arbitrary-center-filtration}
Let $V$ be irreducible admissible generic with any smooth central
character.  The $P_3$-module $E=V_{Z^J}|_{Q^\circ}$ has finite length
and a filtration $0\subset E_2\subset E_1\subset E$ in which $E_2$
is the unique generic irreducible $P_3$-representation, with multiplicity
one, $E_1/E_2$ has a finite filtration by the constituents
$\tau_1(\xi)$ associated to characters of $F^\times$, and $E/E_1$
is inflated from a finite-length $\GL_2(F)$-module.  Here the notation
$\tau_1(\xi)$ and the generic constituent are as in the classification
of \cite[\S2.5]{RS}.
\end{lemma}
\begin{proof}
Roberts--Schmidt's Lemma 2.5.2 and Theorem 2.5.3 are stated with
trivial central character.  The required extension follows directly
from R\"osner--Weissauer \cite[Lemma 4.11 and Corollary 4.12]{RW},
which work with an arbitrary fixed central character.
Their functor $\eta$ is $E$: the permutation interchanging the third
and fourth basis vectors takes their $S_A$ to $Z^J$ and their affine
embedding to $Q^\circ/Z^J$; all these coinvariants are unnormalized.
Use $j^!$ for the nontrivial translation-character coinvariant functor,
$j_!$ for the corresponding compact induction, and $i_*$ for inflation
from the linear group.  Their two exact sequences read
\[
 0\longrightarrow j_!j^!E\longrightarrow E
   \longrightarrow i_*B\longrightarrow0,\qquad
 0\longrightarrow\mathcal S\longrightarrow j^!E
   \longrightarrow i_*C\longrightarrow0.
\]
Here $B$ has finite length as a $\GL_2$-module, $C$ has finite length
as a $\GL_1$-module, and $\mathcal S$ is the unique generic irreducible
affine-line representation.  Its multiplicity is one by Whittaker
uniqueness, exactly the multiplicity $m_V$ in their Lemma 4.11.
Exactness of $j_!$ gives $E_1=j_!j^!E$ and $E_2=j_!\mathcal S$;
the characters in a composition series of $C$ give the stated
$\tau_1(\xi)$ constituents.  Their Corollary 4.12 gives finite length.
No quotient by the center of $G$, or square root of its character,
is needed.
\end{proof}

\begin{lemma}[Balanced vectors]\label{lem:balanced}
Let \(n_3(y)=I_4+yE_{13}+yE_{24}\). If \(W\) is right invariant
under \(n_3(\p^{-r})\), the inner integral defining \(Z\) is supported
on \(x\in\p^r\). If \(W\) is also right invariant under
\(\bar n'(\p^r)\), then \(Z(s,W)=q^{-r}\Xi(s,W)\).
Consequently, for \(W\in V_\pi(m)\),
\[
Z(s,W)=\Xi(s,W),\qquad Z(s,\D_mW)=q^{-e}\Xi(s,\D_mW),
\]
where \(\D_m\) is defined in \eqref{eq:D}.
\end{lemma}
\begin{proof}
Conjugating \(n_3(y)\) by \(\bar n'(x)\) gives an upper unipotent
matrix with Whittaker character \(\psi(xy)\).
Conjugation by \(a(t)\) does not change its \(n_2\)-coordinate.
Right invariance therefore gives
\[
W(a(t)\bar n'(x))=\psi(xy)W(a(t)\bar n'(x))
\quad(y\in\p^{-r}).
\]
If \(x\notin\p^r\), choose \(y\) for which \(\psi(xy)\ne1\).
The second assertion follows from the volume of \(\p^r\).
The last assertion follows by reading the \(13,24,32\) entries of
the two compact groups.
\end{proof}

Realize \(\pi^\vee\) as
\(\pi^\iota=\pi\otimes(\omega^{-1}\circ\mu)\). The useful conjugation is
\begin{equation}\label{eq:D}
\boxed{\quad
\D_mW(g)=\omega(\mu(g))^{-1}W(gj_m).
\quad}
\end{equation}
It maps \(V_\pi(m)\) to the corresponding coquasi space in
\(\mathcal W(\pi^\vee,\psi)\), with character
\(\omega(k_{33})^{-1}\). It is involutive between these two models:
\[
\D_m^{\pi^\vee}\D_m^\pi W=W.
\]
Indeed the product of the two twisting factors is
\(\omega(\varpi^m)^{-1}\), canceled by
\(W(gj_m^2)=\omega(\varpi^m)W(g)\).

\begin{longtable}{@{}p{.28\textwidth}p{.67\textwidth}@{}}
\caption{Concordance for the integral, theta, and Hecke notation.}
\label{tab:notation-concordance}\\
\toprule
Notation and scope & Meaning in the fixed matrix coordinates \\
\midrule
\endfirsthead
\toprule
Notation and scope & Meaning in the fixed matrix coordinates \\
\midrule
\endhead
$a(t)=a'(t)$ & $\diag(t,t,1,1)$ in $G$; the integrals $\Xi$ and $Z$
above always use this torus, exponent $s-3/2$, and the fixed Haar measures.\\
$A_i$ (theta and tables); $a_i$ (Hecke) & Both mean $a(\varpi^i)$.
Thus the restriction notation $a_{R,i}=h^{-R}a'(\varpi^i)$ is the Hecke
notation $a_i^R$; its two indices occur in the opposite order.\\
$h=\eta=t_1(\varpi^{-1})$ &
$\diag(\varpi^{-1},1,1,\varpi)$, where
$t_1(u)=\diag(u,1,1,u^{-1})$.
Translated rows are $W_r=R(h^{-r})W$ and $C_r=R(h^{-r})C$.\\
$j_m=J_m$; $t_m=j_m''$ & $J_m$ in the split-theta and diagnostic
calculations is exactly the four-by-four $j_m$ defined in
Section~\ref{sec:compact-projectors}. The separate symbol $t_m=j_m''$
is the outer Weyl element with entries $(1,4)=-\varpi^{-m}$,
$(4,1)=\varpi^m$, and middle block $I_2$.\\
$D_m=\mathcal D_m$ & The normalized operator
$D_m^\pi W(g)=\omega(\mu(g))^{-1}W(gj_m)$ of \eqref{eq:D}.
A superscript $\pi$ specifies the source representation;
$D_m^{\pi^\vee}D_m^\pi=1$. In the proof of Proposition~\ref{prop:analyticFE}, $\mathcal J=D_0$.\\
$W^\iota$; $W^c$ on $G$ &
$W^\iota(g)=\omega(\mu(g))^{-1}W(g)$ and
$W^c=R(j_m)W^\iota=\omega(\varpi)^{-m}D_mW$,
as in Okazaki \cite[\S5, p.~14]{Oka}.
Thus $D_mW=\omega(\varpi)^mW^c$; these functions agree under
the normalization $\omega(\varpi)=1$ used inside the Hecke calculation.\\
$D_m^{\rm std}$; $C$ &
$D_m^{\rm std}=\omega(-1)D_m$ has the standard parameter epsilon
normalization. When $C=D_mW$, its central character is
$\omega^{-1}$. A separately specified coquasi-paramodular function
$C$ can instead have its own central character $\chi$; the shell
formulas always use that actual character.\\
$V^c(m)$; $\mathcal H_m$ &
$V^c(m)=\mathcal W(\pi^\vee,\psi)^{K_1^c(m;e)}$ in the Hecke
argument, and $\mathcal H_m=K_1^c(m;e)$.
The full-group character on $V^c(m)$ is
$k\mapsto\omega(k_{33})^{-1}$, whereas that on $V_\pi(m)$ is
$k\mapsto\omega(k_{44})$.\\
$a_t,j_t$ in the split-theta section & These are two-by-two matrices:
$a_t=\diag(\varpi^t,1)$ and
$j_t=\left(\begin{smallmatrix}0&-1\\\varpi^t&0\end{smallmatrix}\right)$.
They are distinct from the four-by-four $a_t$ and $j_t$ used elsewhere.\\
\bottomrule
\end{longtable}
The transpose-inverse $W^\iota$ for $\GL_d$ in
Proposition~\ref{prop:gld} is a different, explicitly defined transform.
In Section~\ref{sec:seesaw}, $a(g)=\diag(g,I_2)$ for
$g\in\GL_2(F)$ is a block embedding in $\GL_4$, not the
similitude torus $a(t)$ in $G$. Integration variables such as $h$ and
the Shalika character $\eta$ are local to their displayed integrals.
The scalar $h=\lceil e/2\rceil$ in the Gauss calculation, the coefficient
$A_r=W(a_r)$ in the Hecke calculation, and the finite index set
$\mathcal J$ in the finite-support proof likewise have only local scope.

\begin{proposition}[Analytic epsilon factor]\label{prop:analyticFE}
There is a nonzero constant \(\eps'_\pi\) and an integer \(n'_\pi\)
such that
\[
\frac{Z(1-s,\D_0W)}{L(1-s,\pi^\vee)}
=\eps'_\pi q^{-n'_\pi(s-1/2)}
 \frac{Z(s,W)}{L(s,\pi)}.
\]
At level \(m\), this gives
\begin{equation}\label{eq:shiftedFE}
\boxed{\quad
q^{-e}\frac{\Xi(1-s,\D_mW)}{L(1-s,\pi^\vee)}
=\eps'_\pi q^{(m-n'_\pi)(s-1/2)}
 \frac{\Xi(s,W)}{L(s,\pi)}.
\quad}
\end{equation}
This proposition defines the analytic factor independently of the
parameter. Theorem~\ref{thm:seesaw-comparison} later proves
\(n'_\pi=a(\phi_\pi)\) and
\(\eps'_\pi=\omega(-1)\eps(1/2,\phi_\pi,\psi)\).
\end{proposition}
\begin{proof}
The two normalized integrals at $m=0$ have the same covariance.
For $Z(s,\cdot)$ the group
$U=\bar N'N_2Z^J$ has character
$\theta(\bar n'(x)n_2(y)z)=\psi(y)$, and the torus
$T'=\{a(t):t\in F^\times\}$ has character $|t|^{1/2-s}$.
Indeed these statements follow by changes of variables in the integral.
Writing $\mathcal J=\D_0$, one has
\[
 \mathcal J\pi(h)=\omega(\mu(h))R(j_0hj_0)\mathcal J,
 \qquad j_0a(t)j_0=tI_4\,a(t^{-1}).
\]
Conjugation fixes $N_2$ and interchanges $\bar N'$ and $Z^J$,
up to signs.  The dual central character cancels the factor $\omega(t)$;
thus $Z(1-s,\mathcal J\cdot)$ has exactly the same covariance.

Here is the precise mirabolic calculation giving generic uniqueness.
Use Lemma~\ref{lem:arbitrary-center-filtration} on
$Q^\circ/Z^J\simeq\mathrm{GL}_2\ltimes F^2$.
The generic bottom constituent is realized on
$\operatorname{c-Ind}_{N_2}^{\mathrm{GL}_2}\psi$, with
\[
 ((h,v)F)(g)=\psi((gv)_2)F(gh).
\]
Taking coinvariants for the translation $(0,y)$ with character
$\psi(y)$ restricts the model to $g_{22}=1$.
Modulo left $N_2$, write
$g=\left(\begin{smallmatrix}a&0\\c&1\end{smallmatrix}\right)$.
Coinvariants for the lower unipotent integrate out $c$ and leave
$C_c^\infty(F^\times)$, with action
$f(a)\mapsto|t|^{-1}f(at)$.
For a constituent of type $\tau_1(\xi)$ the same calculation leaves
one dimension, with character $\xi(t)|t|^{-1}$.
For every inflated constituent $\tau_2(\rho)$, including
supercuspidal $\rho$, the translation group acts trivially, whereas
$\theta$ is nontrivial on it; the twisted coinvariants are zero.
Exactness of unipotent coinvariants therefore gives an exact sequence
whose bottom is $C_c^\infty(F^\times)$ and whose quotient $E$ is a
finite-dimensional torus module.
For a character \(\chi\) outside its finite list of composition
characters, any \(\chi\)-functional on the bottom constituent extends
uniquely: in an exact sequence \(0\to A\to B\to E\to0\), choose
\(p\in\C[F^\times]\) with \(pE=0\) and \(p(\chi)\ne0\), and set
\[
\widetilde\lambda(b)=p(\chi)^{-1}\lambda(pb).
\]
The element \(p\) may be chosen as a product of operators
\(t_i-\xi_i(t_i)\), one for each composition factor \(\xi_i\).
This supplies the surjectivity missing from the Hom argument in Okazaki \cite[Proposition~4.2, (4.4), p.~13]{Oka}.
The one-dimensional bottom functional is the Mellin functional on
\(C_c^\infty(F^\times)\). Thus the rational families are proportional.

Set \(A_0=\C[q^{-s},q^s]\). Each family generates the unit ideal of
\(A_0\), by the definition of \(L\) and the bijectivity of \(\D_0\).
Their proportionality factor is therefore a unit of \(A_0\), hence a
nonzero Laurent monomial. This proves the \(m=0\) statement.

For the shift, write
\(j_m=\varpi^m a(\varpi^{-m})j_0\). A change of variables gives
\[
Z(z,R(a(b))U)=|b|^{1/2-z}Z(z,U).
\]
For the dual representation, the central factor
\(\omega(\varpi)^{-m}\) from \(j_m\) is canceled by the normalization
in \(\D_m\). The remaining factor at \(z=1-s\) is
\(q^{m(s-1/2)}\). Apply Lemma \ref{lem:balanced}.
\end{proof}

\begin{remark}[The printed conjugation differs by a scalar]
Okazaki \cite[\S5, p.~14]{Oka} defines \(W^c=\pi^\iota(j_m)W^\iota\), where
\(W^\iota(g)=\omega(\mu(g))^{-1}W(g)\). Literally,
\[
W^c=\omega(\varpi)^{-m}\D_mW.
\]
Thus Okazaki's equation \cite[(5.3)]{Oka}, with that definition, requires an extra
\(\omega(\varpi)^{-m}\) on the right. Okazaki's main displayed integral \cite[(1.3)]{Oka} already uses \(\D_mW\), so the main normalization is compatible
with \eqref{eq:shiftedFE}.
\end{remark}

\begin{proposition}[Polynomial reversal]\label{prop:reversal}
For \(W\in V_\pi(m)\), put
\[
P_W(X)=\frac{\Xi(s,W)}{L(s,\pi)},\qquad X=q^{-s},
\]
and define \(P_{\D W}\) in the dual model in the same manner.
Both are polynomials. If \(P_W\ne0\), then \(h=m-n'_\pi\ge0\),
\(\deg P_W\le h\), and
\begin{equation}\label{eq:reversal}
P_{\D W}(Y)=q^e\eps'_\pi q^{h/2}
 Y^h P_W(q^{-1}Y^{-1}).
\end{equation}
In particular, at \(m=n'_\pi\), every nonzero zeta integral from
\(V_\pi(m)\) is a constant multiple of \(L(s,\pi)\).
\end{proposition}
\begin{proof}
Right invariance under \(n'(\OO)\) implies
\(W(a(t))=0\) when \(v(t)<0\); the same holds for \(\D_mW\).
Right invariance under \(a(\OO^\times)\) makes these values constant
on unit cosets. Thus both \(\Xi\)'s are power series in \(q^{-s}\)
with no negative terms. Dividing by \(L\) multiplies by a polynomial
with constant term one. The fractional-ideal theorem shows the
quotients are Laurent polynomials; hence they are polynomials.
Substitute \(Y=q^{s-1}\) in \eqref{eq:shiftedFE}. The absence of
negative powers on both sides proves the degree bounds.
\end{proof}

\paragraph{Explicit diagonal values.}
If \(\Xi(s,W)=L(s,\phi_\pi)\), write
\(L(s,\phi_\pi)=\sum_{r\ge0}A_rq^{-rs}\). Then
\begin{equation}\label{eq:diagonal}
W(a(\varpi^ru))=
\begin{cases}
q^{-3r/2}A_r,&r\ge0,\ u\in\OO^\times,\\
0,&r<0.
\end{cases}
\end{equation}
For \(e>0\), Theorem \ref{thm:conductor} restricts the possibilities:
\[
\begin{array}{c|c}
L(s,\phi_\pi)& A_r\ (r\ge0)\\ \hline
1&\delta_{r,0}\\
(1-\alpha q^{-s})^{-1}&\alpha^r\\
{}[(1-\alpha q^{-s})(1-\beta q^{-s})]^{-1}
 &\displaystyle\sum_{j=0}^r\alpha^j\beta^{r-j}.
\end{array}
\]
The last expression is
\((\alpha^{r+1}-\beta^{r+1})/(\alpha-\beta)\) for distinct roots,
and \((r+1)\alpha^r\) for repeated roots.
These formulas determine the indicated one-dimensional torus
restriction, not all values on \(G\).

\section{The unramified-central-character case is complete}\label{sec:unramified}

\begin{theorem}\label{thm:unram}
If \(e=0\), the generic newform, minimal-level uniqueness, and generic
oldform dimension and basis results of Roberts--Schmidt extend to
\(\pi\) by an unramified similitude twist. In particular, writing \(N\)
for its minimal paramodular level,
\[
\dim V_\pi(N+r)=\left\lfloor\frac{(r+2)^2}{4}\right\rfloor
\quad(r\ge0),
\]
and the level-raising basis is transported from their
Theorem 7.5.6. There is a unique normalized \(W_\pi\) with
\(\Xi(s,W_\pi)=L(s,\phi_\pi)\).
\end{theorem}
\begin{proof}
Choose an unramified character \(\chi\) with
\(\chi(\varpi)^2=\omega(\varpi)^{-1}\).
Then \(\pi_0=\pi\otimes(\chi\circ\mu)\) has trivial central character.
Since the similitude of a compact-group element is a unit,
all compact invariant spaces are unchanged as vector spaces.
Apply \cite[Theorems 7.5.4 and 7.5.6]{RS} and transport the
Whittaker function by \(W(g)\mapsto\chi(\mu(g))W(g)\).
Writing \(\chi=|\cdot|^u\), this transport replaces \(s\) by \(s+u\)
in \(\Xi\). The parameter \(L\)-factor has the same shift.
Use the present Haar normalization, which gives \(W_\pi(1)=1\).
\end{proof}
With the standard Novodvorsky--orthogonal integral comparison,
the conductor and epsilon-factor compatibility for the trivial-center
case and its character twists is available in the literature;
see Cheng, Remark 1.2 and its references \cite{Cheng}.
In particular this completes the parameter interpretation of the
unramified-center theorem. It must not be used as a reduction of
arbitrary central characters to trivial ones: a square root of a
general character need not exist.

\section{Corrections that must be retained in a full proof}\label{sec:normalization-corrections}

\begin{proposition}[Shifted \(\GL_d\) functional equation]\label{prop:gld}
Let $d\geq2$, let $w_d$ be the antidiagonal permutation matrix, put
$w_{1,d-1}=\diag(1,w_{d-1})$, and use
$W^\iota(g)=W(w_d\,{}^tg^{-1}w_{1,d-1})$ and
$a_j=\diag(\varpi^j,1,\ldots,1)$.  Thus $W^\iota$ belongs to the
contragredient model with inverse Whittaker character, as in
\cite[\S2, (2.3)]{Oka}; $\pi^\iota$ below denotes right translation
in that model.
Use the standard \(\GL_d\) integral
\[
Z_0(s,W)=\int_{F^\times}
 W(\diag(t,1,\ldots,1))|t|^{s-(d-1)/2}\,d^\times t.
\]
If \(W\) is \(K_1(\p^m)\)-invariant and \(Z_0(s,W)=L(s,\pi)\), then
the shifted dual function \(W'=\pi^\iota(a_{-m})W^\iota\) satisfies
\[
\frac{Z_0(1-s,W')}{L(1-s,\pi^\vee)}
=q^{m(d-2)/2}\eps_\pi
 q^{(m-a(\pi))(s-1/2)}.
\]
\end{proposition}
\begin{proof}
Change variables \(t\mapsto t\varpi^{-m}\):
\[
Z_0(1-s,W')=
q^{m(s+(d-3)/2)}Z_0(1-s,W^\iota).
\]
The standard functional equation has \(Z_{d-2}(s,W)\) on the other
side. For a \(K_1(\p^m)\)-invariant vector this equals \(Z_0(s,W)\):
the unipotent integration is supported on \(\OO^{d-2}\) and is
constant there. Substitution gives the formula.
\end{proof}
For \(d=4\), the omitted constant in Okazaki's Theorem~2.3 \cite[Theorem~2.3]{Oka} is \(q^m\).

\begin{proposition}[Oldform shift and Gauss product]
For a \(\GL_2\) Whittaker function \(\xi\), define
\(\xi_r=\tau(\diag(\varpi^{-r},1))\xi\). Then
\[
Z_0(s,\xi_r)=q^{-r(s-1/2)}Z_0(s,\xi).
\]
For a character \(\chi\) of conductor \(e>0\), with additive measure
\(\vol(\OO)=1\), put
\(G_\psi(\chi)=\int_{\OO^\times}\chi(u)\psi(\varpi^{-e}u)\,du\).
Then
\[
G_\psi(\chi)G_\psi(\chi^{-1})=\chi(-1)q^{-e}.
\]
\end{proposition}
\begin{proof}
The first assertion is a direct change of multiplicative variable.
For the second, write \(q^eG_\psi(\chi)\) as the primitive finite
Gauss sum on \((\OO/\p^e)^\times\), and apply character orthogonality
to its product with the inverse-character sum.
The sign is absent only if the second additive character is
\(\psi^{-1}\), or if \(\chi(-1)=1\).
\end{proof}
Thus the oldform zeta integral has a \emph{negative} exponent
\(-r(s-\tfrac12)\). For \(r>0\), the opposite sign conflicts with
the nonnegative-power support of a quasi-paramodular zeta integral.

\begin{proposition}[Dual Euler roots with monodromy]
For a contributing unramified block
\(\chi\otimes\mathrm{Sp}(k)\), if
\(\alpha=\chi(\mathrm{Fr})q^{-(k-1)/2}\) is its Euler root, the
dual Euler root is
\[
\beta=q^{-(k-1)}\alpha^{-1}.
\]
Consequently the argument comparing \(L(s,\phi)^{-1}\) and
\(L(1-s,\phi^\vee)^{-1}\) must retain the block length \(k\).
\end{proposition}
\begin{proof}
Duality replaces \(\chi\) by \(\chi^{-1}\), while the kernel of
monodromy in \(\mathrm{Sp}(k)\) retains the weight
\(q^{-(k-1)/2}\). This gives the formula.
In the variable \(X=q^s\), the zeros of the two inverse factors
are respectively \(\alpha_i\) and \(q^{k_i}\alpha_i\).
If a divisibility argument makes these nonzero zero multisets equal,
multiplying all roots gives \(q^{\sum_i k_i}=1\). This is impossible
unless there are no factors.
\end{proof}
This repairs the particular monodromy inference in Okazaki \cite[\S8]{Oka}.
Importing \cite[Proposition 4.3]{Loe} avoids the need for that
\(L\)-factor comparison altogether.

\section{Corrected Gauss integrals}\label{sec:gauss}


\subsection{A normalized local Gauss calculation}
Let $F$ be a nonarchimedean local field, $\mathfrak p=\varpi\mathfrak o$,
$q=|\mathfrak o/\mathfrak p|$, and let $\psi$ have conductor $\mathfrak o$.
Give additive Haar measure the normalization $\operatorname{vol}(\mathfrak o)=1$.
Let $\chi$ be a character of $\mathfrak o^\times$ of conductor $e\geq2$, and put
$h=\lceil e/2\rceil$.  Additive duality gives a unit $c_\chi$, unique modulo
$\mathfrak p^{e-h}$, such that
\[
 \chi(1+x)=\psi(c_\chi x/\varpi^e)\qquad(x\in\mathfrak p^h).
\]
Fix a unit $u_\chi$ with $c_\chi u_\chi\equiv-1\pmod{\mathfrak p^{e-h}}$.
This uses the conductor of an additive character; it does not assert that its
set-theoretic kernel is a fractional ideal.
For $1\leq m<e$ set
\[
 S_m(\chi,u)=\int_{\mathfrak p^m}
       \psi\left(\frac{x}{\varpi^e u}\right)\chi(1+x)\,dx,
 \qquad
 G(\chi,u)=\int_{\mathfrak o^\times}
       \psi\left(\frac{v}{\varpi^e u}\right)\chi(v)\,dv.
\]
Then $S_m(\chi,u)$ is nonzero precisely when
$u\equiv u_\chi\pmod{\mathfrak p^{\min(m,e-m)}}$.  More precisely,
\[
 S_m(\chi,u)=
 \begin{cases}
 q^{-m},&2m\geq e\text{ and }u\equiv u_\chi\pmod{\mathfrak p^{e-m}},\\
 \psi(-1/(\varpi^e u))G(\chi,u),
    &2m\leq e\text{ and }u\equiv u_\chi\pmod{\mathfrak p^m},\\
 0,&\text{otherwise}.
 \end{cases}
 \qquad |G(\chi,u)|=q^{-e/2}.
\]
Indeed, if $2m\geq e$, the integrand is the additive character
$x\mapsto\psi((u^{-1}+c_\chi)x/\varpi^e)$, and additive orthogonality applies.
If $2m\leq e$, partition the integral defining $G(\chi,u)$ into residue classes
modulo $\mathfrak p^m$.  Averaging the multiplicative change of variable
$v\mapsto v(1+t)$, $t\in\mathfrak p^{e-m}$, shows that only
$v\equiv-c_\chi u\pmod{\mathfrak p^m}$ contributes.  On the class $1+\mathfrak p^m$
the change $v=1+x$ gives the asserted formula.  The usual orthogonality
calculation for a primitive Gauss sum gives its stated absolute value.

Here is the resulting correction to Okazaki's Lemma~2.6 \cite[Lemma~2.6]{Oka}.  Suppose that $W$ is a
smooth $\psi$-Whittaker function on $\mathrm{GL}_2(F)$ satisfying
$W(gk)=\chi(k_{22})W(g)$ for $k\in K_0(\mathfrak p^e)$, and write
\[
 [t;z]=\begin{pmatrix}t&0\\z&1\end{pmatrix}.
\]
For $v(z)=m$, $1\leq m<e$, its possibly nonzero values have
\[
 i=m-e,\qquad
 z\equiv\varpi^m u_\chi\pmod{\mathfrak p^{\min(e,2m)}}.
\]
For the integral used in that lemma the exact formula is
\[
 \boxed{\displaystyle
 \int_{\mathfrak p^m\setminus\mathfrak p^{m+1}}
 W([\varpi^{m-e};z])\,dz
 =q^{-\min(m,e-m)}S_m(\chi,u_\chi)
 W([\varpi^{m-e};\varpi^m u_\chi]).}
\]
For completeness, conjugating $n(x)$ by $g=[\varpi^i;z]$ gives
\[
 g^{-1}n(x)g=
 \begin{pmatrix}
 1+\varpi^{-i}zx&\varpi^{-i}x\\
 -\varpi^{-i}xz^2&1-\varpi^{-i}zx
 \end{pmatrix}.
\]
Comparing the left Whittaker character and right $K_0$ character gives the
support restrictions above.  On the support one has, for $y\in\mathfrak p^m$,
\[
 W([\varpi^{m-e};\varpi^m u_\chi/(1+y)])
 =\psi(y/(\varpi^e u_\chi))\chi(1+y)
 W([\varpi^{m-e};\varpi^m u_\chi]).
\]
When $2m\leq e$, the change of variable
$z=\varpi^m u_\chi/(1+y)$ has Jacobian $q^{-m}$, giving the boxed identity.
When $2m\geq e$, right invariance under the lower unipotent subgroup of level
$e$ makes $W$ constant on its supporting coset modulo $\mathfrak p^e$;
the integral is $q^{-e}$ times the displayed value, while $S_m=q^{-m}$.
Thus the factor in the box is essential in both ranges.

The nonpositive shells needed in Okazaki's Lemma~5.6 \cite[Lemma~5.6]{Oka} have a similarly simple
exact normalization.  Here $C$ is a coquasi-paramodular Whittaker function,
$\chi$ denotes its \emph{actual} central character (thus $\chi=\omega_\pi^{-1}$
if $C$ belongs to the contragredient representation), and
$C_r=R(\eta^{-r})C$, where
$\eta^{-r}=\operatorname{diag}(\varpi^r,1,1,\varpi^{-r})$.
The right $K_0(\mathfrak p^e)$ character on the embedded $\mathrm{GL}_2$ is
$k\mapsto\chi(k_{22})$.  Normalize $d^\times u$ by
$\operatorname{vol}(\mathfrak o^\times)=1$, and put
\[
 I_{i,m}(C_r)=\int_{\mathfrak o^\times}\int_{v(z)=m}
 C_r(a'(\varpi^i u)\bar n'(z))\,dz\,d^\times u,
 \quad
 G_\chi=\int_{\mathfrak o^\times}\psi(\varpi^{-e}w)\chi(w)\,dw.
\]
For $m\leq0$ the exact formula is
\[
 I_{i,m}(C_r)=0\quad(i\ne m-e),\qquad
 I_{m-e,m}(C_r)=q^{-m}\chi(\varpi)^mG_\chi
 C_{r+m}(a'(\varpi^{-m-e})j'(1)).
\]
Indeed, $\bar n'(z)=n'(z^{-1})j'(z)n'(z^{-1})$, and the last factor is in
the right invariance group for $m\leq0$.  Write $z=\varpi^m v$.
Using $a'(u)j'(z)=j'(z/u)a'(u)$ and the diagonal unit character gives the
factor $\chi(u/v)$.  Thus the two unit integrations reduce exactly to
\[
 q^{-m}C_r(a'(\varpi^i)j'(\varpi^m))
       \int_{\mathfrak o^\times}\psi(\varpi^{i-m}w)\chi(w)\,dw.
\]
Primitivity makes the latter integral zero unless $i=m-e$.  Finally,
\[
 a'(\varpi^i)j'(\varpi^m)
 =z(\varpi^m)a'(\varpi^{i-2m})\eta^{-m}j'(1)
\]
gives the displayed nonzero-shell formula.  In particular, the $q^{-m}$ Jacobian and the use of the actual character
$\chi$, rather than its inverse, are necessary.

\section{Restriction and compact averaging}\label{sec:restriction}


\subsection{Restriction to the Klingen parabolic}

This subsection gives a replacement proof of Okazaki's restriction assertion \cite[Proposition~5.8, p.~18]{Oka}.

Let $F$ be a nonarchimedean local field of characteristic zero, with ring of
integers $\mathcal O$, maximal ideal $\mathfrak p=(\varpi)$, and residue
cardinality $q$.  Use the symplectic form and matrix coordinates of Okazaki \cite[(1.1), \S4, pp.~11--12]{Oka}.
Write $G=\operatorname{GSp}_4(F)$, and put
\[
 Z^J=\{z(x)=1+xE_{14}:x\in F\},\qquad
 Q^\circ=\{g\in Q:g_{44}=1\}.
\]
Here $Q$ is the Klingen parabolic stabilizing $Fe_1$.  The projection taking
rows and columns $2,3,4$ identifies
\[
 Q^\circ/Z^J\simeq P_3=\operatorname{GL}_2(F)\ltimes F^2.
\]
In particular, the embedded copy of $\operatorname{GL}_2(F)$ is
\[
 \jmath(g)=\operatorname{diag}(\det g,g,1).
\]
For a representation $V$ put
\[
 V(Z^J)=\langle\pi(z)v-v:z\in Z^J,\ v\in V\rangle,
 \qquad E=V_{Z^J}=V/V(Z^J).
\]

The external input in the argument below is R\"osner--Weissauer,
\emph{Regular poles for spinor $L$-series attached to split Bessel models
of $\operatorname{GSp}(4)$}, arXiv:1711.07409v2, specifically Lemmas 3.13,
4.1, 4.11, 4.14, 4.16, and 5.11, together with Corollary 4.12.
Their $\eta(V)$ is exactly the module $E$ used here,
after a change of matrix coordinates: if $P$ is the permutation matrix
interchanging $e_3$ and $e_4$, then
\[
 P^{\mathsf t}\begin{pmatrix}0&I_2\\-I_2&0\end{pmatrix}P
 =-J_{\mathrm{Oka}}.
\]
Conjugation by $P$ takes their $S_A=1+FE_{13}$ to our $Z^J$, their
Klingen parabolic to $Q$, and their displayed embedding of
$\operatorname{GL}_2\ltimes F^2$ in $Q/S_A$ to the preceding projection
and embedding.  Both constructions use unnormalized coinvariants; there
is no modulus-character twist in this identification.  A different
nontrivial character used in the derivative functors is conjugate to the
present choice inside $\operatorname{GL}_2(F)$.

For clarity, the functors needed from that source are as follows.  For
$A_n=\operatorname{GL}_n(F)\ltimes F^n$, let $i_*$ inflate a
$\operatorname{GL}_n(F)$-module, let $i^*$ take coinvariants under $F^n$,
and let $j^!$ take $(F^n,\psi_n)$-coinvariants for a fixed nonzero additive
character of $F^n$.  Its stabilizer is $A_{n-1}$.  All three functors are
exact, and compact induction $j_!$ gives the canonical exact sequence
\[
 0\longrightarrow j_!j^!M\longrightarrow M
   \longrightarrow i_*i^*M\longrightarrow0.                 \tag{R1}
\]
For $n=2$, let $U=\{\left(\begin{smallmatrix}1&x\\0&1\end{smallmatrix}\right):x\in F\}$
inside the linear $\operatorname{GL}_2$ factor, and let
$D=\{\operatorname{diag}(1,t):t\in F^\times\}$.  For a smooth character
$\rho$ of $F^\times$ define the left exact functor
\[
 k^\rho(M)=(M_U)^{D,\rho}.
\]
This is a module for the remaining affine linear group.  In particular,
if $B$ is a finite-length $\operatorname{GL}_2(F)$-module, then directly
from the definition
\[
 k^\rho(i_*B)=i_*\bigl((B_U)^{D,\rho}\bigr).                \tag{R2}
\]
Only this equality, rather than any identification of invariants with
coinvariants for a Jordan block, is required below.

For an irreducible generic $V$, R\"osner--Weissauer prove that $E$ has
finite length, that $j^!E$ is a perfect $A_1$-module of degree one
(Lemma 4.14), and that
\[
 k^\rho(E)=0\quad\text{for every smooth character }\rho.
                                                               \tag{R3}
\]
The last assertion is the combination of their Lemma 4.16
($k^\rho\eta=\beta^\rho$) and Lemma 5.11
($\beta^\rho(V)=0$ for irreducible generic $V$).
For an $A_1$-module of finite length, ``perfect'' is equivalent to having
no nonzero finite-dimensional submodule (their Lemma 3.13).
Degree means the multiplicity of
the unique infinite-dimensional irreducible $A_1$-module, equivalently
the dimension of its nontrivial additive-character coinvariants.

\begin{lemma}[The possible kernel of Klingen restriction]
Let $V=\mathcal W(\pi,\psi)$ for an irreducible generic representation
of $G$, with arbitrary central character.  The map
\[
 R:E\longrightarrow\{W|_Q:W\in V\},\qquad [W]\longmapsto W|_Q
\]
is well defined and $P_3$-equivariant.  Its kernel is an inflated
finite-length $\operatorname{GL}_2(F)$-module all of whose irreducible
constituents are supercuspidal.
\end{lemma}
\begin{proof}
The Whittaker character is trivial on $Z^J$, and $Q$ normalizes $Z^J$.
Consequently $(\pi(z)W-W)|_Q=0$, proving the first assertion.
Write $K=\ker R$.  The exact functor
$\mathcal D=(j^!)^2$ is the generic Whittaker coinvariant functor for
$P_3$.  Uniqueness of the $G$-Whittaker model and the coinvariant
identification in R\"osner--Weissauer's Lemma 4.11 give
$\dim\mathcal D(E)=1$.  Evaluation at the identity on $R(E)$ is a
nonzero generic Whittaker functional: some $W$ has $W(1)\ne0$, and
evaluation has the prescribed equivariance under the maximal unipotent.
Thus $\dim\mathcal D(E/K)\ge1$.  Exactness gives
$\mathcal D(K)=0$.

The module $j^!K$ embeds in $j^!E$, has finite length, and has degree
zero.  The classification of irreducible $A_1$-modules shows that a
finite-length module of degree zero is finite dimensional.  Perfectness
of $j^!E$ therefore gives $j^!K=0$.  Applying (R1) to $K$ shows that
$K=i_*B$ for the finite-length $\operatorname{GL}_2(F)$-module
$B=i^*K$.

By (R3) and left exactness, $k^\rho(K)=0$ for every $\rho$.
Equation (R2) now gives $(B_U)^{D,\rho}=0$ for every $\rho$.
The ordinary Jacquet module $B_U$ is a finite-dimensional smooth
representation of the diagonal torus.  If it were nonzero, it would
have a common eigenvector for this commutative torus, and in particular
a nonzero $D$-eigenvector for some smooth $\rho$.  Thus $B_U=0$.
Exactness of the ordinary Jacquet functor implies that every
irreducible constituent of $B$ has zero Jacquet module for the Borel
of $\operatorname{GL}_2$, hence is supercuspidal.
\end{proof}

\begin{lemma}[The compact type excludes supercuspidals]
Let $\Omega$ be a smooth character of $F^\times$ with conductor $e$.
For $e>0$ set
\[
 K_0(\mathfrak p^e)=
 \left\{\begin{pmatrix}a&b\\c&d\end{pmatrix}\in
 \operatorname{GL}_2(\mathcal O):c\in\mathfrak p^e\right\},
 \qquad \vartheta_\Omega(k)=\Omega(d).
\]
No irreducible supercuspidal $\sigma$ of $\operatorname{GL}_2(F)$
contains this $K_0(\mathfrak p^e)$-type.  For $e=0$, no such $\sigma$
has a $\operatorname{GL}_2(\mathcal O)$-fixed vector.
\end{lemma}
\begin{proof}
For $e>0$, a nonzero vector of this type is fixed by
$K_1(\mathfrak p^e)$, so Casselman's conductor theorem gives
$a(\sigma)\le e$.  Applying the type relation to scalar matrices
$uI_2$, $u\in\mathcal O^\times$, gives
$\omega_\sigma(u)=\Omega(u)$, so $c(\omega_\sigma)=e$.
But a supercuspidal $\sigma$ satisfies
$a(\sigma)>c(\omega_\sigma)$, a contradiction.

One may see the strict inequality from the conductor compatibility of
the local Langlands correspondence for $\operatorname{GL}_2$ as
follows.  Its parameter is an irreducible two-dimensional Weil
representation $r$.  The subspaces fixed by upper ramification groups
are Weil stable, so $r$ has a single ramification break $s\ge0$;
inertia cannot act trivially on an irreducible two-dimensional Weil
representation.  Thus $a(r)=2(1+s)$, whereas
$a(\det r)\le1+s$.  In particular $a(r)\ge2$ and
$a(\det r)<a(r)$.  For $e=0$ the conductor theorem already excludes
a spherical supercuspidal, since $a(\sigma)\ge2$.
\end{proof}

Fix $m\ge2e$.  Write $\mathcal K_m^c=K^c(m;e)$ and
$\mathcal H_m=K_1^c(m;e)$.  The entry conditions for $\mathcal K_m^c$
are
\[
 \begin{pmatrix}
 \mathcal O&\mathcal O&\mathfrak p^{-e}&\mathfrak p^{-m}\\
 \mathfrak p^{m-e}&\mathcal O&\mathcal O&\mathfrak p^{-e}\\
 \mathfrak p^m&\mathfrak p^e&\mathcal O&\mathcal O\\
 \mathfrak p^m&\mathfrak p^m&\mathfrak p^{m-e}&\mathcal O
 \end{pmatrix},\qquad \mu(k)\in\mathcal O^\times,
\]
and $\mathcal H_m$ imposes $k_{33}\equiv1\pmod{\mathfrak p^e}$.
For $e=0$ the convention is $\mathcal H_m=\mathcal K_m^c=K(m)$.
For $e>0$, the symplectic pairing of columns $2,3$ gives
$k_{22}k_{33}\equiv\mu(k)\pmod{\mathfrak p^e}$, so $k_{33}$ is
a unit.  Multiplication of matrices and $m-e\ge e$ show that
$k\mapsto k_{33}\bmod\mathfrak p^e$ is a homomorphism.  Scalar units
give all its values.  Consequently, if $V$ has central character
$\Omega$ of conductor $e$, every $v\in V^{\mathcal H_m}$ satisfies
\[
 \pi(k)v=\Omega(k_{33})v\qquad(k\in\mathcal K_m^c).          \tag{R4}
\]

\begin{proposition}[Replacement proof of Okazaki's Proposition~5.8 {\cite[Proposition~5.8, p.~18]{Oka}}]
Let $V=\mathcal W(\pi,\psi)$, where $\pi$ is irreducible generic
with central character $\Omega$ of conductor $e$.  If
$W\in V^{\mathcal H_m}$ and $W|_Q=0$, then $W\in V(Z^J)$.
\end{proposition}
\begin{proof}
The class $[W]$ belongs to the kernel $K=i_*B$ of the first lemma.
For $e>0$, the embedding $\jmath$ takes
$K_0(\mathfrak p^e)$ into $\mathcal K_m^c$; its $(3,3)$ entry is
the $(2,2)$ entry of the embedded $2\times2$ matrix.  Hence (R4)
says that $[W]$ has type $\vartheta_\Omega$ in $B$.
All irreducible constituents of $B$ are supercuspidal, and the preceding
lemma excludes this type in each of them.  Projection to a prescribed
character of a compact group is exact over $\mathbb C$, by averaging.
A composition series of $B$ therefore excludes the type in $B$ itself.
Thus $[W]=0$.  For $e=0$, use $\jmath(\operatorname{GL}_2(\mathcal O))
\subset\mathcal H_m$ and the identical exactness argument with ordinary
compact invariants.
\end{proof}

\subsection{Compact averaging and vanishing}

This subsection gives a replacement proof of Okazaki's vanishing assertion \cite[Proposition~5.10, p.~19]{Oka}.

The following argument concerns arbitrary smooth $G$-modules.  It uses
the groups $\mathcal H_m$ just defined for a fixed integer $e\ge0$;
no assumption on a central character is needed.  Set
\[
 t_m=
 \begin{pmatrix}
 0&0&0&-\varpi^{-m}\\0&1&0&0\\0&0&1&0\\\varpi^m&0&0&0
 \end{pmatrix},\qquad
 h=\operatorname{diag}(\varpi^{-1},1,1,\varpi).
\]
Thus $t_m\in\mathcal H_m$ and $t_{m+1}t_m^{-1}=h$.

\begin{lemma}[Independence of distinct levels]
If $V^{\operatorname{Sp}_4(F)}=0$, the subspaces
$V^{\mathcal H_m}$ for distinct integers $m\ge2e$ are linearly
independent.
\end{lemma}
\begin{proof}
Let $m_0<m_1<\cdots<m_r$ and put
$J=\bigcap_{i=1}^r\mathcal H_{m_i}$.
We claim that the subgroup generated by $t_{m_0}$ and $J$ contains
$\operatorname{Sp}_4(F)$.  It contains $z(\mathfrak p^{-m_1})$.
Conjugation by $t_{m_0}$ therefore supplies the opposite long root
group $\bar z(\mathfrak p^{2m_0-m_1})$, where
$\bar z(x)=1+xE_{41}$.  As $m_0<m_1$, this contains
$\bar z(\mathfrak p^{m_1})$.  The elementary $\operatorname{SL}_2$
identity in positions $1,4$ gives
\[
 t_{m_1}=z(-\varpi^{-m_1})\bar z(\varpi^{m_1})
                 z(-\varpi^{-m_1}).
\]
It follows that $h^{m_1-m_0}=t_{m_1}t_{m_0}^{-1}$ belongs to the
generated subgroup.

The intersection $J$ contains a nonzero lattice in each root subgroup
of $\operatorname{Sp}_4(F)$.  Conjugation by positive and negative
powers of $h^{m_1-m_0}$ exhausts the full root groups for
$\pm(e_1-e_2)$, $\pm(e_1+e_2)$, and $\pm2e_1$: their weights under
$h$ are respectively $\varpi^{\mp1}$, $\varpi^{\mp1}$, and
$\varpi^{\mp2}$.  A Weyl representative constructed from the now
available $\pm(e_1-e_2)$ root groups conjugates the full
$\pm2e_1$ root groups to the full $\pm2e_2$ root groups.  The
elementary root groups generate $\operatorname{Sp}_4(F)$ over a field.
This proves the claim, without using any assertion about Chevalley
structure constants in residue characteristic two.

Suppose $\sum_{i=0}^r v_i=0$ with $v_i\in V^{\mathcal H_{m_i}}$.
Then $v_0=-\sum_{i=1}^r v_i$ is fixed by $t_{m_0}$ and by $J$,
and hence by $\operatorname{Sp}_4(F)$.  Thus $v_0=0$.
Repeating the argument proves $v_i=0$ for every $i$.
\end{proof}

\begin{lemma}[The averaging formula]
For $m\ge2e$, representatives for
$\mathcal H_{m+1}/(\mathcal H_m\cap\mathcal H_{m+1})$ are
\[
 z(\varpi^{-m-1}u)\quad(u\in\mathcal O/\mathfrak p),
 \qquad t_{m+1}.
\]
Define $\alpha_m$ by summing $\pi(k)$ over these representatives.
If
\[
 A_j=\operatorname{vol}(\mathfrak p^{-j})^{-1}
                 \int_{\mathfrak p^{-j}}\pi(z(x))\,dx,
\]
then on $V^{\mathcal H_m}$ one has
\[
 \alpha_m=\pi(h)+qA_{m+1}.                               \tag{R5}
\]
Moreover $\pi(h)V^{\mathcal H_m}\subset V^{\mathcal H_{m+2}}$.
\end{lemma}
\begin{proof}
The intersection in the denominator has all the entry conditions of
$\mathcal H_{m+1}$ and the one stronger condition
$k_{14}\in\mathfrak p^{-m}$.  If $k\in\mathcal H_{m+1}$ and
$k_{44}$ is a unit, choose $u\bmod\mathfrak p$ so that the $(1,4)$
entry of $z(-\varpi^{-m-1}u)k$ belongs to $\mathfrak p^{-m}$.
The other first-row bounds are preserved: the corrections in columns
$1,2,3$ belong respectively to $\mathcal O,\mathcal O,
\mathfrak p^{-e}$.  The $(3,3)$ entry is unchanged.
If $k_{44}\in\mathfrak p$, then $t_{m+1}^{-1}k$ has first row
$\varpi^{-m-1}$ times the old fourth row and fourth row
$-\varpi^{m+1}$ times the old first row.  These rows satisfy the
intersection's bounds, and the middle rows, including $(3,3)$, are
unchanged.  This proves exhaustion.  Differences of two listed
unipotent representatives have $(1,4)$ entry outside
$\mathfrak p^{-m}$, and $t_{m+1}^{-1}z(\varpi^{-m-1}u)$ also
has $(1,4)$ entry outside that ideal.  The cosets are therefore distinct.

The sum defines an $\mathcal H_{m+1}$-fixed vector because it is the
finite-index averaging operator on an
$\mathcal H_m\cap\mathcal H_{m+1}$-fixed vector.  Since
$t_m v=v$, its last summand is
$\pi(t_{m+1})v=\pi(h)v$.
The other $q$ summands are $qA_{m+1}v$, because $v$ is fixed by
$z(\mathfrak p^{-m})$.  This proves (R5).
Finally, direct conjugation of each matrix-entry ideal gives
$h^{-1}\mathcal H_{m+2}h\subset\mathcal H_m$; the $(3,3)$
condition is unchanged.  This proves the level-two assertion.
\end{proof}

\begin{proposition}[Replacement proof of Okazaki's Proposition~5.10 {\cite[Proposition~5.10, p.~19]{Oka}}]
Let $V$ be a smooth $G$-module with
$V^{\operatorname{Sp}_4(F)}=0$.  For every $m\ge2e$,
\[
 V^{\mathcal H_m}\cap V(Z^J)=0.
\]
\end{proposition}
\begin{proof}
For $j\ge i$ the normalized averaging operators satisfy
$A_jA_i=A_j$.  Also $A_m v=v$ for $v\in V^{\mathcal H_m}$.
We construct operators on $V^{\mathcal H_m}$ such that
\[
 A_{m+r}=\beta_r+\gamma_r,\qquad
 \beta_r(V^{\mathcal H_m})\subset V^{\mathcal H_{m+r+1}},\quad
 \gamma_r(V^{\mathcal H_m})\subset V^{\mathcal H_{m+r}}.       \tag{R6}
\]
For $r=1$, take
\[
 \beta_1=-q^{-1}\pi(h),\qquad \gamma_1=q^{-1}\alpha_m.
\]
If (R6) holds, then, for $v\in V^{\mathcal H_m}$,
\begin{align*}
 A_{m+r+1}v
 &=A_{m+r+1}(\beta_rv+\gamma_rv)\\
 &=\beta_rv+q^{-1}\alpha_{m+r}\gamma_rv
                      -q^{-1}\pi(h)\gamma_rv.
\end{align*}
Here the first term is unchanged because $\beta_rv$ is already
$\mathcal H_{m+r+1}$-fixed; (R5) applies to $\gamma_rv$ at level
$m+r$.  Thus the correct recursions are
\[
 \boxed{\quad
 \beta_{r+1}=-q^{-1}\pi(h)\gamma_r,\qquad
 \gamma_{r+1}=\beta_r+q^{-1}\alpha_{m+r}\gamma_r.
 \quad}                                                    \tag{R7}
\]
The level assertions follow from the preceding lemma.  In particular,
there is no factor $q^{-1}$ multiplying $\beta_r$ in the second
recursion; this corrects Okazaki's displayed equation \cite[(5.12)]{Oka}.

Now let $v$ also belong to $V(Z^J)$.  It is a finite sum of terms
$\pi(z(x))w-w$.  For sufficiently large $r$ every such $x$ belongs
to $\mathfrak p^{-m-r}$, so $A_{m+r}v=0$.  By (R6) and independence
of distinct levels, $\beta_rv=\gamma_rv=0$.
The first recursion in (R7), and invertibility of $\pi(h)$, imply
$\gamma_{r-1}v=0$.  The second then gives $\beta_{r-1}v=0$.
Descending to $r=1$ gives
$0=\beta_1v=-q^{-1}\pi(h)v$, hence $v=0$.
\end{proof}

\begin{corollary}[Coquasi-paramodular Klingen restriction is injective]
For every irreducible generic $\pi$ with arbitrary central character
$\Omega$, $e=c(\Omega)$, and $m\ge2e$, the restriction
\[
 \mathcal W(\pi,\psi)^{K_1^c(m;e)}
     \longrightarrow\{W|_Q:W\in\mathcal W(\pi,\psi)\}
\]
is injective.
\end{corollary}
\begin{proof}
Combine the two repaired propositions.  An irreducible generic
representation has no $\operatorname{Sp}_4(F)$-fixed vector: this
fixed space is $G$-stable since $\operatorname{Sp}_4$ is normal;
if it were nonzero, irreducibility would force the representation to
factor through the abelian quotient $G/\operatorname{Sp}_4$, which
is incompatible with genericity.
\end{proof}

\subsection{Completion of torus injectivity}

Use the torus and translations of Table~\ref{tab:notation-concordance}:
$a'(t)=a(t)$, $a_{R,i}=h^{-R}a'(\varpi^i)$, and
$j'(z)=\jmath(\left(\begin{smallmatrix}0&-z^{-1}\\z&0\end{smallmatrix}\right))$.
The explicit analytic inputs for this subsection are rationality of the
Novodvorsky integrals and their functional equation.  With
\[
 Z(s,F)=\int_{F^\times}\int_F
 F(a'(t)\bar n'(z))|t|^{s-3/2}\,dz\,d^\times t,
 \quad
 \Xi(s,F)=\int_{F^\times}F(a'(t))|t|^{s-3/2}\,d^\times t,
\]
the normalized equation is
\[
 \frac{Z(1-s,D_lF)}{L(1-s,\pi^\vee)}
 =\varepsilon'_\pi q^{(l-n'_\pi)(s-1/2)}
       \frac{Z(s,F)}{L(s,\pi)},\qquad
 D_lF(g)=\omega_\pi(\mu(g))^{-1}F(gj_l).                  \tag{R8}
\]
The equality is an identity of rational functions, valid for all $F$
and all integers $l$.  The present argument does not identify these
analytic factors with Langlands-parameter factors.

We use the following elementary cutoff, with its proof recorded to
specify the integral completely.  If $F$ is right
$N_3(\mathfrak p^{-b})$-invariant, then
$F(a'(t)\bar n'(z))=0$ for $z\notin\mathfrak p^b$.
Indeed, in the $P_3$ quotient, $N_3(x)$ is translation by $(x,0)$,
$N_2(y)$ is translation by $(0,y)$, and $\bar n'(z)$ has linear
part $\left(\begin{smallmatrix}1&0\\z&1\end{smallmatrix}\right)$.
Conjugating the first translation by $a'(t)\bar n'(z)$ produces
translation by $(tx,zx)$, whose Whittaker character is $\psi(zx)$.
Right invariance forces this to equal one for every
$x\in\mathfrak p^{-b}$, which forces $z\in\mathfrak p^b$.

\begin{lemma}[Coquasi shell expansion with nonzero coefficients]
Suppose $e>0$ and $C\in\mathcal W(\Pi,\psi)^{\mathcal H_m}$,
where the central character $\chi$ of $\Pi$ has conductor $e$.
Put $C_r=\Pi(h^{-r})C$ for $r\ge0$.
There are constants $b_{r,a}$, independent of $s$, such that
\[
 Z(s,C_r)=q^{-e}\Xi(s,C_r)
       +\sum_{a=e-r}^{e-1}b_{r,a}q^{(e-a)(s-3/2)}.        \tag{R9}
\]
Moreover, for $1\le a<e$ the coefficient $b_{r,a}$ is a nonzero
scalar times
$C_r(a'(\varpi^{a-e})\bar n'(\varpi^a u_\chi))$;
for $a\le0$ it is
\[
 b_{r,a}=q^{-a}\chi(\varpi)^a G_\chi\,
 C_{r+a}(a'(\varpi^{-a-e})j'(1)),\qquad
 G_\chi=\int_{\mathcal O^\times}\psi(\varpi^{-e}v)\chi(v)\,dv\ne0.
                                                               \tag{R10}
\]
In the first assertion $u_\chi$ is the unit in the normalized
positive-shell Gauss calculation below.
\end{lemma}
\begin{proof}
The vector $C_r$ is right $N_3(\mathfrak p^{r-e})$-invariant,
so the cutoff restricts $z$ to $\mathfrak p^{e-r}$.
It is also right $\bar N'(\mathfrak p^e)$-invariant.  The integral
over $\mathfrak p^e$ is therefore $q^{-e}\Xi(s,C_r)$, and the
remainder is the finite sum of shells $v(z)=a$, $e-r\le a<e$.

Here is the precise local calculation for a positive shell.  Put
$h_0=\lceil e/2\rceil$, and choose units $c_\chi,u_\chi$ with
\[
 \chi(1+x)=\psi(c_\chi x/\varpi^e)\ (x\in\mathfrak p^{h_0}),
 \qquad c_\chi u_\chi\equiv-1\pmod{\mathfrak p^{e-h_0}}.
\]
For $1\le a<e$, define
\[
 S_a=\int_{\mathfrak p^a}
       \psi(x/(\varpi^e u_\chi))\chi(1+x)\,dx.
\]
Additive orthogonality gives $S_a=q^{-a}$ if $2a\ge e$.
If $2a\le e$, partition the primitive Gauss integral
$\int_{\mathcal O^\times}\psi(v/(\varpi^e u_\chi))\chi(v)\,dv$
into cosets modulo $\mathfrak p^a$.  Averaging multiplication by
$1+\mathfrak p^{e-a}$ kills every coset except
$1+\mathfrak p^a$.  Hence $S_a$ is that nonzero primitive Gauss
integral times $\psi(-1/(\varpi^e u_\chi))$.

Apply this to the $\operatorname{GL}_2$ Whittaker function
$g\mapsto C_r(\jmath(g))$, whose right $K_0(\mathfrak p^e)$
character is $\chi(d)$.  Conjugation by
$[\varpi^i;z]=\left(\begin{smallmatrix}\varpi^i&0\\z&1\end{smallmatrix}\right)$
gives
\[
 [\varpi^i;z]^{-1}n(x)[\varpi^i;z]
 =\begin{pmatrix}1+\varpi^{-i}zx&\varpi^{-i}x\\
 -\varpi^{-i}xz^2&1-\varpi^{-i}zx\end{pmatrix}.
\]
For $v(z)=a$, put $M=\max(a,e-a)$ and substitute
$x=\varpi^i z^{-1}y$ with $y\in\mathfrak p^M$; the displayed
matrix belongs to $K_0(\mathfrak p^e)$.  Comparing its right character
with $\psi(x)$ requires
$\psi((\varpi^i/z+c_\chi\varpi^{-e})y)=1$ for every such $y$.
Since $M<e$, cancellation of the two terms forces $i=a-e$, and
then forces $\varpi^a/z+c_\chi\in\mathfrak p^{e-M}$.
Thus a nonzero value on $v(z)=a$ requires
$i=a-e$ and
$z\equiv\varpi^a u_\chi\pmod{\mathfrak p^{\min(e,2a)}}$.
On this support the change $z=\varpi^a u_\chi/(1+y)$ gives
the multiplier $\psi(y/(\varpi^e u_\chi))\chi(1+y)$.
If $2a\le e$, its Jacobian is $q^{-a}$.
If $2a\ge e$, right $\bar N'(\mathfrak p^e)$-invariance makes
the value constant on its supporting coset of measure $q^{-e}$.
Thus in both cases the shell integral is
\[
 q^{-\min(a,e-a)}S_a\,
 C_r(a'(\varpi^{a-e})\bar n'(\varpi^a u_\chi)).          \tag{R11}
\]
This scalar is nonzero.  Averaging the unit in $t=\varpi^i u$
does not change the shell integral, since it can be absorbed by
$z\mapsto u^{-1}z$ and right $a'(u)$-invariance.

For $a\le0$, write $z=\varpi^a v$ with $v\in\mathcal O^\times$.
The identity
$\bar n'(z)=n'(z^{-1})j'(z)n'(z^{-1})$, and right invariance
under $n'(\mathcal O)$, give
\[
 C_r(a'(\varpi^i u)\bar n'(z))
 =\psi(\varpi^{i-a}u/v)\chi(u/v)
       C_r(a'(\varpi^i)j'(\varpi^a)).
\]
Integrating over $u$ with multiplicative measure and $z$ with additive
measure gives
\[
 q^{-a}C_r(a'(\varpi^i)j'(\varpi^a))
       \int_{\mathcal O^\times}\psi(\varpi^{i-a}w)\chi(w)\,dw.
\]
The last integral is zero unless $i-a=-e$, by primitive Gauss
orthogonality, and is $G_\chi\ne0$ when equality holds.
Finally the exact matrix identity
\[
 a'(\varpi^{a-e})j'(\varpi^a)
 =\varpi^a I_4\,a'(\varpi^{-a-e})h^{-a}j'(1)
\]
proves (R10).  Every shell is consequently supported at
$v(t)=a-e$, which gives (R9).
\end{proof}

\begin{proposition}[Torus injectivity, with arbitrary central character]
Assuming the analytic functional equation (R8), an irreducible generic
Whittaker function $W$ fixed by $K_1(m;e)$ and vanishing on the full
diagonal torus is identically zero.
\end{proposition}
\begin{proof}
The embedded $\operatorname{GL}_2(\mathcal O)$ fixes $W$.
The Iwasawa decomposition $Q=NT\jmath(\operatorname{GL}_2(\mathcal O))$
therefore gives $W|_Q=0$.  Put $W_r=\pi(h^{-r})W$.
Since $h\in Q$, every $W_r$ also vanishes on $Q$; in particular
$Z(s,W_r)=0$.  This avoids needing the translated triangular
formula of Okazaki \cite[Lemma~5.5]{Oka} for this step.

Let $C=D_mW$, and let $\Omega=\omega_\pi(\varpi)$.
Direct matrix multiplication gives
\[
 h^{-r}j_m=\varpi^r I_4\,j_{m-2r}h^{-r},\qquad
 C_r=\Omega^r D_{m-2r}W_r.                              \tag{R12}
\]
Thus (R8) implies $Z(s,C_r)=0$ for every $r\ge0$.
The vector $C$ is fixed by $K_1^c(m;e)$ in the dual representation,
whose central character is $\chi=\omega_\pi^{-1}$.

For $e>0$, apply (R9).  Right $N'(\mathcal O)$-invariance of
$C_r$ implies $C_r(a'(\varpi^i))=0$ for $i<0$.
Consequently $\Xi(s,C_r)$ has a convergent expansion in nonnegative
powers of $X=q^{-s}$ in a right half plane.  All the other terms in
(R9) have strictly negative, pairwise distinct powers $X^{a-e}$.
It follows that $\Xi(s,C_r)=0$ and every $b_{r,a}=0$.
The same right invariance under torus units shows that the Mellin
coefficients are nonzero scalar multiples of the individual values, so
$C(a_{r,i})=0$ for every $r\ge0$ and $i\in\mathbb Z$.
For $r<0$, right $N_2(\mathcal O)$-invariance forces these values
to vanish as well.  Central covariance and invariance under torus
units now give $C|_T=0$.

For $1\le a<e$ and every fixed $r\ge0$, if $r<e-a$,
the cutoff already kills $v(z)=a$, while if $r\ge e-a$,
(R11) and $b_{r,a}=0$ kill its distinguished value.  The support
and covariance calculation in (R11) then kills every value on this
shell.  Values with a negative first torus index vanish by the
same $N_2(\mathcal O)$ argument, which is unaffected by
$\bar n'(z)$ since $N_2$ and $\bar N'$ commute modulo $Z^J$.

The remaining Weyl-cell values are $C(a_{R,i}j'(1))$.
They vanish for $R<e$ by right $N_3(\mathfrak p^{-e})$-invariance,
since $j'(1)$ conjugates $N_3$ to $N_2$ up to sign.
They vanish for $i<-e$ by right $\bar N'(\mathfrak p^e)$-invariance.
If $R\ge e$ and $i\ge-e$, set $a=-i-e\le0$ and $r=R-a$.
Then $a\ge e-r$ and (R10) gives the desired value as a nonzero
multiple of $b_{r,a}=0$.

These are all the necessary cells: the elementary
$\operatorname{GL}_2$ Bruhat decomposition, followed by right
$K_0(\mathfrak p^e)$-covariance, reduces $Q$ to the diagonal
cell, the cells $a_{R,i}\bar n'(z)$ with $1\le v(z)<e$, and
the cell $a_{R,i}j'(1)$; lower entries in $\mathfrak p^e$ are
absorbed on the right, and a unit lower entry is in the Weyl cell.
Hence $C|_Q=0$.

For $e=0$, use the Roberts--Schmidt theorem directly: choose an
unramified character $\xi$ with $\xi^2=\omega_\pi^{-1}$.
Then $\pi\otimes(\xi\circ\mu)$ has trivial central character,
the same compact fixed spaces, and Whittaker functions differing
by the nowhere-zero factor $\xi(\mu(g))$.  Roberts--Schmidt,
\emph{Local Newforms for GSp(4)}, Corollary 4.3.8, gives the claim.

Finally, in the case $e>0$ the preceding coquasi Klingen-injectivity
corollary gives $C=0$.  Since $D_m$ is invertible, $W=0$.
\end{proof}

\subsection{Existence at some level when the center is ramified}

\begin{proposition}\label{prop:somelevel}
Every irreducible generic representation with $e=a(\omega)>0$
has $V_\pi(m)\ne0$ for some $m\ge2e$.
\end{proposition}
\begin{proof}
This is the compact-averaging construction of Roberts--Schmidt,
Theorem 4.4.1, with the central character included.  The preceding
$P_3$ restriction argument identifies the bottom generic constituent
of $V_{Z^J}$ with its nonzero Whittaker realization
$\operatorname{c-Ind}_{N_3}^{P_3}\psi$ in the restriction to $Q$.
Here $N_3$ in the induction denotes the maximal upper unipotent of
$P_3$.  The embedding of this bottom constituent is the standard
Whittaker realization up to a scalar, by uniqueness of its Whittaker
functional; the restriction-kernel lemma makes that scalar nonzero.
In that compact induction take the function supported on
$N_3P_3(\mathcal O)$, equal to $\psi(n)$ at $nk$.
It is well defined since $\psi$ is trivial on $N_3(\mathcal O)$,
is right $P_3(\mathcal O)$-invariant, and has value one at the identity.

Lift this function to a Whittaker vector and average over $Q(\mathcal O)$
with weight $\omega(k_{44})^{-1}$.  Exactness of compact character
projection shows that its restriction is unchanged.  Thus the
resulting vector $W$ satisfies $W(1)=1$ and
$R(k)W=\omega(k_{44})W$ for $k\in Q(\mathcal O)$.
Smoothness gives an integer $N$ such that $W$ is fixed by the
principal congruence subgroup of level $N$.

Let $m$ be sufficiently large, $\ell=m-e$, and set
$H_m=K(m;e)\cap G(\mathcal O)$.  Klingen block elimination, using
that $k_{44}$ is a unit, gives
$H_m=Q(\mathcal O)\,U_m^-$, where the lower root coordinates
of $U_m^-$ have valuations at least $\ell,\ell,m$.
Indeed the possible quadratic correction to the lowest coordinate
has valuation at least $2\ell\ge m$.
Choose $m$ with $\ell\ge N$.  Then $W$ has character
$\omega(k_{44})$ on $H_m$.

There is the elementary coset decomposition
\[
 K(m;e)=\coprod_{t\in\mathfrak p^{-\ell}/\mathcal O}z(t)H_m.
\]
To see it, multiply $k$ on the left by $z(-k_{14}/k_{44})$.
This makes entry $14$ zero and leaves all entries integral:
the other corrections in the first row have valuations at least
$m-\ell=e$ or zero.  Distinctness follows from
$Z^J\cap H_m=Z^J(\mathcal O)$.
The character projector to $K(m;e)$ is therefore, up to a positive
normalizing constant, $\sum_tR(z(t))W$.  Its value at the identity
is $q^\ell W(1)$, since the Whittaker character is trivial on $Z^J$.
It is nonzero and belongs to $V_\pi(m)$.
\end{proof}

\subsection{Minimality, uniqueness, and the two-test-vector criterion}

The analytic factors in this subsection are those defined by the
Novodvorsky fractional ideal and functional equation.  Write
$\varepsilon(s,\pi,\psi)=\varepsilon'_\pi q^{-n'_\pi(s-1/2)}$,
$e=c(\omega_\pi)$, $X=q^{-s}$, and
$V_\pi(m)=\mathcal W(\pi,\psi)^{K_1(m;e)}$ for $m\ge2e$.
The inputs already proved are torus injectivity, the normalized
functional equation, and the coquasi shell expansion (R9).

We first record the precise part of the translated triangular formula
that is needed.  Put $W_r=\pi(h^{-r})W$, where
$h=\operatorname{diag}(\varpi^{-1},1,1,\varpi)$.
For $r\ge0$,
\[
 \Xi(s,W_i)=0\quad(0\le i<r)
 \quad\Longrightarrow\quad Z(s,W_r)=\Xi(s,W_r).           \tag{C1}
\]
Indeed, $W_r$ is right $N_3(\mathfrak p^r)$-invariant, so the
cutoff restricts the lower-unipotent integral to $\mathfrak p^{-r}$.
On $\mathcal O$ right $\bar N'(\mathcal O)$-invariance gives
$\Xi(s,W_r)$.  If $v(z)=-a$ with $1\le a\le r$, the middle
$\operatorname{SL}_2$ Bruhat identity, right
$\jmath(\operatorname{GL}_2(\mathcal O))$-invariance, and the
central character give
\[
 W_r(a'(t)\bar n'(z))
 =\omega_\pi(\varpi)^{-a}\psi(t/z)
       W_{r-a}(a'(t\varpi^{2a})).                         \tag{C2}
\]
The unit part of $z$ cancels between central covariance and the
$K(m;e)$-character of $t_1(\mathcal O^\times)$; the remaining
unit in the argument of $a'$ is removed by right $a'(\mathcal O^\times)$
invariance.  Vanishing of $\Xi(s,W_{r-a})$ is equivalent to vanishing
of all its individual $a'(t)$-values, by right unit invariance and
the support $v(t)\ge0$.  Thus every shell in (C2) vanishes,
proving (C1).  This argument does not use the erroneous $a=0$
summand in Okazaki's printed Lemma~5.5 \cite[Lemma~5.5]{Oka}.

\begin{theorem}[Analytic minimality and uniqueness]\label{thm:analytic-minimality}
Let $\pi$ be irreducible generic, with arbitrary central character.
Then:
\begin{enumerate}
\item $V_\pi(m)=0$ for every admissible level $2e\le m<n'_\pi$.
\item If $n'_\pi\ge2e$, then $\dim V_\pi(n'_\pi)\le1$.
More precisely, the map
\[
 V_\pi(n'_\pi)\longrightarrow\mathbb C,\qquad
 W\longmapsto\Xi(s,W)/L(s,\pi)
\]
is well defined and injective.
\item Suppose some $W_0\in V_\pi(M)$ and $\kappa\ne0$ satisfy
\[
 \Xi(s,W_0)=L(s,\pi),\qquad
 \Xi(s,D_MW_0)=q^e\kappa L(s,\pi^\vee).                  \tag{C3}
\]
Then $M=n'_\pi$ is the minimal level,
$\kappa=\varepsilon'_\pi$, and
$V_\pi(M)=\mathbb C W_0$.
\end{enumerate}
\end{theorem}
\begin{proof}
For $W\in V_\pi(m)$ put $C=D_mW$ and $C_r=\pi^\vee(h^{-r})C$.
At $r=0$, balancedness gives $Z(s,W)=\Xi(s,W)$ and
$Z(s,C)=q^{-e}\Xi(s,C)$.  Right unit invariance, nonnegative
valuation support, and the fractional-ideal theorem imply
\[
 P_W(X)=\Xi(s,W)/L(s,\pi)\in\mathbb C[X],
 \quad
 q^{-e}\Xi(1-s,C)/L(1-s,\pi^\vee)\in\mathbb C[X^{-1}].
\]
The functional equation identifies the second polynomial with a
nonzero constant times $X^{n'_\pi-m}P_W(X)$.
If $m<n'_\pi$, both sides therefore vanish.  If $m=n'_\pi$,
both sides are constants; in this case consider a vector in the
kernel $P_W=0$.  In either situation the two zeroth rows vanish.

Suppose inductively that $\Xi(s,W_i)=0$ for $i<r$.
By (C1), $Z(s,W_r)=\Xi(s,W_r)$, and consequently
\[
 P_r(X)=\Xi(s,W_r)/L(s,\pi)\in\mathbb C[X].
\]
The exact identity
$C_r=\omega_\pi(\varpi)^rD_{m-2r}W_r$ gives
\[
 \frac{Z(1-s,C_r)}{L(1-s,\pi^\vee)}
 =\text{a nonzero constant}\cdot X^{n'_\pi-m+2r}P_r(X).
                                                               \tag{C4}
\]
For $e>0$, expansion (R9), with $s$ replaced by $1-s$, shows
that the left side belongs to $X^r\mathbb C[X^{-1}]$.
To justify polynomiality here, its expansion lies in
$Y^{-r}\mathbb C[[Y]]$, $Y=q^{s-1}$, and the fractional-ideal
theorem makes it a Laurent polynomial.  The two sides of (C4)
have disjoint supports whenever $m<n'_\pi$, or $m=n'_\pi$ and
$r>0$.  Thus $P_r=0$.

For $e=0$, $C$ is itself paramodular in the dual representation.
Use simultaneous induction on the vanishing of the rows of both
$W$ and $C$.  Formula (C1) applies to both vectors, so the left
side of (C4) belongs to $\mathbb C[X^{-1}]$.  Its support is
again disjoint from that on the right for $r>0$ and $m\le n'_\pi$.
Both rows vanish and the induction continues.  This avoids an
unjustified Atkin--Lehner $\pm$ decomposition for a nontrivial
unramified central character.

In every case all $\Xi(s,W_r)$ vanish for $r\ge0$.
Right $N_2(\mathcal O)$-invariance kills the torus values with
negative first torus index; the nonnegative indices are precisely
the rows just considered.  Unit covariance and central covariance
therefore give $W|_T=0$, so torus injectivity gives $W=0$.
This proves (1) and injectivity in (2); polynomial reversal gave
the fact that its target consists of constants.  Notice that the
passage through the translated rows is essential: injectivity on
the full two-dimensional torus alone would not imply injectivity
of the single integral $\Xi$.

Finally substitute (C3) into the normalized functional equation:
\[
 \kappa=\varepsilon'_\pi q^{(M-n'_\pi)(s-1/2)}.
\]
Both sides are nonzero, and the left side is independent of $s$.
Thus $M=n'_\pi$ and $\kappa=\varepsilon'_\pi$.
Assertions (1) and (2), together with $W_0\ne0$, prove (3).
\end{proof}

\begin{remark}[A stronger first-row bound when $e>0$]
For any nonzero $W\in V_\pi(m)$ let $r$ be its first nonzero
translated row, and put $d=\deg(\Xi(s,W_r)/L(s,\pi))$.
The same argument gives the quantitative inequality
\[
 m\ge n'_\pi+r+d.
\]
Indeed (C1) makes the quotient a nonzero polynomial, whereas the
left side of (C4) has largest $X$-exponent at most $r$.
The largest exponent on its right is $n'_\pi-m+2r+d$.
This bound is asserted here only for $e>0$, where (R9) supplies
the stated upper bound without any additional induction.
\end{remark}

\begin{corollary}[An upper bound for higher-level dimensions]\label{cor:higher-dimension}
Assume $e>0$ and $m\ge2e$.  If $d=m-n'_\pi\ge0$, then
\[
 \dim V_\pi(m)\le\frac{(d+1)(d+2)}2.
\]
For $d<0$ the space is zero by analytic minimality.
This is an upper bound; it is not an assertion of the exact
Roberts--Schmidt oldform dimension formula.
\end{corollary}
\begin{proof}
Filter $V_\pi(m)$ by
\[
 F_r=\{W\in V_\pi(m):\Xi(s,W_i)=0\text{ for }0\le i<r\},
 \qquad F_0=V_\pi(m).
\]
By (C1), the linear map
$W\mapsto P_r(W)=\Xi(s,W_r)/L(s,\pi)$ takes $F_r$ to
$\mathbb C[X]$ and has kernel $F_{r+1}$.
If $P_r(W)\ne0$, the first-row bound gives
$\deg P_r(W)\le d-r$.  Consequently
\[
 \dim(F_r/F_{r+1})\le d-r+1\qquad(0\le r\le d).
\]
Also $F_{d+1}=0$: a nonzero vector in this space would have a
first nonzero translated row $r\ge d+1$, by torus injectivity
and the automatic vanishing of negative first torus indices.
The first-row bound would then give $d\ge r$, a contradiction.
Summing the displayed quotient bounds proves the assertion.
\end{proof}

\begin{corollary}[Generic small split-theta lifts]
Let $e>0$, and suppose the generic small split-theta lift
$\pi=\theta(\tau_1^\vee\boxtimes\tau_2^\vee)$ is taken in the
Weil normalization of the explicit split-theta construction, where the
$\tau_i$ are generic $\operatorname{GL}_2$ representations with
common central character $\omega_\pi$.  Put
\[
 \phi=\phi_{\tau_1}\oplus\phi_{\tau_2},\qquad
 n=a(\phi)=a(\tau_1)+a(\tau_2),\qquad
 \epsilon_\phi=\epsilon(1/2,\phi,\psi).
\]
Let $W_0\in V_\pi(n)$ be the vector constructed by the explicit
theta calculation at oldform index zero, which satisfies
\[
 \Xi(s,W_0)=L(s,\phi),\qquad
 \Xi(s,D_nW_0)=q^e\omega_\pi(-1)\epsilon_\phi L(s,\phi^\vee).
\]
Then
\[
 m_\pi=n'_\pi=n,\qquad
 \varepsilon'_\pi=\omega_\pi(-1)\epsilon_\phi,\qquad
 V_\pi(n)=\mathbb C W_0.
\]
In particular the analytic epsilon factor is \(\omega_\pi(-1)\)
times the Langlands-parameter epsilon factor in these conventions.
\end{corollary}
\begin{proof}
Use the independent comparison
$L(s,\pi)=L(s,\phi_\pi)$ and its dual version:
Takloo--Bighash's theorem \cite{TB}, as stated in
\cite[Proposition 4.3]{Loe}, for generic representations with
arbitrary central character.  The theta parameter identity gives
$\phi_\pi=\phi$.  Thus the two displayed theta identities are
exactly (C3), with $M=n$ and $\kappa=\omega_\pi(-1)\epsilon_\phi$.
The preceding theorem proves the assertions.
This argument imports the $L$-factor comparison and derives the
epsilon-factor comparison; the latter is not silently included
in the cited $L$-factor theorem.
\end{proof}

\section{Split theta and Klingen constructions with ramified central character}\label{sec:split-theta}

The construction below is a correction of the split-theta construction in
\cite[Section 7]{Oka}.  The representation-theoretic inputs are the
\(\mathrm{GL}_2\) newvector theorem and its local functional equation, and the
split theta correspondence and its Whittaker multiplicity-one statement
\cite{Casselman,JPSS,GTT}.  The coordinate, Fourier, and double-coset
calculations are given explicitly.  They are valid also in residue
characteristic two.

Retain the field, character, and measures fixed in the introduction.
The notation agrees with Table~\ref{tab:notation-concordance}; in this
section the lower-case matrices $a_t,j_t$ belong to $\GL_2$, whereas
$A_t,J_m$ belong to $G$. Write
\[
 a_t=\begin{pmatrix}\varpi^t&0\\0&1\end{pmatrix},\qquad
 j_t=\begin{pmatrix}0&-1\\\varpi^t&0\end{pmatrix},\qquad
 A_t=\operatorname{diag}(\varpi^t,\varpi^t,1,1).
\]
The symplectic form on \(F^4\) is the matrix
\(\left(\begin{smallmatrix}0&-w_2\\w_2&0\end{smallmatrix}\right)\), where
\(w_2=\left(\begin{smallmatrix}0&1\\1&0\end{smallmatrix}\right)\).
Put
\[
 J_m=\begin{pmatrix}0&D\\\varpi^mD&0\end{pmatrix},\qquad
 D=\operatorname{diag}(1,-1).
\]
In particular \(\mu(J_m)=\varpi^m\).

Let \(\tau_1,\tau_2\) be irreducible generic representations of
\(\mathrm{GL}_2(F)\), with common central character \(\omega\), conductor
exponents \(n_1,n_2\), and \(e=c(\omega)>0\).  The ordinary GL(2) conductor
bound gives \(n_i\geq e\).  Realize their normalized newvectors \(v_1,v_2\)
in the Whittaker models for \(\psi\) and \(\psi^{-1}\), respectively, with
\(v_i(1)=1\).  We use the convention that \(R(a)v(g)=v(ga)\).

The theta representation in the following proposition is assumed to have a
generic irreducible small theta quotient.  More precisely, with the Weil
normalization specified below, put
\(\pi=\theta(\tau_1^\vee\boxtimes\tau_2^\vee)\) and assume \(\pi\) is
generic.  With this convention the spin parameter of \(\pi\) is
\(\phi_{\tau_1}\oplus\phi_{\tau_2}\).  This is an assumption on the
\emph{small} theta quotient: it is not a claim that the unique generic
constituent of an arbitrary big theta lift is its small quotient.

For \(m\geq2e\), put \(l=m-e\) and let \(\mathbf K_1(m;e)\) be the
subgroup of symplectic similitudes with unit similitude, satisfying
\[
 k\in
 \begin{pmatrix}
 \mathcal O&\mathcal O&\mathcal O&\mathfrak p^{-l}\\
 \mathfrak p^l&\mathcal O&\mathcal O&\mathcal O\\
 \mathfrak p^l&\mathcal O&\mathcal O&\mathcal O\\
 \mathfrak p^m&\mathfrak p^l&\mathfrak p^l&\mathcal O
 \end{pmatrix},\qquad k_{44}\in1+\mathfrak p^e.
\]
For a Whittaker function of central character \(\omega\), define
\[
 \mathcal D_mW(g)=\omega(\mu(g))^{-1}W(gJ_m),\qquad
 \Xi(s,W)=\int_{F^\times}W(\operatorname{diag}(t,t,1,1))
                 |t|^{s-3/2}\,d^\times t.
\]
This explicit definition is essential: literal right translation of
\(W^\iota(g)=\omega(\mu(g))^{-1}W(g)\) by \(J_m\) would give an additional
factor \(\omega(\varpi)^{-m}\).

\begin{proposition}[Explicit split-theta existence]\label{prop:split-theta-existence}
For every \(r\geq0\), set \(m_1=n_1\), \(m_2=n_2+r\), and
\(m=n_1+n_2+r\).  There exists
\(W_r\in\mathcal W_\psi(\pi)^{\mathbf K_1(m;e)}\) such that
\begin{align}
 \Xi(s,W_r)&=q^{-r(s-1/2)}L(s,\tau_1)L(s,\tau_2),\label{theta-first}\\
 \Xi(s,\mathcal D_mW_r)&=
 q^e\omega(-1)\epsilon(1/2,\tau_1,\psi)\epsilon(1/2,\tau_2,\psi)
 L(s,\tau_1^\vee)L(s,\tau_2^\vee).\label{theta-second}
\end{align}
The construction below is an integral formula for \(W_r(g)\) for arbitrary
\(g\).  If \(L(s,\tau_1)L(s,\tau_2)=\sum_{j\geq0}b_jq^{-js}\), then
\[
 W_r(A_i)=
 \begin{cases}q^{r/2-3i/2}b_{i-r},&i\geq r,\\0,&i<r.\end{cases}
\]
In particular \(W_0(1)=1\).  This proposition asserts existence and these
integral identities.  Minimality of the level and uniqueness of the vector
require a separate newvector argument.
\end{proposition}

\begin{proof}
The construction is verified in the following steps, with the Weil
normalization fixed first.

\paragraph{Weil normalization and the integral.}
On \(X=M_2(F)\) use the bilinear form
\[
 b_X(x,y)=\operatorname{Tr}(x^*y),\qquad
 x^*=\begin{pmatrix}x_{22}&-x_{12}\\-x_{21}&x_{11}\end{pmatrix}.
\]
Thus the associated quadratic form is \(\det(x)=b_X(x,x)/2\).
The lattice \(M_2(\mathcal O)\) is self-dual for every residue
characteristic.  For \(z=(u,v)\), let
\(\Gamma(z)=(b_X(z_i,z_j))_{i,j}\).  The Fourier transform uses the kernel
\(\psi(b_X(u,u')+b_X(v,v'))\) and Haar measure giving
\(M_2(\mathcal O)^2\) volume one.  In the Schr\"odinger model use
\begin{align*}
 \mathcal W(n(B),1)\varphi(z)
   &=\psi\bigl(\tfrac12\operatorname{Tr}(Bw_2\Gamma(z))\bigr)\varphi(z),\\
 \mathcal W(A^\natural,1)\varphi(z)
   &=|\det A|^{-2}\varphi(zw_2{}^tA^{-1}w_2),\\
 \mathcal W(j(-w_2),1)\varphi&=\widehat\varphi,
 \qquad A^\natural=\operatorname{diag}(w_2{}^tA^{-1}w_2,A).
\end{align*}
Here \(n(B)=\left(\begin{smallmatrix}I&B\\0&I\end{smallmatrix}\right)\)
and \(Bw_2\) is symmetric.  The half in this formula is harmless at
\(p=2\): its argument is a sum of determinant and polar-form terms with
integral coefficients.  It must not be combined with an additional half in
the definition of \(b_X\).

Represent
\[
 H=\operatorname{GSO}(X)
  =(\mathrm{GL}_2\times\mathrm{GL}_2)/\{(z,z^{-1})\}
\]
by the action \((h_1,h_2)x=h_1xh_2^*\), with similitude
\(\mu_X(h)=\det(h_1h_2)\).  Extend the Weil representation to equal
similitudes by
\[
 \mathcal W(g,h)\varphi(z)
 =|\mu_X(h)|^{-2}\mathcal W(g_1,1)
       [z\mapsto\varphi(h^{-1}z)](z),\qquad
 g_1=g\operatorname{diag}(I_2,\mu(g)^{-1}I_2).
\]
Put \(z_0=E_{12}\oplus I_2\), and
\(N_\Delta=\{(n(x),n(x)):x\in F\}\).  Its stabilizer in
\(H^1=\operatorname{SO}(X)\) is \(N_\Delta\).

Take \(\xi_1=v_1\), \(\xi_2=R(a_{-r})v_2\).  With
\(K_0(a)=\{k\in\mathrm{GL}_2(\mathcal O):k_{21}\in\mathfrak p^a\}\),
put \(K=(K_0(m_1)\times K_0(m_2))\cap H^1\), interpreted in the quotient
defining \(H\).  Haar measure on \(N_\Delta\) gives
\(N_\Delta(\mathcal O)\) volume one; the measure on \(H^1\) and its
quotient is fixed compatibly.  Define
\begin{align}
 \varphi(u,v)&=\omega(u_{12})^{-1}
 \mathbf1_{\left(\begin{smallmatrix}
 \mathfrak p^{m_2}&\mathcal O^\times\\
 \mathfrak p^{m-e}&\mathfrak p^{m_1}
 \end{smallmatrix}\right)}(u)
 \mathbf1_{M_2(\mathcal O)}(v),\label{theta-schwartz}\\
 T_{\xi,\varphi}(g)&=
 \int_{N_\Delta\backslash H^1}
 \mathcal W(g,hh_g)\varphi(z_0)
 \xi_1((hh_g)_1)\xi_2((hh_g)_2)\,d\dot h,
 \qquad \mu_X(h_g)=\mu(g).\label{theta-integral}
\end{align}
The integral is independent of \(h_g\) and absolutely convergent.  Here is
a support proof which does not assume that the Schwartz function alone
has compact pullback to the orbit.  For arbitrary Schwartz function
\(\Phi\) and two fixed GL(2) Whittaker functions, Iwasawa decomposition
modulo \(N_\Delta\) gives representatives
\[
 h=(\varpi^a n(x)a_s k_1,a_t k_2),\qquad
 2a+s+t=0,\quad k_1,k_2\in\mathrm{GL}_2(\mathcal O),
\]
with unit factors absorbed in the compact variables.  On these
representatives \(h^{-1}E_{12}\) has norm \(q^{-a}\); multiplication by
the compact integral matrices preserves primitivity.  Compact support of
\(\Phi\) therefore bounds \(a\) below.  Smoothness gives finitely many
Whittaker functions under the two compact groups.  Each has torus support
bounded below, uniformly over this finite collection: right invariance
under \(n(\mathfrak p^M)\), together with left Whittaker equivariance,
forces its value at \(a_s\) to vanish for sufficiently negative \(s\).
Thus \(s\geq S\) and \(t\geq T\), bounding \(a\) above as well.
The relation \(2a+s+t=0\) then leaves only finitely many triples
\((a,s,t)\).  Finally the second matrix of \(h^{-1}z_0\), whose middle
unipotent entry is \(-\varpi^a x\), bounds \(x\) on the Schwartz
support.  The product integrand consequently has compact support modulo
\(N_\Delta\).  For general \(g\), apply this argument to
\(\Phi=\mathcal W(g,h_g)\varphi\) and the right translates of the two
Whittaker functions; equivariance gives precisely the same integral.
To put the integral in the prescribed Whittaker model, set
\[
 d=\operatorname{diag}(-1,1,1,-1),\qquad
 T^{\rm new}_{\xi,\varphi}(g)=T_{\xi,\varphi}(dgd^{-1}),\qquad
 W_r=\operatorname{vol}(K)^{-1}T^{\rm new}_{\xi,\varphi}.
\]
The matrix $d$ normalizes all compact groups in this construction.
The compact-character calculation below gives the equivalent formula
$T^{\rm new}(g)=\omega(-1)^{-1}T(dg)$.

The inverse on \(\omega(u_{12})\) in \eqref{theta-schwartz} is necessary.
Indeed, for \(k=(k_1,k_2)\in K\), writing \(d_i=(k_i)_{22}\), one has
\(k^{-1}u=k_1^*uk_2\) and
\[
 (k^{-1}u)_{12}\equiv d_1d_2u_{12}\pmod{\mathfrak p^e}
\]
on the support.  Consequently
\[
 \varphi(k^{-1}z)=\omega(d_1d_2)^{-1}\varphi(z),\qquad
 (\tau_1\boxtimes\tau_2)(k)\xi=\omega(d_1d_2)\xi.
\]
Using the non-inverted character would violate their required product
invariance for a nonquadratic central character.

The uncorrected integral $T$ has Whittaker character $\psi(-x+y)$.
Indeed $n_2(x)=1-xE_{12}+xE_{34}$ has lower Levi block
$A=\left(\begin{smallmatrix}1&x\\0&1\end{smallmatrix}\right)$,
so its Weil action replaces $(u,v)$ by $(u,v-xu)$. At
$z_0=(E_{12},I_2)$ this is the action of $(n(-x),I_2)$ on the
orthogonal variables. Changing the integration variable multiplies
$\xi_1$ by $\psi(-x)$. On the other hand
$\Gamma(z_0)=\operatorname{diag}(0,2)$, so the long root $n'(y)$
has character $\psi(y)$. Conjugation by $d$ changes $x$ to $-x$
and fixes $y$; consequently $T^{\rm new}$ has the required
character $\psi(x+y)$. This short-root sign must be corrected before
comparing functional equations.
The usual equivariance of the uncorrected theta integral gives a map from
\(\Theta(\tau_1^\vee\boxtimes\tau_2^\vee)\) to the induced Whittaker
representation for $\psi(-x+y)$. Its Hom space has dimension one by the twisted-Jacquet
module computation for split theta correspondence
\cite[Proposition 4.1 and Corollary 4.2]{GTT}.  Since the assumed
small quotient \(\pi\) is generic, its Whittaker embedding supplies a
nonzero map in this one-dimensional space.  Thus the integral map factors
through \(\pi\). The conjugation above then places $W_r$ in the prescribed
$\psi(x+y)$ Whittaker model of the same representation. Its nonvanishing
follows also from the diagonal calculation below. This argument does not identify a generic big-theta
subquotient with a nongeneric small quotient.

\paragraph{Invariance under \(\mathbf K_1(m;e)\).}
Set \(l=m-e\), so \(l\geq m_i\), \(l\geq e\), and \(2l\geq m\).
The upper unipotents in the symplectic part of this group have
\[
 B=\begin{pmatrix}b&c\\d&b\end{pmatrix},\quad
 b,d\in\mathcal O,\quad c\in\mathfrak p^{-l}.
\]
Their Weil phase on \((u,v)\) is
\(c\det u+b\,b_X(u,v)+d\det v\), which is integral on the support of
\(\varphi\).  Thus they fix \(\varphi\).

The Levi elements are \(A^\natural\), with
\(A=\left(\begin{smallmatrix}a&b\\c&d\end{smallmatrix}\right)
\in K_0(l)\) and \(d\in1+\mathfrak p^e\).  Their argument substitution is
\[
 (u,v)\longmapsto
 ((au-cv)/\det A,(-bu+dv)/\det A).
\]
It preserves all support conditions; its effect on \(u_{12}\) is
congruent to multiplication by \(d^{-1}\) modulo \(\mathfrak p^e\).
Hence these elements fix \(\varphi\) as well.

For the lower unipotents, write
\[
 C=\begin{pmatrix}c&d\\f&c\end{pmatrix},\quad
 c\in\mathfrak p^l,\ d\in\mathcal O,\ f\in\mathfrak p^m.
\]
The Fourier support of \(\varphi\) has first component \(y\) satisfying
\[
 y_{11}\in\mathfrak p^{-m_1},\quad
 y_{22}\in\mathfrak p^{-m_2},\quad
 y_{12}\in\mathfrak p^{-l},\quad
 y_{21}\in\varpi^{-e}\mathcal O^\times,
\]
and second component in \(M_2(\mathcal O)\).  Thus
\(\det y\in\mathfrak p^{-m}\) and
\(b_X(y,y')\in\mathfrak p^{-l}\).  Fourier conjugation therefore makes
the lower-unipotent phase integral too.

These elements generate the symplectic part.  To see this directly, if the
lower-right \(2\times2\) block of \(k\) is not invertible, multiplication
by the Weyl element in the middle \(\mathrm{SL}_2(\mathcal O)\), itself a
product of the preceding root elements, makes it invertible.  Indeed
\(k_{44}\) is a unit, and the middle \(2\times2\) block is invertible
modulo \(\mathfrak p\).  For an invertible lower-right block, block Gaussian
elimination factors \(k\) as upper unipotent, Levi, lower unipotent of
the displayed forms.  The bottom-left lower-unipotent bound uses precisely
\(\mathfrak p^{2l}\subseteq\mathfrak p^m\).  Thus this argument includes
the endpoint \(m=2e\).

Finally, for \(t\in\mathcal O^\times\), take
\(d_t=\operatorname{diag}(t,t,1,1)\) and \(h_t=(1,\operatorname{diag}(t,1))\).
Then \(\mathcal W(d_t,h_t)\varphi(u,v)=\varphi(u\operatorname{diag}(t,1),
v\operatorname{diag}(t,1))=\varphi(u,v)\), and \(\xi\) is fixed by
right translation by \(h_t\).  Removing \(d_{\mu(k)}\) reduces an arbitrary
\(k\in\mathbf K_1(m;e)\) to its symplectic part.  Equation
\eqref{theta-integral} consequently gives the asserted full-group
invariance of \(W_r\).

\paragraph{The complete Fourier calculation.}
Put \(\chi=\omega^{-1}\), and
\[
 G(\chi)=\int_{\mathcal O^\times}\chi(x)\psi(\varpi^{-e}x)\,dx.
\]
Additive Haar measure gives \(\mathcal O\) volume one.  Set
\(h_m=(j_{m_1},j_{m_2})\), and let
\(\varphi^c=\mathcal W(J_m,h_m)\varphi\).  For
\(x=\left(\begin{smallmatrix}a&b\\c&d\end{smallmatrix}\right)\), write
\[
 T(x)=h_m^{-1}x=
 \begin{pmatrix}\varpi^{-m_1}d&-\varpi^{-m}c\\-b&\varpi^{-m_2}a\end{pmatrix}.
\]
Block multiplication, followed by change of variables in the Fourier
transform, gives
\[
 \varphi^c(u,v)=q^{2m}\widehat\varphi(-T(v),T(u)).
\]
For completeness, the symplectic part of \(J_m\) is
\(A^\natural j(-w_2)\) with \(A=\varpi^m j_0\).
Its Levi factor contributes \(q^{4m}\), the similitude extension contributes
\(q^{2m}\), and the Fourier change of variables contributes \(q^{-4m}\).
The remaining arguments are \((-T(v),T(u))\), as displayed.

The three unrestricted lattice integrations in the first component have
volume \(q^{-(m+l)}\).  The fourth is the elementary Gauss integral
\[
 \int_{\mathcal O^\times}\chi(b)\psi(-b y_{21})\,db
 =G(\chi)\chi(-\varpi^e y_{21})^{-1}
       \mathbf1_{\varpi^{-e}\mathcal O^\times}(y_{21}).
\]
The second component is self-dual.  Consequently the exact answer is
\begin{align}
 \varphi^c(u,v)={}&q^eG(\omega^{-1})\omega(-\varpi^e v_{12})
 \mathbf1_{\left(\begin{smallmatrix}
 \mathfrak p^{m_2}&\mathcal O\\
 \mathfrak p^m&\mathfrak p^{m_1}
 \end{smallmatrix}\right)}(u)
 \mathbf1_{\left(\begin{smallmatrix}
 \mathcal O&\varpi^{-e}\mathcal O^\times\\
 \mathfrak p^e&\mathcal O
 \end{smallmatrix}\right)}(v).\label{theta-fourier}
\end{align}
In particular the correction changes both lower-left support bounds, not
only a power of \(q\).

Define \(\xi_i^c(g)=\omega(\det g)^{-1}\xi_i(gj_{m_i})\).
Equivariance of the integral and its similitude character now give exactly
\[
 \mathcal D_m T_{\xi,\varphi}=T_{\xi^c,\varphi^c}.
\]
There is no missing uniformizer scalar with the explicit definition of
\(\mathcal D_m\) used here.

\paragraph{Bruhat cells and their contributions.}
For an integer \(i\), let
\(\varphi_i(u,v)=\varphi(ua_i,va_i)\),
\(\xi^i=\xi_1\boxtimes R(a_i)\xi_2\), and
\(K_i=\operatorname{Int}(1,a_i)K\).  Then
\[
 T_{\xi,\varphi}(A_i)=q^{-2i}T_{\xi^i,\varphi_i}(1).
\]
The same identity applies to \(\varphi^c,\xi^c\).
The rank-one Bruhat decompositions give cells
\(N_XT_X^1wN_wK_i\), with
\(w\in\{1,j_0\}\times\{1,j_0\}\).  The nontrivial Weyl coordinates
satisfy
\(b_1\in\mathfrak p^{1-m_1}\) and
\(b_2\in\mathfrak p^{1-m_2+i}\), respectively.  Unit factors do not affect
any valuation assertion below.

On the first nonidentity cell, \(u=h^{-1}E_{12}\) has entries of the form
\(u_{22}=t,\ u_{12}=-b_1t\); on the second,
\(u_{11}=-t,\ u_{12}=-b_2t\).  On the cell with both Weyl elements its
nonzero entries, up to signs and exchange of the labels \(b_1,b_2\), have
the form \(t,b_1t,b_2t,b_1b_2t\), with \(u_{21}=t\).
For the original \(\varphi_i\), the first two cases force
\(u_{12}\in\mathfrak p\), contradicting its unit support.  In the last
case, \(\det u=0\), the diagonal support, and \(u_{12}\in\mathcal O^\times\)
force \(u_{21}\in\mathfrak p^{m-i}\).  The two bounds on \(b_i\) then
force \(u_{12}\in\mathfrak p^2\), again impossible.  Thus all nonidentity
cells vanish for the original function.

For \(\varphi_i^c\), all three nonidentity cells instead have
\(u_{12}\in\mathfrak p\).  In its first and second cases this follows
from the preceding displayed diagonal bounds, and in its last case from
\(u_{21}\in\mathfrak p^{m-i}\).  Replacing \(v\) by \(v-xu\), for
\(x\in\mathfrak p^{-1}\), preserves the support of \(\varphi_i^c\)
and its character: the upper-right entry changes by an element of
\(\mathcal O\), which does not change
\(\omega(-\varpi^e v_{12})\); the other three bounds follow from
\(m_1,m_2\geq1\) and \(m-1\geq e\).  Left translation of \(h\) by
\((n(x),1)\) makes exactly this replacement and multiplies \(\xi^c(h)\)
by \(\psi(x)\).  Choosing \(x\in\mathfrak p^{-1}\) with
\(\psi(x)\ne1\) proves that every such orbit integral is zero.

It remains to compute the identity Weyl cell.  Representatives can be
written
\[
 h=(\varpi^a n(x)a_s,a_t),\quad t=-s-2a,\qquad
 h^{-1}z_0=\varpi^aE_{12}\ \oplus\
 \begin{pmatrix}\varpi^{-s-a}&-\varpi^a x\\0&\varpi^{s+a}\end{pmatrix}.
\]
For \(\varphi_i\), the conditions are \(a=0\), \(0\leq s\leq i\),
and \(x\in\mathcal O\).  For \(\varphi_i^c\), they are
\(a\geq0\), \(0\leq s+a\leq i\), and
\(x\in\varpi^{-e-a}\mathcal O^\times\).  If \(a\geq1\), the same
translation by \(\mathfrak p^{-1}\) preserves the conjugate Schwartz
function and annihilates its orbit integral.  Thus only \(a=0\) remains
in both computations.

For \(a=0\), the correct residue class for \(x\) is
\[
 x\pmod{\mathfrak p^{d_s}},\qquad d_s=\min(s,i-s).
\]
Indeed the two upper unipotents in \(K_i\), together with left
\(N_\Delta\), identify translations by
\(\mathfrak p^s+\mathfrak p^{i-s}\).  Moreover
\[
 \operatorname{vol}(N_\Delta\cap\operatorname{Int}(h)K_i)
   =q^{-M_s},\qquad M_s=\max(s,i-s).
\]
Since \(d_s+M_s=i\), the original sum has total coefficient
\(q^{-2i}q^{d_s+M_s}=q^{-i}\).  The character \(\psi(x)\) is trivial
on its original support \(\mathcal O\).

For the conjugate function the finite sum is instead
\[
 \sum_{x\in\varpi^{-e}\mathcal O^\times/\mathfrak p^{d_s}}
       \psi(x)\omega(\varpi^ex)
   =q^{d_s+e}G(\omega).
\]
The standard same-additive-character Gauss identity is
\(G(\omega^{-1})G(\omega)=\omega(-1)q^{-e}\).
Here is a direct verification, including \(e=1\).  For any character
\(\chi\) of conductor \(e>0\), substitute \(x=uy\) into the product of
its two Gauss integrals.  The integral over \(y\in\mathcal O^\times\) is
\[
 \int_{\mathcal O^\times}\psi(\varpi^{-e}y(u+1))\,dy
 =\mathbf1_{\mathfrak p^e}(u+1)
       -q^{-1}\mathbf1_{\mathfrak p^{e-1}}(u+1).
\]
The first resulting integral over \(u\) is \(\chi(-1)q^{-e}\).
The second is zero by primitivity of \(\chi\): for \(e\geq2\) this is
character orthogonality on \(-1+\mathfrak p^{e-1}\), and for \(e=1\)
it is orthogonality on all of \(\mathcal O^\times\).
Combining this with
\eqref{theta-fourier} proves the exact convolution identities
\begin{align}
 T_{\xi,\varphi}(A_i)
   &=q^{-i}\operatorname{vol}(K)
        \sum_{s=0}^i\xi_1(a_s)\xi_2(a_{i-s}),\label{theta-conv}\\
 T_{\xi^c,\varphi^c}(A_i)
   &=q^{-i+e}\omega(-1)\operatorname{vol}(K)
        \sum_{s=0}^i\xi_1^c(a_s)\xi_2^c(a_{i-s}).\label{theta-convc}
\end{align}
Both sides are zero when \(i<0\).  This proves all the Bruhat-cell
cancellations needed for these formulas, including \(m=2e\).

\paragraph{Oldforms and epsilon factors.}
The inverse translation used above is important:
\[
 \xi_2=R(a_{-r})v_2\in\tau_2^{K_1(n_2+r)},\qquad
 Z_0(s,\xi_2)=q^{-r(s-1/2)}L(s,\tau_2).
\]
The first assertion follows by conjugating \(K_1(n_2+r)\) by \(a_r\).
The second follows by changing variables in its one-dimensional Mellin
integral.  Also \(j_{n_2+r}a_{-r}=j_{n_2}\), so
\(\xi_2^c=c_{n_2}v_2\), independently of \(r\).

Here is an explicit check of the remaining signs.  For a normalized GL(2)
newvector \(v\) for \(\psi_0\), define
\(c_nv(g)=\omega(\det g)^{-1}v(gj_n)\).  With the usual functional
equation using \(\widetilde v(g)=v(w_2{}^tg^{-1})\), one obtains
\[
 Z_0(s,c_nv)=\omega(-1)\epsilon(1/2,\tau,\psi_0)L(s,\tau^\vee).
\]
For example on the Mellin torus,
\(c_nv(a(t))=\omega(-1)\widetilde v(a(-t\varpi^{-n}))\);
the unit \(-1\) can be removed using the original newvector's diagonal
unit invariance, and the functional equation supplies the displayed
identity.  Since
\(\epsilon(1/2,\tau_2,\psi^{-1})=
 \omega(-1)\epsilon(1/2,\tau_2,\psi)\), it follows that
\[
 Z_0(s,\xi_1^c)Z_0(s,\xi_2^c)
 =\omega(-1)\epsilon(1/2,\tau_1,\psi)
       \epsilon(1/2,\tau_2,\psi)
       L(s,\tau_1^\vee)L(s,\tau_2^\vee).
\]
Thus the $\omega(-1)$ from the Gauss product in
\eqref{theta-convc} cancels the sign from the opposite GL(2)
Whittaker characters for the uncorrected function $T$.
The correction to its short-root character supplies the final sign.
Since $d$ commutes with $A_i$, one has $T^{\rm new}(A_i)=T(A_i)$.
Moreover $J_m d=-dJ_m$ and $T(gd)=\omega(-1)T(g)$, so
\[
 \D_m T^{\rm new}(A_i)=\omega(-1)\D_m T(A_i).
\]
Mellin summation of \eqref{theta-conv} and \eqref{theta-convc}, followed
by division by $\operatorname{vol}(K)$, therefore proves
\eqref{theta-first} and the signed identity \eqref{theta-second}.
\end{proof}

\paragraph{Scope of the result.}
The explicit local calculation above addresses ramified central character
and assumes a generic small split-theta quotient.  The case \(e=0\) is
covered by the established paramodular theory (or by a separate unramified
version of the split calculation).  This result does not prove that every
generic parabolic constituent is a small split-theta lift.  In particular
the generic constituent of a reducible induction may differ from its
nongeneric small-theta quotient, as in the Steinberg example in
\cite[Theorem 8.2(v), Lemma 5.2(b)(iii)]{GTT}.  A ramified similitude
twist of \(\mathrm{St}_{\mathrm{GSp}_4}\), whose spin parameter is
\(\chi\otimes\mathrm{Sp}_4\), is not obtained from a direct sum of two
two-dimensional parameters.  Such representations are treated by the separate \(L=1\) argument below.

\subsection{Klingen induction with a special block}\label{sec:klingen-special}

The split-theta hypothesis does not exhaust the ramified-center case with
nontrivial spin factor.  The additional family is handled by an induced
section on one compact double coset.  This follows the method of
Roberts--Schmidt \cite[Lemma 5.4.1 and Theorem 5.4.2]{RS}; the compact
character and the conjugating element below are adapted to the present
quasi-paramodular group.

Write $\mathrm{St}_\nu=\mathrm{St}_{\mathrm{GL}_2}\otimes(\nu\circ\det)$.
Use $Q=\operatorname{Stab}_G(Fe_1)$ and its Levi coordinates
$\operatorname{diag}(a,A,\det(A)/a)$.  Our normalized Klingen induction
$I_Q(\chi,\tau)$ consists of smooth functions with values in $\tau$ and
transformation law
\begin{equation}\label{eq:klingen-induction}
 f(qx)=|a^2/\det A|\,\chi(a)\tau(A)f(x),\qquad
 q=\begin{pmatrix}a&*&*\\0&A&*\\0&0&\det(A)/a\end{pmatrix}\in Q.
\end{equation}
These are the Klingen coordinates of \cite[\S5.4]{RS}, with the signs
adjusted to $J$, and agree with $I_{Q(Z)}$ of \cite[\S5]{GTT} after a
symplectic change of basis.  Explicitly, with their paired basis
$(e_1,e_2,f_1,f_2)$, use the identification with our basis
$(e_4,e_3,e_1,e_2)$; their line $Z=Ff_1$ becomes $Fe_1$.
In particular the inducing character is
evaluated at $q_{11}$, and the central character is $\chi\omega_\tau$.

\begin{proposition}[A compact section at conductor level]
\label{prop:klingen-section}
Let $\nu$ be unramified and $\chi$ ramified, put $e=a(\chi)>0$, and set
$\pi=I_Q(\chi,\mathrm{St}_\nu)$.  Then $\pi$ is irreducible and generic,
its central character is $\omega=\nu^2\chi$, and
\[
 \phi_\pi=(\nu\boxtimes S_2)\oplus(\nu\chi\boxtimes S_2),\qquad
 a(\phi_\pi)=2e+1.
\]
There is a nonzero $K_1(2e+1;e)$-fixed vector in $\pi$.
\end{proposition}
\begin{proof}
The irreducibility assertion is \cite[Lemma 5.1(b)]{GTT}: its exceptions
are $\chi=1,|\cdot|^{2},|\cdot|^{-2}$, all unramified.  Genericity and
the parameter formula follow from \cite[Proposition 13.1(iv) and
proof of Proposition 13.2, observation (c)]{GTT}.  If the chosen inducing data are outside the chamber
used in Proposition 13.1(iv), first apply the isomorphism in
\cite[Lemma 5.1(c)]{GTT}; this exchanges the two parameter summands
and leaves their direct sum unchanged.  The unramified special block has conductor one; the
ramified block has no inertia invariants and conductor $2a(\chi)=2e$.
Also $a(\omega)=e$, since $\nu$ is unramified.

Put $m=2e+1$, $l=e+1$, $K=K(m;e)$, and
$\lambda(k)=\omega(k_{44})=\chi(k_{44})$.  This is the character of
Proposition~\ref{prop:character}.  Choose a nonzero vector $v$ in
$\mathrm{St}_\nu$ fixed by
\[
 \mathcal I=K_0(\mathfrak p)
 =\left\{\begin{pmatrix}a&b\\c&d\end{pmatrix}\in\GL_2(\OO):
 c\in\mathfrak p\right\}.
\]
One may choose it explicitly in the usual model
$\mathrm{St}=C^\infty(\mathbf P^1(F))/\C$ as the class of the
characteristic function of $\OO$ in the affine coordinate $x/y$.
For $\left(\begin{smallmatrix}a&b\\c&d\end{smallmatrix}\right)\in \mathcal I$,
the fractional linear map $(ax+b)/(cx+d)$ preserves $\OO$, as does
its inverse: $a,d$ are units and $c\in\mathfrak p$.
Thus this class is $\mathcal I$-fixed and is nonzero because the function
is not constant.  The twist $\nu(\det A)$ is one on $\mathcal I$.
This is also the level-one vector furnished by Casselman's theorem
\cite{Casselman}.

Set $c=\varpi^{-1}$ and
\[
 u(c)=1+cE_{13}+cE_{24},\qquad
 w=\begin{pmatrix}0&0&0&-1\\0&1&0&0\\0&0&1&0\\1&0&0&0\end{pmatrix},
 \qquad g=w u(-c).
\]
Both $u(c)$ and $w$ preserve $J$, and $g(e_4+ce_2)=-e_1$.
We check the compatibility needed to prescribe $f(g)=v$ with support
$QgK$.  Let $k\in K$ and $q=gkg^{-1}\in Q$, and put
$h=u(-c)ku(c)$.  Since $w^{-1}e_1=-e_4$, membership $q\in Q$
implies $h_{34}=0$.  Direct multiplication gives
\begin{equation}\label{eq:klingen-stabilizer}
 \begin{split}
 a=q_{11}&=k_{44}+c k_{42},\\
 A=(q_{ij})_{2\leq i,j\leq3}
 &=\begin{pmatrix}
 k_{22}-c k_{42}&k_{23}+c k_{21}-c k_{43}-c^2 k_{41}\\
 k_{32}&k_{33}+c k_{31}
 \end{pmatrix},\\
 0=h_{34}&=k_{34}+c k_{32}.
 \end{split}
\end{equation}
The final equation and $k_{34}\in\OO$ imply $k_{32}\in\mathfrak p$.
The matrix ideals defining $K$ give
\[
 c k_{42},c k_{21},c k_{43},c k_{31}\in\mathfrak p^e,
 \qquad c^2 k_{41}\in\mathfrak p^{2e-1}\subset\OO.
\]
Thus $A$ is integral with lower-left entry in $\mathfrak p$.
Moreover $a\equiv k_{44}\pmod{\mathfrak p^e}$, so $a$ is a unit,
and symplectic similitude on the middle Levi block gives
$\det A=\mu(q)=\mu(k)\in\OO^\times$.  Hence $A\in \mathcal I$,
$|a^2/\det A|=1$, and
\[
 |a^2/\det A|\chi(a)\mathrm{St}_\nu(A)v
       =\chi(k_{44})v=\lambda(k)v.
\]

Define $f$ to be zero off $QgK$, and on that double coset define
\begin{equation}\label{eq:klingen-section}
 f(qgk)=|a^2/\det A|\chi(a)\mathrm{St}_\nu(A)
                    \lambda(k)v.
\end{equation}
The compatibility just proved makes this independent of the
decomposition.  The image of $gK$ in $Q\backslash G$ is compact and
open, so extension by zero is smooth and belongs to the induced model.
It has $f(g)=v\ne0$ and $R(k)f=\lambda(k)f$ for every $k\in K$.
Consequently $f$ is fixed by $K_1(m;e)$.
No division by $2$ or condition on the order of $\chi$ was used; the
estimate $2e-1\geq1$ includes $e=1$ and residue characteristic two.
\end{proof}

\begin{corollary}[The two integrals for the special family]
\label{cor:klingen-integrals}
For $\pi$ in Proposition~\ref{prop:klingen-section}, put $n=2e+1$.
The space $V_\pi(n)$ is a line, and its unique normalization $W_\pi$
satisfies
\[
 \Xi(s,W_\pi)=L(s,\phi_\pi),\qquad
 \Xi(s,\D_nW_\pi)=q^e\omega(-1)
       \varepsilon(1/2,\phi_\pi,\psi)L(s,\phi_\pi^\vee).
\]
In particular,
\[
 L(s,\phi_\pi)=(1-\nu(\varpi)q^{-s-1/2})^{-1},\qquad
 W_\pi(a(\varpi^r u))=
 \begin{cases}\nu(\varpi)^r q^{-2r},&r\geq0,\ u\in\OO^\times,\\
 0,&r<0.
 \end{cases}
\]
\end{corollary}
\begin{proof}
The independent comparison in Theorem~\ref{thm:seesaw-comparison}
gives $n'_\pi=n$ and
$\varepsilon'_\pi=\omega(-1)\varepsilon(1/2,\phi_\pi,\psi)$.
For this family its proof uses Whittaker--Shalika theta correspondence
and period identities, and does not use the present existence or
integral assertion.
The induced section above gives a nonzero vector in $V_\pi(n)$,
because $\pi$ is irreducible generic and hence isomorphic to its
Whittaker model.  Analytic minimality and uniqueness in
Theorem~\ref{thm:analytic-minimality} makes
$W\mapsto\Xi(s,W)/L(s,\pi)$ an injective map from this nonzero
space to $\C$.  Normalize its value to one.  The shifted functional
equation \eqref{eq:shiftedFE} at $m=n'_\pi$ gives the second identity.
Finally the unramified special block gives the displayed Euler factor,
and \eqref{eq:diagonal} gives the diagonal values.
This deduction uses the compact section for existence; comparison of
local factors alone would not supply it.
\end{proof}

\begin{proposition}[Exhaustive coverage]\label{prop:coverage}
Every irreducible generic $\pi$ with ramified central character and
$L(s,\phi_\pi)\ne1$ either is a generic small split-theta lift, as
in Proposition~\ref{prop:split-theta-existence}, or is isomorphic to
$I_Q(\chi,\mathrm{St}_\nu)$ with $\nu$ unramified and $\chi$ ramified.
\end{proposition}
\begin{proof}
Gan--Takeda \cite[Theorem 1.1(iii) and Table 1, NDS(a)]{GTT}
classify the generic representations outside the small split-theta
image.  In the nondiscrete case the spin parameter is
$\rho\oplus\rho\chi$ with $\rho$ an irreducible two-dimensional
representation of $W_F\times\mathrm{SL}_2(\C)$.
There are two possibilities.  If $\rho$ is an irreducible
two-dimensional Weil representation, then $\rho^I=0$ and
$(\rho\chi)^I=0$, so the spin factor is one.  Indeed inertia
invariants are Weil stable; if nonzero, irreducibility would make
inertia trivial, forcing a one-dimensional representation of the
cyclic unramified Weil quotient.
Otherwise $\rho=\mu\boxtimes S_2$, and the spin factor is
\[
 L(s+\tfrac12,\mu)L(s+\tfrac12,\mu\chi).
\]
It is nontrivial precisely when at least one of $\mu,\mu\chi$ is
unramified.  Since the multiplier $\mu^2\chi$ is ramified,
exactly one is unramified, and $\chi$ is ramified.
The representation in this row is $I_Q(\chi,\mathrm{St}_\mu)$,
which is irreducible by \cite[Lemma 5.1(b)]{GTT}.
If $\mu$ is ramified, use the isomorphism
\[
 I_Q(\chi^{-1},\mathrm{St}_{\mu\chi})
       \simeq I_Q(\chi,\mathrm{St}_\mu)
\]
of \cite[Lemma 5.1(c)]{GTT}.  This makes the first inducing
Steinberg twist unramified, as required.

In the remaining, discrete-series, cases the spin transfer is a
discrete-series representation of $\GL_4$, so its parameter is
$\rho\boxtimes S_d$ with $d\dim\rho=4$ and $\rho$ Weil irreducible.
If $\dim\rho>1$, its inertia invariants vanish.  If $\dim\rho=1$,
then $d=4$ and ramification of the multiplier $\rho^2$ forces
$\rho$ ramified.  Both cases have spin factor one, contrary to the
hypothesis.  Finally a generic small split-theta quotient has generic
inputs by \cite[Corollary 4.2]{GTT}.  These cases exhaust the claim.
\end{proof}

\begin{remark}[A special-block example]
For $F=\Q_5$ take the tame character with $\chi(5)=1$ and
$\chi(2)=i$ on $\mathbf F_5^\times$.
Then $I_Q(\chi,\mathrm{St})$ has $e=1$, $n=3$, and
$L(s,\phi_\pi)=(1-5^{-s-1/2})^{-1}$.  It lies outside the small
split-theta image: the two nonisomorphic irreducible summands
$1\boxtimes S_2$ and $\chi\boxtimes S_2$ have determinants $1$
and $\chi^2$, whereas split-theta summands would each have
determinant $\chi$.  Proposition~\ref{prop:klingen-section}, with
$c=5^{-1}$, constructs the missing level-three vector.  The example
also shows why Weil irreducibility must be distinguished from
irreducibility on $W_F\times\mathrm{SL}_2(\C)$ in the coverage argument.
\end{remark}

\section{Finite support and balanced averages}\label{sec:finite-support}

\subsection{Finite diagonal support when both analytic factors are one}

Assume $e>0$, $L(s,\pi)=L(s,\pi^\vee)=1$, and
$W\in V_\pi(m)$.  Put $C=D_mW$, $\Omega=\omega_\pi(\varpi)$,
$W_r=R(h^{-r})W$, $C_r=R(h^{-r})C$, and $X=q^{-s}$.
Write
\[
 H_r(X)=\Xi(s,W_r)=\sum_{j\ge0}h_{r,j}X^j,
 \qquad h_{r,j}=q^{3j/2}W_r(a'(\varpi^j)).
\]
The following is the exact translated quasi identity:
\begin{equation}
\begin{split}
 Z(s,W_r)=H_r(X)+\sum_{a=1}^r\Omega^{-a}q^{-2a}X^{-2a}
 \left((1-q^{-1})\sum_{j\ge a}h_{r-a,j}X^j
             -q^{-1}h_{r-a,a-1}X^{a-1}\right).
\end{split}\tag{F1}
\end{equation}
The $a=0$ term is $H_r$ itself, not its image under the truncated
operator used for the nonzero shells.  To verify (F1), the cutoff limits
$z$ to $\mathfrak p^{-r}$.  On $v(z)=-a<0$, the middle
$\mathrm{SL}_2$ decomposition gives
\[
 W_r(a'(t)\bar n'(z))
 =\Omega^{-a}\psi(t/z)W_{r-a}(a'(t\varpi^{2a})).
\]
The unit integral and the shell volume give respectively
$q^a(1-q^{-1})$ if $v(t)+a\ge0$, $-q^{a-1}$ if
$v(t)+a=-1$, and zero otherwise.  Substituting
$j=v(t)+2a$ gives (F1), including the factor $q^{-2a}$.

\begin{lemma}[Finite support]
Under these hypotheses, both arrays
\[
 \{W(h^{-r}a'(\varpi^j))\}_{r,j\ge0},\qquad
 \{C(h^{-r}a'(\varpi^j))\}_{r,j\ge0}
\]
have finite support.
\end{lemma}
\begin{proof}
The fractional-ideal theorem makes every $Z(s,W_r)$ a Laurent
polynomial in $X$.  Induction using (F1) shows that $H_r$ is a Laurent
polynomial; its nonnegative valuation support makes it a polynomial.
The coquasi shell formula (R9) proves the same assertion directly for
$\Xi(s,C_r)$.

For each nonzero $H_r$, let $b_r=\deg H_r$.  Suppose that infinitely
many rows are nonzero.  Then $b_r+2r$ has arbitrarily large strict
record values.  At a strict record index $r$, every off-diagonal term
of (F1) has degree at most
\[
 b_j-2(r-j)<b_r\qquad(j<r).
\]
Consequently $\deg_X Z(s,W_r)=b_r$.  Strictness here is essential:
an equality of record values would not exclude cancellation.

The coquasi expansion gives
$Z(s,C_r)\in X^{-r}\mathbb C[X]$.  The functional equation and
$C_r=\Omega^rD_{m-2r}W_r$ identify $Z(1-s,C_r)$ with a nonzero
constant times
\[
 X^{n'_\pi-m+2r}Z(s,W_r).
\]
The largest $X$-exponent on the left is at most $r$.  At a strict
record index this gives
\[
 b_r+r\le m-n'_\pi.
\]
In particular the record indices are bounded, a contradiction.
Thus only finitely many $H_r$ are nonzero, and each is a polynomial.

Let $\mathcal J$ be their finite set of indices.  If $W=0$ there is
nothing to prove; otherwise torus injectivity makes $\mathcal J$
nonempty.  For
\[
 r>\max_{j\in\mathcal J}(j+b_j+1)
\]
every tail and boundary term in (F1) vanishes, and $H_r=0$ as well.
Thus $Z(s,W_r)=0$, and the functional equation gives
$Z(s,C_r)=0$.  In (R9), the finite shell terms have distinct strictly
negative powers of $X$, whereas $\Xi(s,C_r)$ has only nonnegative
powers.  Therefore $\Xi(s,C_r)=0$.  All remaining coquasi rows are
polynomials, proving finite support of the second array.
\end{proof}

\subsection{Direct balancedness of the two interior averages}

Assume $m>2e>0$, and write $l=m-e$.  Thus
$l-1\ge e$, $l\ge2$, and $m-1\ge l$.
For a $2\times2$ matrix $B$ with $Bw_2$ symmetric write
$n(B)=\left(\begin{smallmatrix}I&B\\0&I\end{smallmatrix}\right)$;
write $\bar n(C)$ for the corresponding lower unipotent.
Use exactly the unnormalized sums in (H5):
\[
 F=\Gamma W
 =\sum_{x\in\mathfrak p^{l-1}/\mathfrak p^l}
       \sum_{y\in\mathfrak p^{m-1}/\mathfrak p^m}
 R\left(\bar n\begin{pmatrix}x&0\\y&x\end{pmatrix}\right)W,
\]
and, for $B_0\in V^c(m)$,
\[
 G=\Gamma^\iota B_0
 =\sum_{x\in\mathfrak p^{m-1}/\mathfrak p^m}
       \sum_{y\in\mathfrak p^{e-1}/\mathfrak p^e}
 R\left(\bar n\begin{pmatrix}x&y\\0&x\end{pmatrix}\right)B_0.
\]
Each is a sum of $q^2$ terms.

\begin{lemma}[The balancedness needed in (H7)]
The vector $F$ is $0$-balanced and $D_mF$ is $(e+1)$-balanced.
The vector $G$ is $(e-1)$-balanced and its normalized conjugate
in the original representation is $1$-balanced.
\end{lemma}
\begin{proof}
Use the exact block identity
\[
 \bar n(C)^{-1}n(B)\bar n(C)
 =\begin{pmatrix}I+BC&B\\-CBC&I-CB\end{pmatrix}.       \tag{F2}
\]
First let
\[
 C=\begin{pmatrix}x&0\\y&x\end{pmatrix},\quad
 x\in\mathfrak p^{l-1},\ y\in\mathfrak p^{m-1},\qquad
 B=\begin{pmatrix}a&b\\0&a\end{pmatrix},\quad
 a\in\mathfrak o,\ b\in\mathfrak p^{1-l}.
\]
Then
\[
 BC=\begin{pmatrix}ax+by&bx\\ay&ax\end{pmatrix},\quad
 CBC=\begin{pmatrix}ax^2+bxy&bx^2\\
                  2axy+by^2&ax^2+bxy\end{pmatrix}.
\]
The diagonal entries of $BC$ and $CB$ lie in $\mathfrak p^e$,
their upper-right entries are integral, and their lower-left entries
lie in $\mathfrak p^l$.  In $CBC$ the diagonal entries lie in
$\mathfrak p^l$, the upper-right entry is integral, and the lower-left
entry lies in $\mathfrak p^m$.  These assertions use precisely
$2l-2\ge l$, $m-1\ge l$, $m+l-2\ge m$, and $m+e-1\ge m$.
Thus (F2) belongs to $K_1(m;e)$, including its condition on entry
$44$.  Every individual summand defining $F$ is therefore fixed by
$N_3(\mathfrak o)$ and $Z^J(\mathfrak p^{1-l})$.
The lower Siegel unipotent is abelian.  Averaging gives invariance
under $\bar N_3(\mathfrak p^{l-1})$, while
$\bar N'(\mathfrak o)$-invariance is inherited from $W$.
This proves the four invariances needed for $F$.

For $G$, take instead
\[
 C=\begin{pmatrix}x&y\\0&x\end{pmatrix},\quad
 x\in\mathfrak p^{m-1},\ y\in\mathfrak p^{e-1},\qquad
 B=\begin{pmatrix}a&b\\0&a\end{pmatrix},\quad
 a\in\mathfrak p^{1-e},\ b\in\mathfrak p^{1-m}.
\]
Here $BC=CB$ has diagonal $ax\in\mathfrak p^l$ and integral
upper-right entry.  Moreover
\[
 CBC=\begin{pmatrix}ax^2&2axy+bx^2\\0&ax^2\end{pmatrix}
 \in\begin{pmatrix}\mathfrak p^m&\mathfrak p^e\\
                    0&\mathfrak p^m\end{pmatrix}.
\]
Consequently (F2) belongs to $K_1^c(m;e)$: in particular its
$33$ entry is $1-ax\equiv1\pmod{\mathfrak p^e}$.
Every summand defining $G$ is fixed by
$N_3(\mathfrak p^{1-e})$ and $Z^J(\mathfrak p^{1-m})$.
Averaging also gives invariance under
$\bar N_3(\mathfrak p^{m-1})$ and
$\bar N'(\mathfrak p^{e-1})$.  Hence $G$ is $(e-1)$-balanced.

Finally, conjugation by $j_0$ interchanges $\bar N_3$ with $N_3$
and $Z^J$ with $\bar N'$, up to signs.  Thus $D_0F$ is
$(1-l)$-balanced and $D_0G$ is $(1-m)$-balanced.  The identity
$D_m=R(a'(\varpi^{-m}))D_0$ increases the balance index by $m$.
This gives $e+1$ and $1$, respectively.  All conjugated elements
have similitude one, so the central twist introduces no extra
character.  The factor $2$ in (F2) only improves valuations in
residue characteristic two; no odd-residue-characteristic hypothesis
was used.
\end{proof}

\section{Exhaustivity of the corrected Hecke tables}\label{sec:hecke-tables}

Assume \(e>0\), \(m\geq2e\), and \(l=m-e\).  Put
\(K=\mathbf K_1(m;e)\), \(K^c=\mathbf K_1^c(m;e)\), and
\(\eta=\operatorname{diag}(\varpi^{-1},1,1,\varpi)\).
All residue variables below are chosen from fixed sets of representatives.
The root matrices and their lower counterparts follow Okazaki's convention \cite[\S4, p.~12]{Oka}.
In particular
\[
 n_2(x)n_3(y)z(z)=
 \begin{pmatrix}1&-x&y&z-xy\\0&1&0&y\\0&0&1&x\\0&0&0&1\end{pmatrix},
 \quad
 \bar n_2(x)\bar n_3(y)\bar z(z)=
 \begin{pmatrix}1&0&0&0\\-x&1&0&0\\y&0&1&0\\z+xy&y&x&1\end{pmatrix}.
\]
Changing the sign of a residue variable does not change any of the tables.

\paragraph{A Gaussian factorization and its indices.}
There is a unique factorization \(K=U^+LU^-\), where
\begin{align*}
 U^+&=n_2(\mathcal O)n_3(\mathcal O)z(\mathfrak p^{-l}),\\
 U^-&=\bar n_2(\mathfrak p^l)\bar n_3(\mathfrak p^l)
                   \bar z(\mathfrak p^m),\\
 L&=\{\operatorname{diag}(a,M,d):M\in\mathrm{GL}_2(\mathcal O),\
             d\in1+\mathfrak p^e,\ a=\det(M)/d\}.
\end{align*}
The block sizes in \(L\) are \(1,2,1\), and its similitude is
\(ad=\det M\).  Here is a direct elimination proof.  For \(k\in K\),
put \(d=k_{44}\), solve the last-row entries for
\(x=k_{43}/d\), \(y=k_{42}/d\), and
\(z=k_{41}/d-xy\), and remove the resulting \(U^-\) factor on the
right.  The asserted bound on \(z\) follows from \(2l\geq m\).
Symplecticity makes the first column of the remaining matrix vanish
except at its first entry.  Its last column then determines the unique
\(U^+\) factor.  The middle block remains integral and has unit determinant,
and symplecticity gives \(a=\det M/d\).  This proves existence and
uniqueness.  Haar measure in these coordinates is the product measure,
up to one fixed unit normalization.

The same proof applies with unrestricted \(d\in\mathcal O^\times\),
or with the condition \(k_{11}\in1+\mathfrak p^e\) instead of the
condition on \(k_{44}\).  In the latter case the Levi condition is
\(a\in1+\mathfrak p^e\), since the other contributions to \(k_{11}\)
lie in \(\mathfrak p^e\).  This variant is needed when transporting
\(K^c\) by \(J_m\): its preimage has the condition on \(k_{11}\), not
on \(k_{44}\).

Every diagonal element used below normalizes the three factors.  An
intersection of two such groups therefore factors componentwise by
uniqueness.  The subgroup index is the product of the two unipotent
lattice indices and the middle GL(2) index.  The latter indices are
\(q+1\) when one triangular entry is required to belong to
\(\mathfrak p\), and \(q(q+1)\) when it is required to belong to
\(\mathfrak p^2\).  These follow either from elementary projective lines
over \(\mathcal O/\mathfrak p^a\), or from its two GL(2) Bruhat cells.

Consequently the following are exact indices:
\begin{align*}
 [K:K\cap\eta^{\pm1}K\eta^{\mp1}]&=q^4,\\
 [K:K\cap A_{\pm1}KA_{\mp1}]&=q^2(q+1),\\
 [K^c:K^c\cap\eta K^c\eta^{-1}]&=q^3(q+1).
\end{align*}
For the first line, the changed unipotent depths are \(1,1,2\), and
the Levi factor is unchanged.  For the second, the changed radical
depths are those of \(n_3,z\) (or their lower counterparts), each by
one; the middle Levi index is \(q+1\).
For the last line, conjugate by \(J_m\).  The diagonal element becomes
\(\operatorname{diag}(1,\varpi,\varpi^{-1},1)\), up to inversion.
The intersection raises the \(U^+\) depth of \(n_3\) and the \(U^-\)
depth of \(\bar n_2\) each by one.  The middle GL(2) index is
\(q(q+1)\).  Its outer-torus congruence condition does not change the
index.  The two Hecke operators for \(\eta,\eta^{-1}\) on \(K^c\)
agree, since the outer Weyl element \(j_m''\) belongs to \(K^c\).

If \(m>2e\) and \(H=\mathbf K^c(m-1;e)\) denotes the full group used
in the character projector, then
\[
 [H:H\cap\mathbf K^c(m;e)]=q^2(q+1).
\]
Indeed conjugation by \(J_{m-1}\) identifies this intersection with
\(\mathbf K(m-1;e)\cap A_1\mathbf K(m;e)A_{-1}\).  Its changed
radical depths are those of \(n_3\) and \(\bar n_2\), each by one;
the middle Levi intersection is the index-\(q+1\) Borel congruence
subgroup.  This also proves the index for the corresponding kernels of
the character, since the torus-character quotient is the same on both
sides.

\paragraph{The corrected table for the boundary operator.}
The table for \(T_K(\eta)+T_K(\eta^{-1})\) is
\begin{align*}
 &\sum_{x,y\bmod\mathfrak p,\ z\bmod\mathfrak p^2}
 \pi\bigl(n_2(x)n_3(y)z(z\varpi^{-l})\eta^{-1}\bigr)\\
 &\qquad+
 \sum_{x,y\bmod\mathfrak p,\ z\bmod\mathfrak p^2}
 \pi\bigl(\eta\bar n_2(x\varpi^{l-1})
       \bar n_3(y\varpi^{l-1})\bar z(z\varpi^{m-2})\bigr).
\end{align*}
Both signs of \(\eta\) in Okazaki's equation \cite[(6.3)]{Oka} need reversal; its first
central exponent is \(-l\), which equals \(-e\) only at the boundary.
To check distinctness, write the second line as \(u^-\eta\), with
\(u^-\) in the appropriate lower Heisenberg group.  Comparison of its
first two root coordinates forces equality of \(x,y\) before the
central coordinate is compared.  The central comparison then forces
equality of \(z\bmod\mathfrak p^2\).  The upper case is identical.
There are \(q^4\) distinct cosets in each line, so the preceding index
calculation proves exhaustivity.  This coset table is retained as a
correction of Okazaki's table \cite[(6.3)]{Oka}.  The boundary exclusion in
Section~\ref{sec:corrected-hecke} uses the independent conductor
comparison and analytic lower bound, without a boundary Hecke recurrence.

\paragraph{The two quasi-Hecke tables.}
Put
\[
 \mathcal B_l=\left\{\begin{pmatrix}x&y\\0&x\end{pmatrix}:
 x\in\mathcal O,\ y\in\mathfrak p^{-l}\right\},\quad
 \widetilde{\mathcal B}_l=
 \left\{\begin{pmatrix}x&y\\z&x\end{pmatrix}:
 x,z\in\mathcal O,\ y\in\mathfrak p^{-l}\right\},
\]
and
\[
 \mathcal C_e=\left\{\begin{pmatrix}x&0\\y&x\end{pmatrix}:
 x\in\mathcal O,\ y\in\mathfrak p^e\right\},\quad
 \varpi^l\widetilde{\mathcal C}_e=
 \left\{\begin{pmatrix}x&z\\y&x\end{pmatrix}:
 x\in\mathfrak p^l,\ z\in\mathcal O,\ y\in\mathfrak p^m\right\}.
\]
The plus table is
\[
 \{n(B)A_1:B\in\widetilde{\mathcal B}_l/
                              \varpi\widetilde{\mathcal B}_l\}
 \ \sqcup\
 \{j'(1)n(B)A_1:B\in\mathcal B_l/\varpi\mathcal B_l\}.
\]
The minus table is
\[
 \{\bar n(C)A_{-1}:C\in\varpi^l\widetilde{\mathcal C}_e/
                                   \varpi^{l+1}\widetilde{\mathcal C}_e\}
 \ \sqcup\
 \{j'(1)\bar n(C)A_{-1}:C\in\varpi^l\mathcal C_e/
                                      \varpi^{l+1}\mathcal C_e\}.
\]
The extra right factor \(j'(1)\) in Okazaki's second minus cell \cite[\S6, pp.~24--25]{Oka} is
irrelevant to right \(K\)-cosets.  Each table has \(q^3+q^2\) terms.
Okazaki's definition of \(\widetilde{\mathcal C}_e\) \cite[\S6, pp.~24--25]{Oka} also requires
correction: its upper-right entry, before multiplication by
\(\varpi^l\), must be \(\mathfrak p^{-l}\), not \(\mathcal O\).
The actual matrix lattice has been specified above to remove this
ambiguity.  With the printed definition the upper-right residue choices
would all give the same coset.
Within either cell, the difference of two upper (respectively lower)
block unipotents belongs to the relevant intersection precisely when
all three (respectively two) residue coordinates agree.  Across the
two cells, the middle GL(2) quotient detects the Weyl element: in the
plus case the upper-right middle entry remains a unit, whereas the
intersection requires it to lie in \(\mathfrak p\); in the minus case
use the lower-left entry.  Thus these are pairwise distinct cosets.
The exact indices already computed prove exhaustivity and hence justify
the quasi-Hecke table used for (H8).

\paragraph{The corrected projector and co-Hecke tables.}
The projector table, with all weights trivial on these representatives,
is
\begin{align*}
 &\{n_2(x)n_3(y\varpi^{-e})\eta^{-1}:x,y\bmod\mathfrak p\}\\
 &\qquad\sqcup
 \{\bar n_2(x\varpi^{l-1})\bar n_3(y\varpi^{m-1})
              \bar z(u\varpi^{m-1}):x,y,u\bmod\mathfrak p\}.
\end{align*}
The factor \(\varpi^{-e}\) in the first cell is missing in Okazaki's table \cite[\S6, pp.~23--24]{Oka}.
Without it all \(q\) values of \(y\) give the same right coset.  To
obtain literal representatives in \(H\), multiply each member of the
first cell on the right by \(j_m''\); the result is
\(n_2(x)n_3(y\varpi^{-e})j_{m-1}''\).  Since \(j_m''\in K^c\),
the operator on \(V^c(m)\) is unchanged.  All these representatives
have \((3,3)\) entry one and therefore character weight one.

Within the first cell, conjugation by \(\eta\) changes the two
difference coordinates to valuations \(-1\) and \(-e-1\); comparison
with the root bounds \(0,-e\) in \(K^c\) forces the two residues to
agree.  Within the second cell, compare the lower-root depths
\(l,m,m\) successively.  Across the two cells, the \((1,1)\) entry of
the quotient is \(\varpi^{-1}(1+\mathfrak p)\), so it is not integral.
Indeed all correction terms have depth at least \(l-1\geq1\), since
\(m>2e\).  The \(q^2+q^3\) cosets are therefore distinct, and the
projector index proves exhaustivity.  The missing scaling has no effect
on the torus evaluation, because the Whittaker character is trivial on
\(N_3\).

Finally a complete table for \(T_{K^c}(\eta^{-1})=T_{K^c}(\eta)\) is
\begin{align*}
 &\{n_2(x)n_3(y\varpi^{-e})z(z\varpi^{-m})\eta^{-1}:
           x,y\bmod\mathfrak p,\ z\bmod\mathfrak p^2\}\\
 &\qquad\sqcup
 \{\eta\bar n_2(x\varpi^{l-1})\bar n_3(y\varpi^{m-1})
             \bar z(u\varpi^{m-1}):x,y,u\bmod\mathfrak p\}.
\end{align*}
For membership of the second cell, multiply on the right by \(j_m''\).
The identities \(\eta j_m''=j_m''\eta^{-1}\), and conjugation of its
three lower roots by \(j_m''\), express the result as \(k\eta^{-1}\)
with \(k\in K^c\).  The resulting positive root depths are
\(0,-e,1-m\), all allowed in \(K^c\).

Within each cell, successive root-coordinate comparisons give
distinctness exactly as in the projector case, with the first central
coordinate now taken modulo \(\mathfrak p^2\).  For clarity, write a
first-cell representative as \(U\eta^{-1}\), where
\(U=n_2(x)n_3(Y)z(Z)\), \(v(Y)\geq-e\), \(v(Z)\geq-m\), and a
second-cell representative as \(\eta\bar U\), where the three lower
coordinates of \(\bar U\) have depths \(l-1,m-1,m-1\).
The \((1,1)\) entry of
\(\eta U^{-1}\eta\bar U\) is \(\varpi^{-2}\) plus terms of
valuation at least \(-1\).  It cannot be integral.  Thus the two cells
are disjoint.  They have \(q^4+q^3\) distinct cosets, which equals the
computed index, proving exhaustivity of the co-Hecke table (H2).

\paragraph{The minimal-level descending average.}
The translation in the proof of Okazaki's Proposition~6.6 \cite[Proposition~6.6]{Oka} must be
\(W_1=\pi(\eta^{-1})W\), not \(\pi(\eta)W\).  Put
\(H=\mathbf K_1(m-1;e)\) and \(J=\eta^{-1}\mathbf K_1(m;e)\eta\).
The positive-root depths of \(J\) are \(1,1,2-l\), whereas those of
\(H\) are \(0,0,1-l\).  The negative-root depths are
\(l-1,l-1,m-2\) for \(J\), and \(l-1,l-1,m-1\) for \(H\).
The middle Levi factors agree.  Componentwise Gaussian factorization
therefore shows that \(H/(H\cap J)\) has precisely the \(q^3\)
representatives
\[
 n_2(x)n_3(y)z(z\varpi^{1-l}),\qquad x,y,z\bmod\mathfrak p.
\]
The lower Gaussian bound for \(H\) is valid because
\(2(l-1)\geq m-1\) follows from \(m>2e\).
Averaging \(W_1\) over these representatives produces a vector in
\(V(m-1)\).  Its value at \(a_r^{i-1}\), \(i\geq1\), is
\(q^3W(a_r^i)\), since the left \(N_2\) character is then trivial
and the other two root groups have trivial Whittaker character.
This establishes the descending-map assertion with the correct sign.

\section{An analytic newform theorem when the spin factor is one}
\label{sec:corrected-hecke}

This section repairs and strengthens the Hecke argument of
\cite[\S6]{Oka}.  It uses the torus-injectivity, existence, functional-equation,
finite-support, and balancedness results proved above, and the independent
coset calculations in the section ``Exhaustivity of the corrected Hecke
tables''.  The argument applies without unitarity.  Its interior Hecke calculation
uses only analytic factors.  For the boundary exclusion, the independent
comparison of Theorem~\ref{thm:seesaw-comparison} and the parameter bound
of Theorem~\ref{thm:conductor} provide a shorter argument, valid in every
residue characteristic.

Retain the field and Haar conventions of the introduction and the
notation of Table~\ref{tab:notation-concordance}.
In Okazaki's antidiagonal convention \cite[(1.1)]{Oka}, write
\[
 a_r=\operatorname{diag}(\varpi^r,\varpi^r,1,1),\qquad
 t_1(u)=\operatorname{diag}(u,1,1,u^{-1}),\qquad
 a_r^i=t_1(\varpi^i)a_r,\qquad \eta=t_1(\varpi^{-1}).
\]
Let $\pi$ be generic and irreducible, let $\omega=\omega_\pi$, and put
$e=a(\omega)>0$.  The spaces $V(m)$ and $V^c(m)$ and the integer $l=m-e$
are as in \cite[\S5]{Oka}.  The central character of
$\pi^\iota=\pi\otimes(\omega^{-1}\circ\mu)$ is $\omega^{-1}$.
Write $\Omega=\omega(\varpi)$ and let $D_m$ denote the normalized conjugation
used in the functional equation.  Thus $D_mW=\Omega^mW^c$, where
\[
 W^c=\pi^\iota(j_m)W^\iota,\qquad
 j_m=\begin{pmatrix}0&0&1&0\\0&0&0&-1\\
 \varpi^m&0&0&0\\0&-\varpi^m&0&0\end{pmatrix}.
\]

\begin{theorem}[Analytic newforms when the spin factor is one]
\label{thm:analytic-L1}
Suppose $\pi$ is irreducible, admissible, and generic, $e>0$, and
$L(s,\pi)=L(s,\pi^\vee)=1$.  Write
$\epsilon(s,\pi,\psi)=\epsilon' q^{-n'(s-1/2)}$ for the analytic epsilon
factor.  Then the minimal quasi-paramodular level is $m_\pi=n'>2e$,
and $\dim V(m_\pi)=1$.  Its vector $W_\pi$ normalized by $W_\pi(1)=1$
satisfies
\[
 W_\pi(a_r^i)=\mathbf1_{(i,r)=(0,0)},\qquad
 (D_{m_\pi}W_\pi)(a_r^i)=
 \begin{cases}
 q^e\epsilon',&(i,r)=(0,0),\\
 -q^{e-2}\epsilon',&(i,r)=(1,0),\\
 0,&\text{otherwise},
 \end{cases}
 \quad i,r\geq0.
\]
In particular $Z(s,W_\pi)=1$ and
$Z(s,D_{m_\pi}W_\pi)=\epsilon'$.
For the unnormalized conjugation $W_\pi^c$, both displayed nonzero
co-values acquire the factor $\Omega^{-m_\pi}$.
\end{theorem}

We first reduce to $\Omega=1$.  Choose an unramified character $\chi$ with
$\chi(\varpi)^2=\Omega^{-1}$ and replace $\pi$ by
$\pi\otimes(\chi\circ\mu)$.  Such a character exists because every nonzero
complex number has a square root.  The central-character conductor is
unchanged, and all the compact fixed-vector spaces and their dimensions
are unchanged, since $\mu(k)\in\mathfrak o^\times$ on the groups in question.
The Whittaker-model isomorphism is $W(g)\mapsto\chi(\mu(g))W(g)$.
It preserves diagonal support, and an unramified shift preserves the
condition that both local factors equal one.  After proving the support
and one-dimensionality assertions for this twist, twisting back and using
the original functional equation recovers $m_\pi=n'$ and the constants
in the theorem.  Accordingly, \emph{throughout the calculations below
$\omega(\varpi)=1$ and $W^c=D_mW$}.

The action of $K^c(m;e)$ on $V^c(m)$ is the character
$k\mapsto\omega(k_{33})^{-1}$.

\paragraph{Established inputs and the interior reduction.}\label{par:hecke-inputs}
Suppose $L(s,\pi)=L(s,\pi^\iota)=1$, $m=m_\pi$ is the least level,
and $m>2e$.  This inequality follows independently: since the spin
factor is one, Theorem~\ref{thm:conductor} gives
$a(\phi_\pi)\geq2e+2$.  Theorem~\ref{thm:seesaw-comparison}, whose proof
uses neither this Hecke theorem nor the main newform theorem,
identifies this conductor with
$n'_\pi$.  Theorem~\ref{thm:analytic-minimality} then gives
$m\geq n'_\pi>2e$.
Existence of $m$ follows from the preceding existence proposition.
The preceding foundational results give:
\begin{enumerate}
\item Restriction to the diagonal torus is injective on $V(m)$.
\item The diagonal arrays of a quasi-paramodular vector and its conjugate
are finitely supported in $i,r\geq0$.
\item The analytic functional equation, for some $\epsilon'\neq0$ and
integer $n'$, is
\[
 q^{-e}\Xi(1-s,W^c)
   =\epsilon' q^{(m-n')(s-1/2)}\Xi(s,W),
 \qquad
 \Xi(s,W)=\sum_{r\geq0}W(a_r)q^{-r(s-3/2)}.
\]
Furthermore $m\geq n'$.
\item At minimal level, $W(a_r^i)=0$ for $i\geq1$, and
$\Xi(s,W)$ and $\Xi(s,W^c)$ are nonzero when $W\neq0$.
\end{enumerate}
The first three assertions are the corrected counterparts of
Theorem~5.4 and Lemmas~5.11 and~6.2 of \cite{Oka}.
The fourth has the following elementary minimal-level proof:
$\pi(\eta^{-1})W$ is averaged over $n_2(x)n_3(y)z(z\varpi^{1-l})$,
$x,y,z\in\mathfrak o/\mathfrak p$, to produce an element of $V(m-1)$.
At $a_r^{i-1}$, $i\geq1$, its value is $q^3W(a_r^i)$.
The average is zero by minimality.  For completeness, membership in
$V(m-1)$ follows from the Gaussian factorization in Section~\ref{sec:hecke-tables}.
Put $H=K_1(m-1;e)$ and $J=\eta^{-1}K_1(m;e)\eta$.
Their upper root depths $(n_2,n_3,z)$ are respectively
$(0,0,1-l)$ and $(1,1,2-l)$, and their lower root depths are
$(l-1,l-1,m-1)$ and $(l-1,l-1,m-2)$; their Levi factors agree.
Thus $H/(H\cap J)$ has precisely the $q^3$ representatives displayed above,
and the sum is the $H$-average of the $J$-fixed vector
$\pi(\eta^{-1})W$.
Here the sign of the translating element is corrected: the displayed
invariance matrix in Okazaki's Proposition~6.6 \cite[Proposition~6.6]{Oka} is $\operatorname{Int}(\eta^{-1})K_1(m;e)$,
and the indicated torus evaluation requires $\eta^{-1}$, although the source
prints $\eta$.

\subsection{The level-lowering operator must carry the character}

Put $H=K^c(m-1;e)$.  The correct projector, up to a nonzero scalar, is
\[
 D_\omega v=\int_H\omega(k_{33})\pi^\iota(k)v\,dk.
 \tag{H1}
\]
Indeed $h\mapsto\omega(h_{33})^{-1}$ is the required character on $H$.
Equivalently one may average over $K_1^c(m-1;e)$.  The unweighted average
\emph{over $H$} printed in \cite[p.~23]{Oka} is identically zero,
since $H$ contains the scalar units and $\omega$ is ramified.
At minimal level, $D_\omega V^c(m)=0$.

For reference, the coset table used in the interior calculation is the
following.  Here $x,y,u$ range over $\mathfrak o/\mathfrak p$ and $z$
over $\mathfrak o/\mathfrak p^2$:
\begin{align*}
 D_\omega&\ \sim\sum_{x,y}\pi^\iota(n_2(x)n_3(y\varpi^{-e})\eta^{-1})
 +\sum_{x,y,u}\pi^\iota(\bar n_2(x\varpi^{l-1})
                  \bar n_3(y\varpi^{m-1})\bar z(u\varpi^{m-1})),\\
 S^\iota=T_{K_1^c(m;e)}(\eta)
 &=\sum_{x,y,z}\pi^\iota(n_2(x)n_3(y\varpi^{-e})
                               z(z\varpi^{-m})\eta^{-1})\\
 &\quad+\sum_{x,y,u}\pi^\iota(\eta\bar n_2(x\varpi^{l-1})
                    \bar n_3(y\varpi^{m-1})\bar z(u\varpi^{m-1})).
 \tag{H2}
\end{align*}
In the first line $\sim$ allows the common nonzero normalization of Haar
measure.  The representatives have trivial character weight.  Membership,
character weights, the displayed cardinalities $q^2+q^3$ and $q^4+q^3$,
and the subsequent evaluation are compatible with (H1).
Exhaustivity follows from the independent Gaussian factorization and
coset checks in Section~\ref{sec:hecke-tables}.  It is the table
asserted on p.~24 of \cite{Oka}, with the character in (H1) restored
and $n_3(y)$ replaced by $n_3(y\varpi^{-e})$ in $D_\omega$.
The latter correction is necessary: with the printed scaling the $q$
values of $y$ give the same coset, since
$\eta n_3(y)\eta^{-1}=n_3(\varpi^{-1}y)\in K_1^c(m;e)$.
This correction does not change the torus evaluation, since the
Whittaker character is trivial on $N_3$.

Evaluation of this table on the torus gives, for every $B\in V^c(m)$,
\[
 (S^\iota B)(a_r^i)=
 \begin{cases}
 q^4 B(a_r^1),&i=0,\\
 q^4 B(a_r^{i+1})-q^2B(a_r^i),&i\geq1.
 \end{cases}
 \tag{H3}
\]
For $i=0$, the character sum over $n_2(\mathfrak o/\mathfrak p)$
in the comparison with $D_\omega$ is zero; for $i\geq1$ it is $q$.

No unitarity assumption is needed for the following spectral obstruction:
\[
 \operatorname{Spec}(S^\iota\mid V^c(m))\subseteq\{0,-q^2\}.
 \tag{H4}
\]
To prove this, let $B\neq0$ be an eigenvector of eigenvalue $\mu$.
Its restriction to the diagonal torus is nonzero: the functional equation
and the first and fourth foundational inputs show that $B(a_r)\neq0$
for some $r$.  By finite support there is a largest $i_0\geq0$
such that $B(a_r^{i_0})\neq0$ for some $r$.  If $i_0=0$, the first
line of (H3) gives $\mu=0$.  If $i_0\geq1$, its second line gives
$\mu=-q^2$.  This proves (H4) without diagonalizability or a positive
definite invariant inner product.  An operator identity below will exclude
the eigenvalue zero and every possible Jordan block simultaneously.

\subsection{The two averaging identities with specified Haar measures}

Write
\[
 \mathcal C_e=\left\{\begin{pmatrix}x&0\\y&x\end{pmatrix}:
 x\in\mathfrak o,\ y\in\mathfrak p^e\right\},\qquad
 \mathcal B_l=\left\{\begin{pmatrix}x&y\\0&x\end{pmatrix}:
 x\in\mathfrak o,\ y\in\mathfrak p^{-l}\right\}.
\]
Both of the following operators are \emph{unnormalized sums of $q^2$
terms}, not unspecified Haar averages:
\[
 \Gamma W=\sum_{C\in\varpi^{l-1}\mathcal C_e/
                           \varpi^l\mathcal C_e}\pi(\bar n(C))W,
 \qquad
 \Gamma^\iota B=\sum_{C\in\varpi^{m-1}\mathcal B_l/
                           \varpi^m\mathcal B_l}\pi^\iota(\bar n(C))B.
 \tag{H5}
\]
Set $d=m-n'\geq0$, $A_r=W(a_r)$, and $B_r=W^c(a_r)$.
Coefficient comparison in the functional equation gives
\[
 B_r=\epsilon' q^{e+d-2r}A_{d-r},\qquad
 A_r=B_r=0\quad\text{if }r<0\text{ or }r>d.
 \tag{H6}
\]
The correctly normalized averaging identities are
\[
 (\Gamma W)(a_r)=qA_r-qA_d\mathbf1_{r=d},\qquad
 (\Gamma^\iota W^c)(a_r)=B_r.
 \tag{H7}
\]
Here is a derivation avoiding the unsupported identification of the largest
support index with $d$ in Okazaki's proof of Lemma~6.7 \cite[Lemma~6.7]{Oka}.
Conjugating the first sum in (H5) by $j_m$ gives the $q^2$ translates
by $n_3(x\varpi^{-e-1})n'(y\varpi^{-1})$ on $W^c$.
Their torus integral is
$q^2(\Xi(s,W^c)-B_0)$, by the elementary additive-character sum.
The first averaged vector is $0$-balanced and its $c$-conjugate is
$(e+1)$-balanced.  The functional equation therefore gives
\[
 q^{1-e}(\Xi(1-s,W^c)-B_0)
   =\epsilon'q^{d(s-1/2)}\Xi(s,\Gamma W).
\]
Subtracting $q$ times the original functional equation and using (H6)
proves the first identity of (H7).
For the second, conjugation of the sum defining $\Gamma^\iota$ gives
$q^2$ translates of $W$ by
$n_3(x\varpi^{-1})z(y\varpi^{-l-1})$.
Their torus integral is $q^2\Xi(s,W)$.
This conjugate vector is $1$-balanced, whereas $\Gamma^\iota W^c$
is $(e-1)$-balanced.  The functional equation and (H6) give the
second identity of (H7).
The required balancedness was proved above directly by matrix conjugation,
following the idea of \cite[Lemma~5.2]{Oka}.
With the masses specified in (H5), the factor $q$ in the second
identity printed in Okazaki's Lemma~6.7 \cite[Lemma~6.7]{Oka} must be removed.

\subsection{The corrected co-Hecke coefficient}

Let $T=T_K(a_1)+T_K(a_{-1})$ for $K=K_1(m;e)$ and let $T^\iota$
be its analogue for $K_1^c(m;e)$.  The $c$-map intertwines $T$ and
$T^\iota$.  The quasi-Hecke table on pp.~24--25 of \cite{Oka}
gives, for $i,r\geq0$,
\begin{align*}
 (TW)(a_r^i)={}&q^3W(a_{r+1}^i)+q^2\omega(\varpi)W(a_{r-1}^{i+1})
 +(\Gamma W)(a_{r-1}^i)\\
 &+q\omega(\varpi)^{-1}\sum_{x,y}
 W(a_{r+1}^{i-1}\bar n_2(x\varpi^{l-1})\bar z(y\varpi^{m-1})).
 \tag{H8}
\end{align*}
As in (H2), exhaustivity of the quasi-Hecke table is proved in Section~\ref{sec:hecke-tables}.  In its minus rank-three cell the actual lattice is
$C=\left(\begin{smallmatrix}x&z\\y&x\end{smallmatrix}\right)$ with
$x\in\mathfrak p^l$, $y\in\mathfrak p^m$, and $z\in\mathfrak o$.
Thus the upper-right summand in Okazaki's definition of $\widetilde{\mathcal C}_e$ \cite[\S6, pp.~24--25]{Oka}, before multiplication by $\varpi^l$, must
be $\mathfrak p^{-l}$ rather than $\mathfrak o$.
The following line in Okazaki \cite[p.~24]{Oka} already uses the correctly scaled
$\bar n'(z)$, $z\in\mathfrak o/\mathfrak p$.
The resulting
co-Hecke formula, with the convention (H5), is
\begin{align*}
 (T^\iota B)(a_r^i)={}&q^3B(a_{r+1}^i)
 +q^2\sum_{y\in\mathfrak o/\mathfrak p}
 B(a_{r-1}^{i+1}\bar n'(y\varpi^{e-1}))
 +(\Gamma^\iota B)(a_{r-1}^i)\\
 &+q\sum_{x\in\mathfrak o/\mathfrak p}
 B(a_{r+1}^{i-1}\bar n_2(x\varpi^{l-1})).
 \tag{H9}
\end{align*}
In particular the second coefficient is $q^2$, not the $q^3$ printed in Okazaki's equation \cite[(6.8)]{Oka}.  Unlike the unspecified normalization in the source, (H9) and
(H5) use compatible, explicit counting measures.

Here is an independent verification of this correction from the quasi
$T_K(a_1)$ table.  Conjugation by $j_m$ identifies it with
$T_{K_1^c}(a_{-1})$; the central-character factors cancel.
The element
$j_m''=\left(\begin{smallmatrix}0&0&0&-\varpi^{-m}\\
0&1&0&0\\0&0&1&0\\\varpi^m&0&0&0\end{smallmatrix}\right)$
belongs to $K_1^c(m;e)$.
Put $M=\varpi^m$, $E=\varpi^e$.  The rank-three cell becomes
\[
 \bar n(C)a_{-1},\qquad
 C=\begin{pmatrix}Mx&Ey\\Mz&Mx\end{pmatrix},
 \quad x,y,z\in\mathfrak o/\mathfrak p.
\]
After moving $a_{-1}$ left, put $A=Mx/\varpi$, $B=Ey/\varpi$,
$C_0=Mz/\varpi$.  When $z=0$ the contribution is the first average
in the lower co-cell, namely $\Gamma^\iota$ in (H5).
For $z\neq0$, the exact matrix identity is
\begin{align*}
 &\bar n\!\begin{pmatrix}A&B\\C_0&A\end{pmatrix}
 z(-C_0^{-1})j_m''\bar n_3(AM/C_0)\\
 &\qquad=n_2(A/C_0)z(C_0^{-1})
 t_1(-M/C_0)\bar n'(B-A^2/C_0).
 \tag{H10}
\end{align*}
The three right factors on the left belong to $K_1^c(m;e)$.
The unit part of $t_1(-M/C_0)=t_1(-\varpi/z)$ has trivial character,
and $A^2/C_0\in\mathfrak p^{m-1}\subseteq\mathfrak p^e$.
Consequently the value at $a_r^i$ is
$B(a_{r-1}^{i+1}\bar n'(y\varpi^{e-1}))$.
The variables $x,z\neq0$ contribute $q(q-1)$ copies for each $y$.
The other, rank-two, Weyl cell contributes $q$ copies for each $y$:
indeed, directly,
\[
 j_m''\bar n\!\begin{pmatrix}Mx&Ey\\0&Mx\end{pmatrix}
 a_{-1}(j_m'')^{-1}
 =n_2(x)a_{-1}^1\bar n'(Ey/\varpi).
\]
The total multiplicity is $q(q-1)+q=q^2$, proving the coefficient
in (H9).  Signs in the residue variables are immaterial to these full sums.

\subsection{Vanishing of the last terms and the finite recurrence}

The last terms of (H8)--(H9), at $i=0$, vanish when $m>2e$.
Here is a direct check.  Write $v=\bar n_2(A)\bar z(B)$ with
$v(A)\geq l-1$ and $v(B)\geq m-1$.  In the adopted convention,
\[
 v^{-1}n_2(u)v=
 \begin{pmatrix}
 1+Au&-u&0&0\\ A^2u&1-Au&0&0\\
 Bu&0&1+Au&u\\-2ABu&Bu&-A^2u&1-Au
 \end{pmatrix}.
 \tag{H11}
\]
For $u\in\mathfrak o$ this lies in $K_1(m;e)$ because
$l-1\geq e$, $l\geq2$, and $m-1\geq l$.
The analogous assertion with $B=0$ lies in $K_1^c(m;e)$.
At the diagonal $a_{r+1}^{-1}$, conjugation turns $n_2(u)$ into
$n_2(u/\varpi)$ on the left.  Choosing $u$ with
$\psi(u/\varpi)\neq1$ forces the required Whittaker values to vanish.
This proves the relevant instance of Okazaki's Lemma~6.8 \cite[Lemma~6.8]{Oka}, including residue
characteristic two.

For $r\geq1$, the elementary $\mathrm{GL}_2$ character calculation gives
\[
 \sum_{y\in\mathfrak o/\mathfrak p}
 B(a_{r-1}^1\bar n'(y\varpi^{e-1}))=B(a_{r-1}^1).
\]
For $e>1$ the nonzero residue terms vanish individually by the
ramified-character support condition of \cite[Lemma~2.6(i)]{Oka}.
For $e=1$, their sum vanishes by the unit-average identity in Okazaki \cite[Lemma~2.6(ii)]{Oka}:
right $\bar N'(\mathfrak p)$-invariance converts that integral to the
displayed residue sum.  These statements use only the zero assertions,
not a choice of nonzero Gauss-sum normalization.
For every $W\in V(m)$, equations (H7)--(H8) and (H11) give
\[
 (TW)(a_j)=q^3A_{j+1}+qA_{j-1}\quad(0\leq j\leq d),
 \qquad A_{-1}=A_{d+1}=0.
 \tag{H12a}
\]
No eigenvector has been chosen.  The exceptional term in the first
identity of (H7) occurs only at $j=d+1$, so it does not enter (H12a).
Apply (H6) both to $W$ and to $TW$.  Since $(TW)^c=T^\iota B$, this gives
\[
 (T^\iota B)(a_r)=q^3B_{r+1}+qB_{r-1}\quad(0\leq r\leq d).
 \tag{H12b}
\]
Here $B_{-1}=B_{d+1}=0$.  On the other hand, (H7), (H9), (H11),
and the preceding character calculation give
\[
 (T^\iota B)(a_r)=q^3B_{r+1}
       +q^2 B(a_{r-1}^1)+B_{r-1}\quad(r\geq1).
 \tag{H12c}
\]
Comparing these formulas for $1\leq r\leq d$, and then using
the support bound (H6) on $T^\iota B$ at $r=d+1$ and at larger $r$,
proves
\[
 B(a_j^1)=
 \begin{cases}
 (q-1)q^{-2}B_j,&0\leq j<d,\\
 -q^{-2}B_d,&j=d,\\
 0,&j>d.
 \end{cases}
 \tag{H12d}
\]
Thus the first line of (H3) describes $S^\iota$ on the entire torus
restriction by two scalars:
\[
 (S^\iota B)(a_j)=
 \begin{cases}
 \alpha B_j,&0\leq j<d,\\
 \beta B_d,&j=d,\\
 0,&j>d,
 \end{cases}
 \qquad \alpha=q^2(q-1),\quad\beta=-q^2.
 \tag{H12e}
\]

Restriction $B\mapsto(B_j)_{j\geq0}$ is injective on $V^c(m)$.
Indeed, if all $B_j$ vanish, (H6) makes all $A_j$ vanish; the minimal-level
vanishing for $i\geq1$ and diagonal injectivity then give $W=0$.
Applying (H12e) twice and using this injectivity shows
$(S^\iota-\alpha)(S^\iota-\beta)=0$ on $V^c(m)$.
If $C=(S^\iota-\beta)B$ were nonzero for some $B$, it would therefore
be an eigenvector with eigenvalue $\alpha$.  But $q>1$ implies
$\alpha\notin\{0,-q^2\}$, contradicting (H4).
Consequently $S^\iota=\beta$ on all of $V^c(m)$, and (H12e) implies
\[
 B_j=0\ (0\leq j<d),\qquad A_j=0\ (1\leq j\leq d)
 \quad\text{for every }W\in V(m).
 \tag{H12f}
\]
Suppose $d\geq1$ and choose $W\neq0$.  The injectivity just proved
implies $A_0\neq0$.  But (H12a) at $j=1$ gives
$(TW)(a_1)=qA_0\neq0$, while (H12f), applied to $TW\in V(m)$,
requires $(TW)(a_1)=0$.  This contradiction proves $d=0$.
The first line of (H3) now gives $B(a_r^1)=-q^{-2}B_r$, and the
second line, with $S^\iota=-q^2$, gives $B(a_r^i)=0$ for $i\geq2$.
After normalizing $A_0=1$, the corrected diagonal values are
\[
 W(a_r^i)=\mathbf1_{(i,r)=(0,0)},\qquad
 W^c(a_r^i)=
 \begin{cases}
 q^e\epsilon',&(i,r)=(0,0),\\
 -q^{e-2}\epsilon',&(i,r)=(1,0),\\
 0,&\text{otherwise}.
 \end{cases}
 \tag{H13}
\]
Thus $m=n'$.  In fact the displayed quasi torus values and torus
injectivity already give $\dim V(m)=1$; the analytic newform criterion
proved above gives the same conclusion.
The exponent in the second co-value is $e-2$; the exponent $+2$ in
\cite[(6.6)]{Oka} already contradicts its preceding recurrence,
even before the missing normalization $q^e$ is restored.
This operator argument uses neither unitarity nor the classification
of generic or nongeneric tempered representations.

\subsection{An auxiliary boundary character average}

The character-average calculation in Okazaki's Lemma~6.5 \cite[Lemma~6.5]{Oka} admits the following
repair, without a Weil--Deligne conductor argument.  Suppose $m=2e$ and
$l=e$.  For $t=a_r^i$, $i,r\geq0$, consider
\[
 \sum_{x\in\mathfrak p^{e-1}/\mathfrak p^e}
 \sum_{y\in\mathfrak p^{2e-2}/\mathfrak p^{2e}}
 W\left(t\bar n\begin{pmatrix}x&0\\y&x\end{pmatrix}\right).
 \tag{H14}
\]
This is $W(t)$.  The proof uses the full-group transformation law
$W(gk)=\omega(k_{44})W(g)$ for $k\in K(2e;e)$.
For an upper block $B=\left(\begin{smallmatrix}a&b\\0&a\end{smallmatrix}\right)$,
conjugation by $\bar n(C)$ has blocks
\[
 \bar n(C)^{-1}n(B)\bar n(C)
 =\begin{pmatrix}1+BC&B\\-CBC&1-CB\end{pmatrix}.
 \tag{H15}
\]
The left upper element, after conjugation by $t$, has trivial
Whittaker character.  Thus whenever the right side belongs to
$K(2e;e)$ and $\omega((1-CB)_{22})\neq1$, the summand is zero.

For $e\geq3$, if $v(x)=e-1$, take $b=0$ and choose $a\in\mathfrak o$
so that $\omega(1-ax)\neq1$.
The lower central entry $2axy$ has valuation at least $3e-3\geq2e$;
all other entries satisfy the requisite conditions.
If $x=0$ and $y\neq0$, choose $a=0$ and
$v(b)=e-1-v(y)$, with $\omega(1-by)\neq1$.
The lower central entry $by^2$ has valuation at least
$3e-3\geq2e$.  This kills every nonidentity summand.

For $e=2$, the same proof handles $x\neq0$ and $v(y)\geq3$, and
also $x=0$, $v(y)=3$.
If $v(x)=1$ and $v(y)=2$, use a combined upper block:
choose $a\in\mathfrak o$ with $\omega(1+ax)\neq1$ and put
$b=-2ax/y$.  Then
\[
 (CBC)_{21}=2axy+by^2=0,\qquad (1-CB)_{22}=1+ax.
\]
All other valuations satisfy the group conditions: for example
$v(bx)\geq0$, $v(ax^2)\geq2$, and $v(ay)\geq2$.
This works also in residue characteristic two; no division by $2$ occurs.
It remains to sum the terms $x=0$, $v(y)=2$.
For $y,y'$ of this valuation put $b=(y-y')/(yy')$.  Then
\[
 k=\bar z(-y')z(b)\bar z(y)\in K(4;2),\qquad
 k_{11}=y/y',\quad k_{44}=y'/y,\quad k_{41}=0.
\]
Since the upper central subgroup has trivial Whittaker character,
\[
 W(t\bar z(y'))=\omega(y/y')W(t\bar z(y)).
 \tag{H16}
\]
Summation over $y=\varpi^2u$, $u\in(\mathfrak o/\mathfrak p^2)^\times$,
is zero because $\omega$ has conductor two.
Thus the pointwise vanishing asserted tersely in Okazaki \cite[Lemma~6.5]{Oka} is
unnecessary for this exceptional shell; its total contribution is zero.

For $e=1$, first sum the terms with $x$ a unit.
Since $C^{-1}$ is integral, the identity
$\bar n(C)=n(C^{-1})j(C)n(C^{-1})$ removes the two upper factors
using left Whittaker equivariance and right invariance.
Writing $C=x\left(\begin{smallmatrix}1&0\\v&1\end{smallmatrix}\right)$,
$v=y/x$, gives
\[
 W(t\bar n(C))=\omega(x)^{-1}W(t\bar n_2(v)j(1_2)).
\]
The reparametrization $y\mapsto v$ is bijective for each unit $x$;
therefore the sum over $x\in(\mathfrak o/\mathfrak p)^\times$ is zero.
When $x=0$, apply (H16) separately to the shells $v(y)=0$ and
$v(y)=1$.  In both cases $v(b)\geq-1$, as required by $K(2;1)$,
and the character sums vanish.  This proves (H14) for all $e>0$.

The boundary averages just recorded are supplementary identities.
They are not needed to exclude level $2e$: the independent parameter
comparison, conductor bound, and analytic lower bound already gave
$m_\pi\geq n'_\pi\geq2e+2$ at the beginning of the interior argument.
In particular no additional reduction to a second $\GL_2$ gauge is
required for that exclusion.

The interior calculation therefore completes the proof of
Theorem~\ref{thm:analytic-L1} in the normalization $\Omega=1$.
For an arbitrary $\Omega$, twisting back preserves all the established
zero values and the one-dimensional minimal space.  The normalized
conjugation of that vector has the same two-term diagonal support and
ratio $-q^{-2}$, because an unramified twist is trivial on
$t_1(\varpi)$ and is constant on the conjugating element $j_m$.
Its unshifted zeta integral is therefore constant.  Since
$Z(s,W_\pi)=1$, the original functional equation gives
$m_\pi=n'$ and $Z(s,D_{m_\pi}W_\pi)=\epsilon'$.
The balance identity $Z(s,D_{m_\pi}W_\pi)=q^{-e}
\Xi(s,D_{m_\pi}W_\pi)$ gives exactly the constants stated in the theorem.

Thus a standard-module deformation and a classification of nongeneric
tempered representations are unnecessary for this result.  The removal
of unitarity is an algebraic modification of Okazaki's Hecke method \cite[\S6]{Oka}:
compare both actions of $T$ before choosing an eigenvector, then use
the polynomial identity for $S^\iota$.

\section{Full factor comparison for square central character}\label{sec:square-character}

\begin{proposition}
Let $F/\mathbb Q_p$ be finite, and let $\pi$ be an irreducible generic
representation of $\operatorname{GSp}_4(F)$ whose central character is
a square in the group of smooth complex characters:
$\omega_\pi=\chi^2$.  Then the analytic Novodvorsky factors, in the
normalization used here, satisfy
\[
 L(s,\pi)=L(s,\phi_\pi),\qquad
 \varepsilon(s,\pi,\psi)=\varepsilon(s,\phi_\pi,\psi).
\]
In particular,
\[
 n'_\pi=a(\phi_\pi),\qquad
 \varepsilon'_\pi=\varepsilon(1/2,\phi_\pi,\psi)
\]
when $\psi$ has conductor $\mathcal O$.
\end{proposition}
\begin{proof}
Put $\pi_0=\pi\otimes(\chi^{-1}\circ\mu)$.  Its central
character is trivial, because $\mu(zI_4)=z^2$, so it descends to
$\operatorname{PGSp}_4(F)\simeq\operatorname{SO}_5(F)$.
The rank-one local-factor comparison recalled in
\cite[Remark 1.2]{Cheng} states that the
$\operatorname{SO}_5\times\operatorname{GL}_1$ Rankin--Selberg
$L$- and epsilon factors coincide with the Weil--Deligne factors,
and identifies these rank-one integrals with the Novodvorsky
integrals.  This is the $r=1$ statement; it is distinct from the
$\operatorname{GL}_2$ comparison in Cheng's Theorem 1.3.
There is no sign correction here: Cheng's general correction
$\omega_\tau(-1)^n$ in Theorem 2.3 and his definition of epsilon
factors is $\chi(-1)^2=1$ for $n=2,r=1$.

Here is the exact transport of that functional equation.  For
$W_0\in\mathcal W(\pi_0,\psi)$ put
\[
 W_\chi(g)=\chi(\mu(g))W_0(g),\qquad
 Z(s,W_0;\chi)=\int_{F^\times}\int_F
 W_0(a'(t)\bar n'(z))\chi(t)|t|^{s-3/2}\,dz\,d^\times t.
\]
Multiplication by $\chi\circ\mu$ is a bijection from the full
Whittaker space of $\pi_0$ to that of $\pi$, and
\[
 Z(s,W_\chi)=Z(s,W_0;\chi).                              \tag{S1}
\]
Since $\mu(j_0)=1$ and $\omega_\pi=\chi^2$, the normalized
dual transform satisfies the pointwise identity
\[
 D_0^\pi W_\chi(g)
 =\chi(\mu(g))^{-1}D_0^{\pi_0}W_0(g).
\]
Consequently
\[
 Z(1-s,D_0^\pi W_\chi)
 =Z(1-s,D_0^{\pi_0}W_0;\chi^{-1}).                      \tag{S2}
\]
Equations (S1)--(S2) identify both integral families, their
fractional ideals, and their normalized functional equations.
They therefore identify the analytic factors of $\pi$ with
the rank-one factors of $\pi_0\times\chi$.

The local Langlands correspondence is compatible with similitude
twisting \cite[Main Theorem (iv)]{GT}; the parameters under the
$\operatorname{PGSp}_4\simeq\operatorname{SO}_5$ identification
agree, as explicitly noted in \cite[\S3.2.3]{Cheng}.
Thus, as four-dimensional Weil--Deligne representations,
\[
 \phi_\pi\simeq\phi_{\pi_0}\otimes\chi.
\]
The rank-one comparison just cited now gives the assertions.
The parameter $\phi_{\pi_0}$ is symplectic and self-dual, so
the dual parameter in (S2) is exactly
$\phi_{\pi_0}\otimes\chi^{-1}=\phi_\pi^\vee$.
\end{proof}

\begin{lemma}[Which central characters are squares]
A smooth complex character $\omega$ of $F^\times$, for a finite
extension $F/\mathbb Q_p$, admits a smooth square root if and
only if $\omega(-1)=1$.
\end{lemma}
\begin{proof}
If $\omega=\chi^2$, then
$\omega(-1)=\chi((-1)^2)=1$.
Conversely suppose $\omega(-1)=1$.  On the subgroup
$H=(F^\times)^2$ define
\[
 \chi_H(x^2)=\omega(x).
\]
This is well defined, because the kernel of the square map is
$\{1,-1\}$, and is a character.  It is smooth: the square
map $F^\times\to H$ is open, and the squares of a sufficiently
small open subgroup on which $\omega$ is trivial form an open
subgroup on which $\chi_H$ is trivial.  The subgroup $H$ has
finite index in $F^\times$, also in residue characteristic two.

Every complex character of a finite-index subgroup of an abelian
group extends to the group, since $\mathbb C^\times$ is divisible.
Explicitly, adjoin one generator of the finite quotient at a time:
if its first power lying in the current subgroup is $g^a$, choose
an $a$-th root of the prescribed value at $g^a$ as the value at
$g$.  This constructs an extension $\chi$ of $\chi_H$.
It remains smooth because its kernel contains the open subgroup
of $H$ already lying in the kernel of $\chi_H$.
For every $x\in F^\times$,
$\chi(x)^2=\chi(x^2)=\chi_H(x^2)=\omega(x)$.
\end{proof}

\paragraph{Relation to fixed-vector statements.}
The argument transports functional equations on entire Whittaker
spaces.  It does not identify $K_1(m;e)$-fixed spaces under a
ramified twist, and does not assert that their levels are unchanged.
Its consequence for the newform results proved in this manuscript
is that every occurrence of $n'_\pi$ and $\varepsilon'_\pi$ can
be replaced by the parameter conductor and root number whenever
$\omega_\pi(-1)=1$.  Existence, minimality, and multiplicity one
continue to come from the separate fixed-vector arguments.

\section{A normalized split seesaw comparison}\label{sec:seesaw}
The period geometry used here is the split specialization of
Prasad--Takloo-Bighash \cite[Theorem 5 and Section 11]{PTB}.
The Whittaker--Shalika quotient map is due to Gan--Takeda
\cite[Propositions 3.1 and 7.4]{GTShalika}. Two scope issues must be
settled before applying this geometry. The exact spin transfer of a
generic representation need not be generic, and the standing assumptions
in Friedberg--Jacquet \cite[\S3.1, pp.~105--106]{FJ} include unitarity
and a boundedness hypothesis. The following argument supplies the precise
extension of their functional equation needed here, using
Jacquet--Rallis's asymptotic argument. The subsequent classification
lemma isolates the nongeneric transfer which must actually be used.

\subsection{The linear-period functional equation in the required scope}

Put $G_4=\GL_4(F)$ and $a(g)=\diag(g,I_2)$ for $g\in\GL_2(F)$.
For smooth characters $\eta,\chi$ of $F^\times$ and a nontrivial additive
character $\psi_0$, an $(\eta,\psi_0)$-Shalika function satisfies
\[
 S\left(\diag(b,b)\begin{pmatrix}I_2&X\\0&I_2\end{pmatrix}g\right)
 =\eta(\det b)\psi_0(\tr X)S(g).
\]

\begin{lemma}[Extension of the Friedberg--Jacquet argument]
\label{lem:fj-full-scope}
Let $\Pi$ be an irreducible admissible representation of $G_4$ with a
nonzero $(\eta,\psi_0)$-Shalika functional $\lambda$, and set
$S_v(g)=\lambda(\Pi(g)v)$. No genericity or unitarity is assumed.
The integrals
\[
 \ell_{s,\chi}(S_v)=\int_{\GL_2(F)}S_v(a(g))\chi(\det g)
                         |\det g|^{s-1/2}\,dg
\]
converge absolutely for $\Re(s)$ sufficiently large and continue
rationally in $q^{-s}$. Put
\[
 J_4=\begin{pmatrix}0&I_2\\-I_2&0\end{pmatrix},\qquad
 \widetilde S(x)=S(J_4\,{}^tx^{-1}).
\]
With self-dual measures for $\psi_0$, their functional equation is
\begin{equation}\tag{FJ1}\label{eq:fj-full-scope}
 \ell_{1-s,\chi^{-1}}(\widetilde S)
 =\gamma(s,\Pi\otimes(\chi\circ\det),\psi_0)\ell_{s,\chi}(S).
\end{equation}
For each $\chi$, some $S$ has a nonzero integral. The gamma factor is
the standard Godement--Jacquet factor of the indicated irreducible
representation, including when $\Pi$ is nongeneric.
\end{lemma}

\begin{proof}
This is an extension of the proof of
\cite[Proposition 3.3, pp.~115--119]{FJ}, not a claim that the broader
hypotheses are its printed statement. The required changes are as follows.

\paragraph{Growth and the Shalika character.}
Jacquet--Rallis \cite[Lemma 6.1 and Theorem 6.1, pp.~116--122]{JR}
prove, for an arbitrary irreducible admissible representation with an
untwisted Shalika functional, that for each $v$ there are $M\ge0$, a
constant $C_v$, and a compactly supported function $\Phi_v$ on $M_2(F)$
such that
\begin{equation}\tag{FJ2}\label{eq:jr-twisted-growth}
 |S_v(a(g))|\le C_v|\det g|^{-M}\Phi_v(g).
\end{equation}
Here the function may be taken nonnegative and bounded. Their proof
also gives this assertion for the character $\eta$ above. Indeed, in
the Cartan reduction on p.~118, the only additional factor is
$\eta(\det k_1)$ for $k_1\in\GL_2(\OO)$, whose absolute value is one.
The support argument uses the upper block unipotent character and is
unchanged. In their Lemma 6.2, pp.~119--120, the simultaneous diagonal
matrices moved through the functional have the form
$\diag(bu'b^{-1},bu'b^{-1})$ with $u'$ unipotent. Their determinant
character is therefore exactly one. Finally, the Jacquet-module
recurrence and its finite-difference solution use admissibility, without
requiring unitarity or a trivial diagonal character. These observations
prove \eqref{eq:jr-twisted-growth} by the same argument, for arbitrary
$\eta$, including characters without a square root.
There are only finitely many vectors $\Pi(k)v$ for $k\in\GL_4(\OO)$,
so the estimate can be made uniform over these vectors. It gives the
asserted half-plane of absolute convergence. It also applies to
$\widetilde S$, which belongs to the transpose-inverse realization of
$\Pi^\vee$, has diagonal Shalika character $\eta^{-1}$, and has
the same unipotent character $\psi_0$: indeed
$J_4n(X)^{-t}J_4^{-1}=n({}^tX)$.

\paragraph{Godement--Jacquet integrals for the nonsmooth functional.}
There is a small smoothing point because $\lambda$ need not lie in the
smooth contragredient. It can be justified before using a functional
equation. For $\Phi\in\mathcal S(M_4(F))$, use block Iwasawa
coordinates
\[
 g=\begin{pmatrix}a&x\\0&b\end{pmatrix}k
   =\diag(b,b)\begin{pmatrix}I_2&b^{-1}x\\0&I_2\end{pmatrix}
                         a(b^{-1}a)k.
\]
On the compact matrix support of $\Phi$, the entries of $a,b$ are
bounded. If $S(g)\ne0$, \eqref{eq:jr-twisted-growth} also bounds
$c=b^{-1}a$ in a compact subset of $M_2(F)$. Write
$|\eta(t)|=|t|^r$. With $A=|\det c|$, $B=|\det b|$, we obtain
\[
 |S(g)|\le C B^r A^{-M},\qquad |\det g|=AB^2,
 \qquad A\le C_1,\ B\le C_2.
\]
Choose $N\ge M$ with $2N+r\ge0$. Then
$|S(g)|\le C'|\det g|^{-N}$ on that support.
Since Haar measure on $G_4$ is a constant times
$|\det g|^{-4}$ times additive matrix measure, this proves absolute
convergence, in a right half-plane, of
\[
 \mathcal Z(s,S,\Phi)=\int_{G_4}S(g)\Phi(g)
                                  |\det g|^{s+3/2}\,dg.
\]

Choose a compact open $J\subset\GL_4(\OO)$ fixing $\Phi$ under left
translation, and replace $S$ by
$S_J(g)=\int_J S(x^{-1}g)\,dx$, with $\vol(J)=1$.
The averaged functional belongs to the smooth contragredient, so $S_J$
is a genuine matrix coefficient. Absolute convergence just proved
allows the change of variables showing
$\mathcal Z(s,S_J,\Phi)=\mathcal Z(s,S,\Phi)$.
This equality holds also on the dual side of the Godement--Jacquet
functional equation. To check it with the conventions of
\cite[(57), p.~115]{FJ}, use
\[
 \widehat\Phi(z)=\int_{M_4(F)}\Phi(y)\psi_0(\tr({}^tyz))\,dy.
\]
Left $J$-invariance implies
$\widehat\Phi(x^{-t}z)=\widehat\Phi(z)$ for $x\in J$.
Moreover, with $y_x=J_4\,{}^txJ_4^{-1}$,
\[
 \widetilde{S_J}(g)=\int_J\widetilde S(y_xg)\,dx,
 \qquad J_4y_x^{-1}=x^{-t}J_4.
\]
Changing variables $h=y_xg$ in the dual integral therefore leaves it
unchanged. The same growth estimate gives its absolute convergence in
a left half-plane. The usual Godement--Jacquet theorem \cite{GJ}, now
applied to the genuine matrix coefficient $S_J$, proves the precise
identity \cite[(57)]{FJ} for $S$, without a genericity or unitarity
hypothesis. It also proves rational continuation of these integrals.

\paragraph{Passage from matrix integrals to linear periods.}
The remaining reductions are the Fourier and convolution identities of
Friedberg--Jacquet. Their measure $\mu_\Phi$ in
\cite[(48)--(49), pp.~109--110]{FJ} is supported in
\[
 Q\,K',\qquad
 Q=\left\{\begin{pmatrix}b^{-1}&u\\0&b\end{pmatrix}\right\}
       \subset\mathrm{SL}_4(F).
\]
In the nonarchimedean case its support is compact: the Schwartz
function in (49) bounds $u$, $b$, and $b^{-1}$ simultaneously.
Consequently integrating $\Pi(x)v$ against this measure is a finite
linear combination of smooth vectors. The bounded Hilbert-space
operator used in their discussion is unnecessary here.
Their compact smoothing reductions in \cite[\S\S3.2--3.3]{FJ}, with
\eqref{eq:jr-twisted-growth} in place of boundedness, express the linear
periods as finite sums of the matrix integrals just considered. This
proves rational continuation; compare also the explicit removal of the
boundedness assumption in \cite[Remark, p.~117]{JR}.

For the functional equation, \cite[Lemma 3.5 and (58)--(68),
pp.~116--119]{FJ} is an identity for functions transforming under the
upper block unipotent by $\psi_0(\tr X)$. It does not assume a diagonal
Shalika character. The measure $\mu_\Phi$, its Fourier companion, and
the identity itself are therefore unchanged by $\eta$. The estimate
\eqref{eq:jr-twisted-growth} justifies the dominated convergence step
on p.~117 in a sufficiently far left half-plane for the dual integral.
The convolution identity (62) identifies the matrix integral with the
linear period of $S_\Phi(g)=\int S(gx)d\mu_\Phi(x)$; the Fourier
identity identifies its dual with the linear period of
$\widetilde{S_\Phi}$. Finally (65)--(66) replace any $S$ by a finite
sum of such functions without changing either member of the proposed
functional equation. Thus (57), already justified above, proves
\eqref{eq:fj-full-scope} for $\chi=1$. Apply this argument to
$\Pi\otimes(\chi\circ\det)$ for general $\chi$: its Shalika
character is $\eta\chi^2$, and its transpose-inverse twist is
$\chi^{-1}\circ\det$. This gives exactly the displayed equation.

For nonvanishing, choose $v$ with $S_v(1)\ne0$. Averaging $v$ over
$n(X)=\left(\begin{smallmatrix}I_2&X\\0&I_2\end{smallmatrix}\right)$
against a Schwartz function multiplies $S_v(a(g))$ by an arbitrary
Schwartz Fourier transform in $g$, since $a(g)n(X)=n(gX)a(g)$.
Choose that transform to be the characteristic function of a small
compact open subgroup of $\GL_2(F)$ on which $S_v(a(g))=S_v(1)$ and
$\chi(\det g)=1$. The resulting integral is
$S_v(1)$ times its nonzero volume. This is the elementary Fourier
cutoff underlying the construction in \cite[\S3]{FJ}.
\end{proof}

\subsection{The exact transfer and the exceptional Speh representation}

\begin{lemma}[Coverage for the comparison]\label{lem:comparison-coverage}
Let $\pi$ be irreducible admissible and generic. If its central
character is not a square and it is not a generic small theta lift
from $\mathrm{GSO}(2,2)$, then one of the following holds:
\begin{enumerate}
\item its exact spin transfer $\Pi$ to $\GL_4(F)$ is generic;
\item for a supercuspidal representation $\tau$ of $\GL_2(F)$,
\[
 \pi=I_Q(|\cdot|,\tau),\quad
 \Pi=\operatorname{Sp}(\tau|\cdot|^{1/2}),\quad
 \omega_\pi=|\cdot|\omega_\tau.
\]
Here $\operatorname{Sp}(\sigma)$ denotes the Langlands quotient of
$\sigma|\cdot|^{1/2}\times\sigma|\cdot|^{-1/2}$. In case (2) the
transfer is nongeneric, has an $(\omega_\pi,\psi_0)$-Shalika model,
and its big and small theta lifts back to $G$ are both $\pi$.
\end{enumerate}
\end{lemma}

\begin{proof}
Gan--Takeda \cite[Theorem 1.1(iii) and Table 1]{GTT} show that outside
the small split-theta image a generic representation is either
essentially discrete series, with essentially discrete-series
$\GL_4$ transfer, or belongs to NDS(a). In the latter case its
parameter is $\phi_\tau\oplus\chi\phi_\tau$ for an essentially
discrete-series $\tau$ of $\GL_2$; since $\pi$ is generic, the Klingen
induction $I_Q(\chi,\tau)$ is irreducible
\cite[Proposition 13.1(iv) and proof of Proposition 13.2, observation (c)]{GTT}.
The exact transfer is the representation attached to this direct sum,
with its original monodromy.

Suppose first that $\tau$ is supercuspidal. By the linked-segment
criterion and the genericity criterion
\cite[Proposition 1.11(b) and Theorem 9.7]{Zelevinsky}, its transfer
fails to be generic only when
$\tau\chi\simeq\tau|\cdot|^{\pm1}$.
Write $\chi=\kappa|\cdot|^{\pm1}$ with
$\tau\kappa\simeq\tau$. Comparison of central characters gives
$\kappa^2=1$. If $\kappa\ne1$, the Klingen induction is reducible by
\cite[Lemma 5.1(a)]{GTT}, contrary to the preceding irreducibility.
Hence $\kappa=1$. The intertwining isomorphism
\cite[Lemma 5.1(c)]{GTT} replaces the negative exponent by the positive
one, after replacing $\tau$ by $\tau|\cdot|^{-1}$.
The exact transfer is therefore the stated Speh quotient, not the
generic constituent of the same induction.

If $\tau=\mathrm{St}_2\otimes\alpha$, the two length-two segments
are linked only when $\chi=|\cdot|^{\pm1}$ or
$|\cdot|^{\pm2}$, by the same criterion. The latter values make
$I_Q(\chi,\tau)$ reducible by \cite[Lemma 5.1(b)]{GTT}. At the former
values the central character $\chi\alpha^2$ is a square, since
$|\cdot|$ has the smooth unramified square root $|\cdot|^{1/2}$.
These cases have been excluded in the statement. This exhausts NDS(a).

In the remaining Speh case put $\sigma=\tau|\cdot|^{1/2}$, so that
$\omega_\sigma=\omega_\pi$. Gan--Takeda
\cite[Theorem 8.6(i)]{GTShalika} gives its Shalika model, and their
\cite[Theorem 8.4(iii)]{GTShalika} gives the stronger identity
\[
 \Theta(\operatorname{Sp}(\sigma)\boxtimes\omega_\sigma)
 =\theta(\operatorname{Sp}(\sigma)\boxtimes\omega_\sigma)
 =I_Q(|\cdot|,\sigma|\cdot|^{-1/2})=\pi.
\]
These statements allow arbitrary supercuspidal twists; equivalently,
a nonunitary unramified twist transports the representations and both
similitude characters together. No restriction on the residue
characteristic occurs in these local theorems.
\end{proof}

\begin{remark}[Why the exact transfer cannot be presumed generic]
For any supercuspidal $\tau$ with parameter $\rho$, the irreducible
generic representation $I_Q(|\cdot|,\tau)$ has spin parameter
$\rho\oplus|\cdot|\rho$, whereas its exact transfer is the
nongeneric quotient of $\tau|\cdot|\times\tau$. Replacing this
quotient by the generic constituent changes the monodromy and is not
an identification of the spin parameter. This issue is present even
with nonsquare central character. For example, over $\mathbb Q_5$, let $\zeta_{24}$ be a primitive
$24$th root of unity and choose tame generators with
$\mathrm{Fr}T\mathrm{Fr}^{-1}=T^5$. Let a two-dimensional
representation have
\[
 \rho(T)=\diag(\zeta_{24},\zeta_{24}^{5}),\qquad
 \rho(\mathrm{Fr})=\begin{pmatrix}0&1\\1&0\end{pmatrix},
\]
with wild inertia trivial. It is irreducible, has conductor $2$, and
its determinant has conductor $1$ and value $-1$ at $-1$.
The corresponding Klingen representation has $e=1$, spin conductor
$4$, and spin factor $1$; its central character is not a square.

Asgari--Shahidi's generic transfer theorem deserves separate credit:
\cite[Theorem 2.4 and Proposition 2.5]{AS} concerns a globally generic
unitary cuspidal automorphic representation and its local components.
It is not a theorem asserting genericity of the exact transfer of
every local generic representation. The proof here uses the local
classification and the actual Speh model in the exceptional case.
\end{remark}

\subsection{The normalized seesaw}
The calculation below compares the specified integral families and their
Weyl actions simultaneously. Its nonzero normalization constant therefore
cancels from the functional equation.

\begin{theorem}\label{thm:seesaw-comparison}
For every irreducible admissible generic representation $\pi$ of $G$,
with the Whittaker character and operator $D_0$ fixed in this note,
\[
 \gamma_{\rm Nov}(s,\pi,\psi)
   =\omega_\pi(-1)\gamma(s,\phi_\pi,\psi),\qquad
 \varepsilon_{\rm Nov}(s,\pi,\psi)
   =\omega_\pi(-1)\varepsilon(s,\phi_\pi,\psi).
\]
In particular $n'_\pi=a(\phi_\pi)$. With
$D_0^{\rm std}=\omega_\pi(-1)D_0$, the functional-equation factors
are the standard parameter factors. No restriction on the residue
characteristic or the central character is imposed.
\end{theorem}

\begin{proof}
First suppose that $\omega$ is a square. The comparison in
Section~\ref{sec:square-character} gives the assertion, since
$\omega(-1)=1$. If $\pi$ is a generic small split-theta lift and
$e>0$, Proposition~\ref{prop:split-theta-existence} and the two-integral
criterion in Theorem~\ref{thm:analytic-minimality} give
$n'_\pi=a(\phi_\pi)$ and the signed root number directly.
Together with the $L$-factor comparison \cite[Proposition 4.3]{Loe},
these give the asserted gamma and epsilon identities. When $e=0$,
the central character is unramified and hence is a square, so this
case was already covered. The inducing $\GL_2$ representations in
this small split-theta branch are generic: the Whittaker quotient
calculation \cite[Proposition 4.1 and Corollary 4.2]{GTT} forces
this whenever the small lift is generic. Thus the hypotheses of the
explicit construction are satisfied.

For the remaining cases, let $\Pi$ be the exact spin transfer of
$\pi$. Lemma~\ref{lem:comparison-coverage} says that $\Pi$ is either
generic or the indicated Speh quotient. In the generic case it has
an $(\omega,\psi^{-1})$-Shalika model by
\cite[Theorem 1.5(i)]{GTShalika}; in the Speh case this is
\cite[Theorem 8.6(i)]{GTShalika}. In both cases its central character
is $\omega^2$, its full Weil--Deligne parameter is $\phi_\pi$,
and Lemma~\ref{lem:fj-full-scope} applies to this very representation.
The argument below uses no $L=1$ Hecke theorem and no instance of the
main newform theorem.
For clarity, the quadratic and symplectic coordinates are fixed below.
Let $E=F^4$ with ordered basis $f_1,\ldots,f_4$, put
$V=\bigwedge^2E$, and define $Q=\operatorname{Pf}$ by
\[
 Q(x)=x_{12}x_{34}-x_{13}x_{24}+x_{14}x_{23},\qquad
 b(x,y)=Q(x+y)-Q(x)-Q(y).
\]
Write $\alpha=f_{12}$, $\beta=f_{34}$, and
$v_0=f_{14}-f_{23}$. Then
\[
 Q(\alpha)=0,\quad Q(v_0)=-1,\quad b(\alpha,v_0)=0,
 \qquad b(\alpha,\beta)=1.
\]
The similitude group is
$\mathcal H=\mathrm{GSO}(V)
 =(\mathrm{GL}_4\times F^\times)/\{(zI_4,z^{-2})\}$;
$(A,c)$ acts on $V$ as $c\bigwedge^2A$ and has multiplier
$\nu(A,c)=c^2\det A$. Put $\mathcal H^1=\mathrm{SO}(V)$.

Use the alternating form $J$ of this note. The old polarization is
$p=(e_1,e_2)$, $q=(-e_4,-e_3)$, and the Bessel polarization is
$p'=(e_1,e_3)$, $q'=(-e_4,e_2)$. Both have pairing matrix $I_2$.
Fix the convention
\[
 \Omega(n(B))\Phi(X)=\psi\!\left(\frac12\operatorname{tr}
       (\operatorname{Gram}(X)B)\right)\Phi(X),\qquad
 \Omega(m(A))\Phi(X)=|\det A|^3\Phi(XA).
\]
The character of the old upper maximal unipotent is the one fixed above:
$n_2(y)=1-yE_{12}+yE_{34}$ and $n'(x)=1+xE_{23}$ act through
$\psi(y+x)$. Indeed $n_2(y)$ has old Levi block
$\left(\begin{smallmatrix}1&-y\\0&1\end{smallmatrix}\right)$,
and $n'(x)$ has old Siegel block with $B_{22}=-x$.
The elementary Whittaker quotient map is therefore normalized by
\[
 \mathcal A\Phi(h)=\int_F
       \Phi\bigl(h^{-1}\alpha,h^{-1}(v_0+u\alpha)\bigr)\psi(u)\,du.
 \tag{\thesection.1}\label{eq:ss:1}
\]
The assertions of equivariance can be checked directly on the four root
subgroups. Formula \eqref{eq:ss:1} is the coordinate version of the local twisted
Jacquet computation in \cite[Proposition 7.4(i)]{GTShalika}, whose global unfolding is
\cite[Proposition 3.1]{GTShalika}.

\paragraph{Partial Fourier transform and the two constraints}
The change from the old polarization to the Bessel polarization can be
written, with the compatible self-dual measures, as
\[
 \Phi_{\mathrm{old}}(x,z)=\int_V\Phi(x,y)\psi(b(z,y))\,dy.
 \tag{\thesection.2}\label{eq:ss:2}
\]
Substituting \eqref{eq:ss:2} into \eqref{eq:ss:1} and integrating $u$ imposes
$b(\alpha,y)=-1$, and leaves the phase $\psi(b(v_0,y))$.
Any overall polarization constant is nonzero and independent of the
representation, the Mellin parameter, and its character twist.

In the Bessel polarization the subgroup
$(1+xE_{32})n_2(y)(1+zE_{14})$ has block
$\left(\begin{smallmatrix}-z&-y\\-y&x\end{smallmatrix}\right)$.
Thus $1+xE_{32}$ acts by $\psi(xQ(y))$ on the second variable.
For $a(t)=\operatorname{diag}(t,t,1,1)$, the Levi block is
$\operatorname{diag}(t,1)$ and the multiplier is $t$.
If $h\in\mathcal H$ has multiplier $t$, the joint Weil action is
\[
 \Omega(a(t),h)\Phi(x_1,x_2)
       =\Phi(th^{-1}x_1,h^{-1}x_2):
 \tag{\thesection.3}\label{eq:ss:3}
\]
the scalar $|t|^3$ from the Levi and $|t|^{-3}$ from the similitude
cancel. Consequently the subsequent integration in $x$ imposes
$Q(y)=0$ with coefficient $|t|$, since its phase is
$\psi(xt^{-1}Q(y))$.

This constraint can be justified by stable integration: on the affine
hyperplane $b(\alpha,y)=-1$ write
$y=-\beta+z+c\alpha$ with $z$ in the four-dimensional cross-block
space. The derivative of $Q(y)$ with respect to $c$ is $-1$.
Thus $Q$ is a submersion there, and integrating over successively larger
compact subgroups in $x$ gives the Gelfand--Leray measure on $Q(y)=0$.
There is no singular point and no factor of $2$, including at residual
characteristic two.

For $B\in M_2(F)$ let
$n(B)=\left(\begin{smallmatrix}I_2&B\\0&I_2\end{smallmatrix}\right)$.
The fiber just obtained is precisely
\[
 \{y:b(\alpha,y)=-1,\ Q(y)=0\}
      =\{\bigwedge^2 n(B)(-\beta): B\in M_2(F)\}.
 \tag{\thesection.4}\label{eq:ss:4}
\]
Moreover
\[
 b(v_0,\bigwedge^2n(B)(-\beta))=\operatorname{tr}B.
 \tag{\thesection.5}\label{eq:ss:5}
\]
This can be verified by expanding
\[
 \bigwedge^2n(B)\beta
 =\beta-b_{12}f_{13}+b_{11}f_{14}-b_{22}f_{23}
       +b_{21}f_{24}+\det B\,\alpha.
\]
The fiber measure in \eqref{eq:ss:4} is a fixed nonzero multiple of $dB$.

\paragraph{Unfolding the Shalika unipotent}
Let $S$ be a Shalika function on the irreducible $\mathrm{GL}_4$ representation
$\Pi$, with multiplier character $\omega$ and additive character
$\psi^{-1}$, and regard it as a function on $\mathcal H$ by
$S(A,c)=\omega(c)S(A)$. The inverse additive character is dictated by
pairing \eqref{eq:ss:1} with $S$: the kernel in \eqref{eq:ss:5} has character $\psi(\operatorname{tr}B)$.
Let $\Delta$ be the image of
\[
 k\longmapsto(\operatorname{diag}(k,k),\det(k)^{-1});
\]
it is $\mathrm{PGL}_2(F)$, not merely the image of $\mathrm{SL}_2(F)$.
The embedded Shalika group is $\Delta\ltimes N_{\mathrm{Sh}}$.

Let $W_{\Phi,S}$ denote the Whittaker function obtained by the local
analogue of Gan--Takeda Proposition 3.1, with \eqref{eq:ss:1}--\eqref{eq:ss:3} as its
normalizations. Then the unipotent unfolding \eqref{eq:ss:4}--\eqref{eq:ss:5} gives
\[
 Z(s,\chi,W_{\Phi,S})
 =C\int_{F^\times}\chi(t)|t|^{s-1/2}
    \int_{\Delta\backslash\mathcal H_t}
 S(h)\Phi(h^{-1}(t\alpha,-\beta))\,dh\,d^\times t,
 \tag{\thesection.6}\label{eq:ss:6}
\]
where $\mathcal H_t=\nu^{-1}(t)$, and $C\ne0$ depends only on the fixed
measure and polarization conventions. It is independent of $s$, $\chi$,
and $\Pi$. The crucial exponent is $s-1/2$, since the original
Novodvorsky exponent $s-3/2$ acquired exactly $|t|$ above.

Put $\mathcal H_0=\operatorname{Stab}_{\mathcal H^1}(\alpha,-\beta)$.
Its full group of $F$-points is
\[
 \mathcal H_0=
 \{(\operatorname{diag}(A,B),c):c\det A=c\det B=1\}/F^\times.
\]
It is $\mathrm{SO}(2,2)(F)$; it must not be replaced by
$\mathrm{SL}_2(F)\times\mathrm{SL}_2(F)$ without accounting for the
spinor-norm cosets. Nevertheless
\[
 \Delta\backslash\mathcal H_0\simeq\mathrm{SL}_2(F),
\]
with representative $(\operatorname{diag}(g,I_2),1)$, because left
multiplication by the diagonal element associated to $B^{-1}$ sends
$(\operatorname{diag}(A,B),c)$ to
$(\operatorname{diag}(B^{-1}A,I_2),1)$.

Choose $d_t=\operatorname{diag}(t,1)$ and
$h_t=(\operatorname{diag}(d_t,I_2),1)$. It sends
$(\alpha,-\beta)$ to $(t\alpha,-\beta)$ and normalizes $\mathcal H_0$.
Disintegrating \eqref{eq:ss:6} with $h=rh_tk$ yields
\[
 \boxed{
 Z(s,\chi,W_{\Phi,S})
 =C\int_{\mathcal H_0\backslash\mathcal H^1}
      \Phi(k^{-1}(\alpha,-\beta))\,
      \ell_{s,\chi}(R(k)S)\,dk,}
 \tag{\thesection.7}\label{eq:ss:7}
\]
where
\[
 \ell_{s,\chi}(S)=\int_{\mathrm{GL}_2(F)}
 S(\operatorname{diag}(g,I_2))\chi(\det g)|\det g|^{s-1/2}\,dg.
\]
Indeed the inner $r$-integral is the $\mathrm{SL}_2$ integral of
$S(\operatorname{diag}(g d_t,I_2)k)$; combining it with $d^\times t$
is Haar measure on $\mathrm{GL}_2$. Conjugation by $h_t$ preserves the
Haar measures on $\mathcal H^1$ and $\mathcal H_0$, so this disintegration
introduces no power of $|t|$.
The orbit is closed and nondegenerate. The restriction of a compactly
supported Schwartz function to it is compactly supported. Thus the outer
integral in \eqref{eq:ss:7} is compactly supported; for $\Re(s)$ sufficiently large
all remaining integrals converge, and the identity then continues
rationally in $q^{-s}$. The corresponding assertion for stable
unipotent integration follows first with compact truncations and then
from the submersion computation above.

\paragraph{The Weyl element and the central-character sign}
Let $w=\left(\begin{smallmatrix}0&I_2\\I_2&0\end{smallmatrix}\right)$,
$D=\operatorname{diag}(-1,1)$, and $h_0=\operatorname{diag}(D,D)w$.
Then $\det h_0=1$, $h_0^2=1$, and $\bigwedge^2h_0$ exchanges
$\alpha$ and $-\beta$. In the Bessel polarization $j_0=m(w_2)$,
so $\Omega(j_0)\Phi(x_1,x_2)=\Phi(x_2,x_1)$, with no Weil scalar.
Writing $F_\Phi(k)=\Phi(k^{-1}(\alpha,-\beta))$, one has
\[
 F_{\Omega(j_0)\Phi}(k)=F_\Phi(h_0^{-1}k).
 \tag{\thesection.8}\label{eq:ss:8}
\]
The functional equation of Lemma~\ref{lem:fj-full-scope} can be written entirely in
$\Pi$ as
\[
 \ell_{1-s,\omega^{-1}}(R(w)S)
       =\gamma(s,\Pi,\psi^{-1})\ell_{s,1}(S).
 \tag{\thesection.9}\label{eq:ss:9}
\]
To verify the transform in this formulation, put
$a(g)=\diag(g,I_2)$ and
$J_4=\left(\begin{smallmatrix}0&I_2\\-I_2&0\end{smallmatrix}\right)$.
The transpose-inverse form in
\cite[Proposition 3.3]{FJ}, extended in
Lemma~\ref{lem:fj-full-scope}, uses
$\widetilde S(x)=S(J_4\,{}^tx^{-1})$.
The same convention is recorded in \cite[\S3.1]{XueZhang}; its
local use here rests on the proved extension, including the Speh case.  The factorization
\[
 J_4\diag({}^tg^{-1},I_2)
 =\diag(-{}^tg^{-1},-{}^tg^{-1})\,a(-{}^tg)w
\]
and Shalika covariance give
$\widetilde S(a(g))=\omega(\det g)^{-1}S(a(-{}^tg)w)$.
For two-by-two matrices the substitution $g\mapsto-{}^tg$ preserves
both determinant and Haar measure.  Thus it gives exactly
\eqref{eq:ss:9}, with no additional sign.
Since $\det\phi_\Pi=\omega^2$, its right side is unchanged on replacing
$\psi^{-1}$ by $\psi$. On the other hand,
\[
 \ell_{1-s,\omega^{-1}}(R(h_0)S)
       =\omega(-1)\ell_{1-s,\omega^{-1}}(R(w)S).
 \tag{\thesection.10}\label{eq:ss:10}
\]
Combining \eqref{eq:ss:7}--\eqref{eq:ss:10} with theta equivariance and
$Z(1-s,D_0W)=Z(1-s,\omega^{-1},R(j_0)W)$ therefore gives
\[
 Z(1-s,D_0W)=\omega(-1)\gamma(s,\Pi,\psi)Z(s,W).
 \tag{\thesection.11}\label{eq:ss:11}
\]
The scalar $C$ cancels. Changing $Q$ to $-Q$ without also changing the Whittaker frame and
partial-Fourier signs is not a valid way of deleting $\omega(-1)$.
The theta representation and its spin parameter are identified below.

\paragraph{Descent of the constructed functions}
For generic $\Pi$ with its Shalika model,
\cite[Proposition 7.4 and Corollary 7.5]{GTShalika} give a
one-dimensional Whittaker Jacquet module for the big theta lift, and
\cite[Theorem 7.6]{GTShalika} gives a generic small quotient.
The surjection from big to small induces an isomorphism of their
one-dimensional Whittaker Jacquet modules. The Whittaker map used
above therefore factors through the small quotient. In this case no
equality of the big and small theta representations is needed.

For the nongeneric Speh representation, that generic-transfer theorem
is not used. Instead, the exact identity
$\Theta(\Pi\boxtimes\omega)=\theta(\Pi\boxtimes\omega)=\pi$
in \cite[Theorem 8.4(iii)]{GTShalika}, recalled in
Lemma~\ref{lem:comparison-coverage}, gives descent directly.
The Whittaker--Shalika Jacquet calculation itself applies to this
Shalika model by \cite[Proposition 7.4 and Corollary 7.5(i)]{GTShalika}.
In either case the nonzero image is the entire irreducible Whittaker
model, so the identity established on the $W_{\Phi,S}$ extends to
that model by linearity.

\paragraph{Matching the similitude convention and the spin parameter}
Gan--Takeda use matching inverse similitudes, whereas \eqref{eq:ss:3} uses matching
similitudes. This difference can be handled explicitly. Define
\[
 \iota(h)=\nu(h)^{-1}h\quad(h\in\mathcal H).
\]
It is an involutive automorphism, with $\nu(\iota(h))=\nu(h)^{-1}$.
In the presentation by pairs,
\[
 \iota(A,c)=(A,c^{-1}(\det A)^{-1}).
\]
The two Weil representations are related by
$\Omega_{\mathrm{common}}(g,h)=\Omega_{\mathrm{GT}}(g,\iota(h))$.
This can be verified directly from their similitude extension formulas;
on the symplectic and isometry subgroups the formulas coincide.

For $\Sigma=\Pi\boxtimes\omega$, the symplectic-similitude parameter
implies $\Pi^\vee\simeq\Pi\otimes(\omega^{-1}\circ\det)$, and therefore
\[
 \Sigma\circ\iota=\Pi^\vee\boxtimes\omega^{-1}=\Sigma^\vee.
\]
The integral above pairs $\Omega_{\mathrm{common}}$ with $\Sigma$, so
it realizes $\Theta_{\mathrm{common}}(\Sigma^\vee)$; after applying
$\iota$ this is precisely $\Theta_{\mathrm{GT}}(\Sigma)$.
Thus its generic small quotient has spin parameter $\phi_\Pi$, and
central character $\omega$. This convention change contributes no
additional scalar. The one-dimensional Whittaker argument above
justifies descent of the explicit integral to that quotient.

Consequently, for the exact $J$, $\psi(x+y)$, and $D_0$ used here,
the calculation establishes the comparison
\[
 \boxed{\gamma_{\mathrm{Nov}}(s,\pi,\psi)
       =\omega(-1)\gamma(s,\phi_\pi,\psi).}
\]
In particular the conductor exponents agree, while the constant root
numbers agree only after retaining the factor $\omega(-1)$.

\paragraph{Checks on the polarization formulas}
There are direct checks of the two normalization steps most susceptible
to sign errors. Under \eqref{eq:ss:1}, $n_2(y)$ replaces $u$ by $u-y$; the change of
variable gives the factor $\psi(y)$. The root $n'(x)$ multiplies the
integrand by $\psi(-xQ(v_0+u\alpha))=\psi(x)$. The other two old positive
root subgroups act trivially because $Q(\alpha)=b(\alpha,v_0)=0$.
Thus \eqref{eq:ss:1} has exactly the required character, not its variant with one
simple-root sign reversed.

Formula \eqref{eq:ss:3} also follows directly from \eqref{eq:ss:2}. In the old polarization,
$a(t)$ has Levi block $tI_2$, so its joint action is
$|t|^3\Phi_{\mathrm{old}}(th^{-1}x,th^{-1}z)$. Substitute \eqref{eq:ss:2}:
\[
 |t|^3\int_V\Phi(th^{-1}x,y)
       \psi(b(th^{-1}z,y))\,dy.
\]
Since $\nu(h)=t$, the phase is $\psi(b(z,hy))$. The substitution
$y'=hy$ has Jacobian $|\det_Vh|=|t|^3$, cancelling the displayed
prefactor and giving precisely \eqref{eq:ss:3}. Hence there is no hidden power of
$|t|$ in the partial Fourier transform.

Finally the comparison is nonzero. For any fixed generic $s$ choose
$S$ with $\ell_s(S)\ne0$, and choose a sufficiently small compact open
subgroup of $\mathcal H^1$ fixing $S$. A compactly supported function on
the orbit near its base point can then make the right side of \eqref{eq:ss:7} a
nonzero fixed multiple of $\ell_s(S)$. Such a function extends to a
Schwartz function on $V^2$, since the orbit is closed. This also proves
nonvanishing of the explicit Whittaker theta construction.

\paragraph{Definition of the Whittaker theta integral and stable Fubini}
For clarity, the explicit function used above is the following. For
$g\in\mathrm{GSp}_4(F)$ choose $h_g\in\mathcal H$ with
$\nu(h_g)=\mu(g)$, and set
\[
 W_{\Phi,S}(g)=
 \int_{\mathrm{Sh}^1\backslash\mathcal H^1}
 S_\Sigma(hh_g)
 \int_F \bigl[\Omega_{\mathrm{old}}(g,hh_g)\mathcal F_2\Phi\bigr]
       (\alpha,v_0+u\alpha)\psi(u)\,du\,dh.
 \tag{\thesection.12}\label{eq:ss:12}
\]
Here $\mathrm{Sh}^1=\Delta\ltimes N_{\mathrm{Sh}}$, $S_\Sigma(A,c)
=\omega(c)S(A)$, and $\mathcal F_2$ is \eqref{eq:ss:2}. The Shalika characters of
the two factors cancel. Replacement of $h_g$ by another choice is a
right change of variable in $h$, so \eqref{eq:ss:12} is independent of that choice.
For fixed $g$ the inner function is compactly supported modulo
$\mathrm{Sh}^1$, by the explicit orbit-map description underlying Gan--Takeda
Proposition 7.4(i), of which \eqref{eq:ss:1} is the coordinate realization. The integral is therefore
well defined. Its right $j_0$-equivariance is immediate from \eqref{eq:ss:12}.

One can also see this support directly.  In \eqref{eq:ss:1}, set
$x=h^{-1}\alpha$ and $z=h^{-1}v_0$.  Choose $u_0$ with
$\psi(u_0)\ne1$.  If $x$ is sufficiently small, uniform local
constancy of the Schwartz function makes its integrand invariant
under $u\mapsto u+u_0$, so the $u$-integral is zero.  Thus the first
vector is bounded away from zero as well as bounded above.  A nonzero
integrand requires $z+ux$ to belong to a fixed compact set.  Hence
the second vector modulo $Fx$ has a representative in that compact
set.  The constraints $Q(x)=b(x,z)=0$ and $Q(z)=-1$ are closed
on this region.  The resulting compact set of pairs modulo
$z\mapsto z+ux$ describes the quotient by the Whittaker--Shalika
stabilizer, giving the required compact support.  On compact ranges
of $g$, smoothness of the Weil representation gives only finitely
many Schwartz functions, so this support statement is uniform.

One can make the interchange with the opposite-root integral uniform.
A Schwartz function $\Phi$ is uniformly invariant under translations
of its second variable by a sufficiently small lattice. Its first
variable ranges in a fixed compact set on its support. Hence there is
an integer $M$ such that
\[
 \Phi(x_1,x_2+c x_1)=\Phi(x_1,x_2)\qquad(c\in\mathfrak p^M)
\]
for all $x_1,x_2$. After imposing $b(\alpha,y)=-1$, use the change
$y\mapsto y+ct\alpha$. It adds $c x_1$ to the actual second argument
$x_2=h^{-1}y$, where $x_1=th^{-1}\alpha$, while
\[
 t^{-1}Q(y+ct\alpha)=t^{-1}Q(y)-c,
 \qquad b(v_0,y+ct\alpha)=b(v_0,y).
\]
Thus the opposite-root integral vanishes pointwise for
$x\notin\mathfrak p^{-M}$, uniformly in $h$ and $t$.
Fourier inversion in the transverse $c$-coordinate is consequently
valid with a fixed compact truncation of $x$; it gives exactly the
$|t|$ coefficient and the fiber measure used in \eqref{eq:ss:6}.

To justify all reorderings, first restrict $t$ to a compact subset of
$F^\times$ and use this fixed compact truncation in $x$. Smoothness and
the compact-induction property give common compact supports modulo the
Shalika group for the remaining Whittaker kernels. After the fiber
calculation and Shalika unfolding, disintegration bounds the resulting
absolute integrals by finitely many absolutely convergent
Friedberg--Jacquet integrals when $\Re(s)$ is sufficiently large.
The Novodvorsky integral also converges absolutely in this half-plane.
Thus both sides have limits as the compact restriction on $t$ is removed;
rational continuation then proves the identity for all $s$. This argument does not treat a formal delta
function as an absolutely convergent integral over the whole field.

\paragraph{From the functional equation to the epsilon factor.}
The $L$-factor identity needed here is the independent theorem of
Takloo--Bighash \cite{TB}, in the full generic scope stated in
\cite[Proposition 4.3]{Loe}:
\[
 L_{\mathrm{Nov}}(s,\pi)=L(s,\phi_\pi)=L(s,\Pi).
\]
It also applies to the dual representation. Consequently
\eqref{eq:ss:11}, with the standard Godement--Jacquet factor of the
actual $\Pi$ supplied by Lemma~\ref{lem:fj-full-scope}, gives
\[
 \epsilon_{\mathrm{Nov}}(s,\pi,\psi)
       =\omega(-1)\epsilon(s,\phi_\pi,\psi).
\]
No assertion about a generic representation with different monodromy
is used, and the epsilon identity is not part of the cited $L$-factor
comparison.

The nonzero sign
$\omega(-1)$ is independent of $s$, so the conductor exponents agree.
\end{proof}

\begin{remark}[An independent calibration of the sign]
The short-root correction in the split-theta construction gives the
same factor $\omega(-1)$. It is invisible for square central character,
since a smooth character is a square exactly when its value at $-1$
is $1$. Thus the square-character comparison above agrees with the
present theorem, while the unsigned comparison would be incorrect
with the original $D_0$ when $\omega(-1)=-1$.
\end{remark}

\section{Assembly of the analytic newform theorem}\label{sec:assembly}
\begin{proof}[Proof of Theorem~\ref{thm:analytic-main}]
First apply Theorem~\ref{thm:seesaw-comparison}. Its proof uses the
explicit small split-theta construction, the square-center comparison,
and the normalized seesaw, including the exceptional Speh transfer.
It uses neither this assembly nor the $L=1$ Hecke theorem, and gives,
for every generic $\pi$,
\[
 n'_\pi=a(\phi_\pi),\qquad
 \varepsilon'_\pi=\omega(-1)\varepsilon(1/2,\phi_\pi,\psi).
\]
For $e=0$, apply the unramified twist of Roberts--Schmidt described
in Theorem~\ref{thm:unram}.  Suppose $e>0$.
Proposition~\ref{prop:somelevel} supplies a vector at some level,
and Theorem~\ref{thm:analytic-minimality} proves vanishing below
$n'_\pi$ and dimension at most one at that level.

If $L(s,\pi)=1$, parameter compatibility also gives
$L(s,\pi^\vee)=1$.  The independent conductor comparison and
Theorem~\ref{thm:conductor} exclude the boundary, and the interior
Hecke calculation in Theorem~\ref{thm:analytic-L1} gives the
normalized vector at level $n'_\pi$ and both integral identities.
If $L(s,\pi)\ne1$, Proposition~\ref{prop:coverage} gives two cases.
For a generic small split-theta lift, equations
\eqref{theta-first}--\eqref{theta-second} at $r=0$ and the
criterion in Theorem~\ref{thm:analytic-minimality} give the result.
For the Klingen-induced special family, the nonzero section in
Proposition~\ref{prop:klingen-section} and
Corollary~\ref{cor:klingen-integrals} give the result.
The latter case has conductor $2e+1$ and is essential to exhaustion.
The theta construction also applies to every generic small split-theta
lift whose spin factor is one.
Finally the higher-level upper bound was proved by filtering according
to the first nonzero translated torus row.  All statements of the
main theorem follow.
\end{proof}

\section{Supplementary diagnostics for the proposed transfer to \texorpdfstring{$\mathrm{GL}_4$}{GL4}}\label{sec:transfer-obstruction}

This supplementary section is independent of the proof of
Theorems~\ref{thm:analytic-main} and~\ref{thm:seesaw-comparison}.
The calculations below concern formulas in Section~8 of
Okazaki~\cite{Oka}, not the truth of the proposed newform theorem.
The Fourier transform studied here is an explicitly defined candidate
obtained by retaining the printed inverse-matrix argument and changing
its modulus.  It has not been identified with the actual Weil action
for the stated exterior-square embedding.  In particular, the
vanishing statements below are not counterexample representations.
They show why those elementary changes alone do not establish the
point evaluation used in Okazaki's equations \cite[(8.4)--(8.5)]{Oka}. The normalized seesaw in
Section~\ref{sec:seesaw} proves the local-factor comparison without
this explicit test-vector transfer; the diagnostics below are retained
to distinguish that proof from the failed point-evaluation argument.

Write $e=a(\omega)>0$, $m\geq 2e$, and $l=m-e$, and set
$a_l=\operatorname{diag}(\varpi^l,1,1)\in\mathrm{GL}_3(F)$.
For $z\in M_{3\times4}(F)$, let $\check z$ be its first three columns
and $z_4$ its fourth column.  The corrected support condition is
\begin{equation}\label{eq:corrected-transfer-kernel}
 \Phi_m(z)=\omega(\det\check z)\,
 \mathbf 1_{\mathrm{GL}_3(\mathfrak o)a_l}(\check z)\,
 \mathbf 1_{\mathfrak o^3}(z_4).
\end{equation}
Here the product is interpreted as zero off the displayed support.
The right coset $\mathrm{GL}_3(\mathfrak o)a_l$, rather than $a_l\mathrm{GL}_3(\mathfrak o)$ as printed in Okazaki \cite[\S8, p.~35]{Oka}, is required by the claimed first-column
valuation condition and by invariance under left multiplication by
$\mathrm{GL}_3(\mathfrak o)$.

There is a necessary correction to the similitude embedding in Okazaki \cite[\S8, p.~34]{Oka}.
For $h=\left(\begin{smallmatrix}g&s\\0&1\end{smallmatrix}\right)$,
the upper diagonal block of the exterior-square action is
$\det(g)w_3{}^tg^{-1}w_3$, not $w_3{}^tg^{-1}w_3$.
If one retains the printed inverse-matrix argument, Fourier
compatibility forces the following candidate moduli:
\begin{equation}\label{eq:corrected-Weil-moduli}
 \omega_{\rm Weil}(1,m(a))\Phi(z)
   =|\det a|^{-2}\Phi(a^{-1}z),\qquad
 \omega_{\rm Weil}(g,h)\Phi(z)
   =|\mu(g)|^{3}\omega_{\rm Weil}(1,h_1)\Phi(zg).
\end{equation}
These exponents are opposite to those printed in Okazaki \cite[\S8, p.~35]{Oka}.
For example, Fourier transformation of $\Phi(a^{-1}z)$ introduces
$|\det a|^4$ on $M_{3\times4}$; compatibility with the Weyl relation
forces a scalar exponent $k$ to satisfy $k+4=-k$, so $k=-2$.
Trivial action of the simultaneous central scalar then forces the
similitude exponent $+3$.  However, this does not determine the
correct argument of the genuine Weil operator.  In particular,
replacing $a^{-1}z$ by ${}^ta z$ changes the required Levi modulus to
$|\det a|^2$.  The embedding, the action on $X^+$, and the similitude
extension must be derived together.

The retained-argument candidate also fails a stronger covariance that
would directly imply invariance under the full compact groups:
\[
 \omega_{\rm Weil}(g',k)\Phi_m\otimes\pi(g')W
     =\Phi_m\otimes W,\qquad
 k\in K_1(m),\quad g'\in K_1(m;e),\quad\det k=\mu(g').
\]
This is stronger than \cite[(8.1), p.~36]{Oka}, whose stated domain is
$k\in K_1(m)\cap\mathrm{SL}_4$ and
$g'\in K_1(m;e)^1$.  The following test is outside that restricted
domain and is not a counterexample to Okazaki's equation \cite[(8.1)]{Oka} with its literal quantifiers.
Take $u\in\mathfrak o^\times$ with $\omega(u)\ne1$,
$k=\operatorname{diag}(u,1,1,1)\in K_1(m)\subset\mathrm{GL}_4(F)$,
and $g'=\operatorname{diag}(u,u,1,1)\in K_1(m;e)$.
With Okazaki's printed choice of dividing the upper orthogonal block by the common similitude \cite[\S8, p.~35]{Oka}, the orthogonal Levi parameter is
$a_0=\operatorname{diag}(u,1,1)$.  The candidate action is therefore
\[
 \Phi_m(a_0^{-1}zg')=\omega(u)\Phi_m(z).
\]
The support is preserved, the first-three-column determinant gains
$u^{-1}u^2=u$, and all modulus factors are one.
But $\pi(g')W=W$, while $\det k=\mu(g')=u\ne1$.
Thus the stronger full-compact product invariance fails.  This is a direct obstruction to using the
retained-argument formulas for the proposed transfer; it does not
rule out a different consistent Weil realization.

Conversely, changing the Levi argument to ${}^ta z$ and dividing the
lower orthogonal block by the common similitude repairs this particular
unit calculation, but does not repair the transfer.  At the stated
evaluation point $z_0$, the element $a=1+xE_{12}$ then changes the
second row to $\varepsilon_{-2}+x\varepsilon_2$; this corresponds to
a lower, rather than upper, symplectic root.  Thus the required upper
unipotent Whittaker covariance is no longer obtained from Okazaki's printed functional \cite[\S8, pp.~35--36]{Oka}.  A complete replacement must derive the polarization,
exterior-square action, evaluation orbit, and intertwining functional
together.  Neither candidate is asserted to be such a replacement.

To state the resulting obstruction without an ambiguity in the Fourier
convention, use the alternating form
\[
 B(y,x)=y_1x_4+y_2x_3-y_3x_2-y_4x_1
 \quad (x,y\in F^4),
\]
and choose the self-dual additive Haar measure, so
$\operatorname{vol}(\mathfrak o)=1$.  Thus $\psi$ is trivial on
$\mathfrak o$ and nontrivial on $\varpi^{-1}\mathfrak o$.
Set
\[
 J_m=\begin{pmatrix}
 0&0&1&0\\0&0&0&-1\\\varpi^m&0&0&0\\0&-\varpi^m&0&0
 \end{pmatrix},\qquad
 z_0=\begin{pmatrix}0&1&0&0\\0&0&1&0\\0&0&0&1\end{pmatrix}.
\]
For row vectors $y_1,y_2,y_3$, define the candidate partial Fourier
transform suggested by retaining the arguments of the displayed
decomposition in Okazaki \cite[p.~38]{Oka} by
\begin{equation}\label{eq:corrected-partial-Fourier}
 \Phi_m^c\!\begin{pmatrix}y_1\\y_2\\y_3\end{pmatrix}
 =q^{-m}\int_{F^4}\int_{F^4}
  \Phi_m\!\begin{pmatrix}x_1J_m\\x_2J_m\\
                          \varpi^{-m}y_3J_m\end{pmatrix}
  \psi\bigl(-B(y_1,x_1)-B(y_2,x_2)\bigr)\,dx_1\,dx_2.
\end{equation}
Within this candidate, the prefactor $q^{-m}$ follows from
$|\varpi^m|^3|\varpi^m|^{-2}=q^{-m}$ in the diagonal part of that
decomposition.  In the unramified case its first two Fourier transforms
each introduce $q^m$, yielding $q^m$ times the characteristic function
printed in Okazaki's Lemma~8.2(i) \cite[Lemma~8.2(i)]{Oka}.  This is a computation for the stated candidate,
not an identification of that candidate with the genuine Weil action.

\begin{lemma}[Vanishing at the proposed calibration point]
With \eqref{eq:corrected-transfer-kernel} and
\eqref{eq:corrected-partial-Fourier}, if $e>0$, then
\[
                         \Phi_m^c(z_0)=0.
\]
More explicitly,
\begin{equation}\label{eq:rank-one-matrix-Gauss-integral}
 \Phi_m^c(z_0)
 =q^{3m-2l}\omega(\varpi^l)
  \int_{\substack{A,D,c,f\in\mathfrak o\\Af-cD\in\mathfrak o^\times}}
       \omega(Af-cD)\psi(-\varpi^{-e}A)\,dA\,dD\,dc\,df
 =0.
\end{equation}
\end{lemma}

\begin{proof}
At $z_0$ the third row in the integrand is
$\varpi^{-m}(0,0,0,1)J_m=(0,-1,0,0)$.
Put
\[
 v_1=x_1J_m=(a,b,c,u),\qquad
 v_2=x_2J_m=(d,h,f,v).
\]
Since $|\det J_m|=q^{-2m}$, the two changes of variables introduce
$q^{4m}$.  Including the prefactor in
\eqref{eq:corrected-partial-Fourier} gives $q^{3m}$.
The support condition becomes
\[
 a,d\in\varpi^l\mathfrak o,\quad b,c,h,f,u,v\in\mathfrak o,
 \quad af-cd\in\varpi^l\mathfrak o^\times.
\]
Indeed the determinant of the first three columns is
\[
 \det\begin{pmatrix}a&b&c\\d&h&f\\0&-1&0\end{pmatrix}=af-cd.
\]
The additive character in \eqref{eq:corrected-partial-Fourier} is
$\psi(-\varpi^{-m}a-v)$, since
$B((0,1,0,0),x_1)=\varpi^{-m}a$ and
$B((0,0,1,0),x_2)=v$.
The integrals in $b,h,u,v$ are therefore all one.
Substituting $a=\varpi^l A$, $d=\varpi^l D$ gives
\eqref{eq:rank-one-matrix-Gauss-integral}.

Choose $t\in\mathfrak o^\times$ with $\omega(t)\ne1$, which exists
because $e>0$.  The measure-preserving substitution
$(D,f)\mapsto(tD,tf)$ preserves the integration domain and the additive
character, but multiplies $\omega(Af-cD)$ by $\omega(t)$.
The integral equals $\omega(t)$ times itself and hence is zero.
\end{proof}

Changing the Fourier sign or replacing $\omega$ by $\omega^{-1}$ does
not remove this obstruction.  The corresponding calculation with the
ordinary dot-product Fourier convention places the additive phase on
the other row; scaling the unphased row gives the same vanishing.

In contrast, the Gauss sum $G(\omega,1)$ in Okazaki's Lemma~8.3 \cite[Lemma~8.3]{Oka} is
nonzero for a character of exact conductor $e$.  Consequently a finite
constant $c_m$ cannot satisfy the proposed identity
$c_m\Phi_m^c(z_0)=G(\omega,1)$ for this candidate transform.
This does not prove that the full theta integral vanishes.  Its
integrand can be nonzero at points $z_0g$ with $g\ne1$.  A possible
repair would evaluate those terms and replace the point-evaluation
collapse in Okazaki's equation \cite[(8.4)]{Oka} by an independently proved integral identity.  No such
identity is asserted for this candidate transfer. The independent
normalized seesaw comparison in Section~\ref{sec:seesaw} supplies
what this test-vector argument does not.

\subsection{A sign that a complete transfer must retain}
There is also an elementary sign issue in the use of Okazaki's Corollary~6.9 \cite[Corollary~6.9]{Oka} in his transfer argument \cite[\S8]{Oka}.
If $C=\D_mW$ and $C^-=R(j'(\varpi^e))C$, then
\[
 (j'(\varpi^e))^2=\operatorname{diag}(1,-1,-1,1),\qquad
 C^-(j'(\varpi^e))=\omega(-1)^{-1}C(1).
\]
The second equality is the right compact character of $C$, read at
entry $33$.  It is not generally $C(1)$ as used in Okazaki's proof of Corollary~6.9 \cite[proof of Corollary~6.9, p.~28]{Oka}.
Thus the subsequent Gauss calculation must retain this sign.
This observation alone does not determine the sign of the full
$\mathrm{GL}_4$ transfer: that also depends on a consistently derived
Weil action and Whittaker functional.

\subsection{Failure of the asserted localization of the transformed kernel}

There is a further obstruction to retaining the printed argument for
this candidate transform.
This concerns Okazaki's assertion immediately before equation~(8.4) \cite[(8.4), p.~39]{Oka} that the
transformed kernel vanishes outside
$B^1\operatorname{Int}(a_{-e})K(l)^1$.
For the computation below it is convenient to normalize the determinant
weight by replacing $\omega(\det\check z)$ with
$\omega(\varpi^{-l}\det\check z)$ in
\eqref{eq:corrected-transfer-kernel}; write $\widetilde\Phi_m$ for
this kernel and $\widetilde\Phi_m^c$ for its transform.
Thus $\Phi_m^c=\omega(\varpi^l)\widetilde\Phi_m^c$.

\begin{lemma}[Nonzero transformed kernel outside the asserted region]
Let $e>0$, $m=2e$, and $l=e$.  Put
\[
 w_2^\natural=\operatorname{diag}(w_2,w_2),\quad
 w_2=\begin{pmatrix}0&1\\1&0\end{pmatrix},\quad
 n_2(x)=1-xE_{12}+xE_{34},
\]
and
\[
 g=t(\varpi^{-e},\varpi^e)w_2^\natural n_2(1),\qquad
 t(\alpha,\beta)
 =\operatorname{diag}(\alpha,\beta,\beta^{-1},\alpha^{-1}).
\]
Then
\[
 g\notin B^1\operatorname{Int}(a_{-e})K(e)^1,
 \qquad
 \widetilde\Phi_{2e}^c(z_0g)
       =q^{3e}G(\omega,1)^2\ne0,
\]
where $a_{-e}=\operatorname{diag}(\varpi^{-e},\varpi^{-e},1,1)$
and $G(\omega,1)=\int_{\mathfrak o^\times}
\omega(u)\psi(\varpi^{-e}u)\,du$.
\end{lemma}

\begin{proof}
Direct multiplication gives
\[
 z_0g=
 \begin{pmatrix}
 \varpi^e&-\varpi^e&0&0\\
 0&0&0&\varpi^{-e}\\
 0&0&\varpi^e&\varpi^e
 \end{pmatrix}.
\]
Make the same changes of variables as in
\eqref{eq:rank-one-matrix-Gauss-integral}.  After dividing the first
column by $\varpi^e$, the third row in the determinant is
$(1,-\varpi^e,0)$.  The two variable rows are $(A,b,c)$ and
$(D,h,f)$, and the phase is
$\psi(A+\varpi^{-e}b+\varpi^{-e}f)$.
The fourth-column integrals are one.  The substitutions
$B=b+\varpi^e A$ and $H=h+\varpi^e D$ give
\[
 \widetilde\Phi_{2e}^c(z_0g)
 =q^{4e}
 \int_{\mathrm{GL}_2(\mathfrak o)}
       \omega(\det M)\psi(\varpi^{-e}\operatorname{tr}M)\,dM.
\]
For completeness, the last integral is $q^{-e}G(\omega,1)^2$.
On the locus where $M_{11}$ is a unit, use
$M_{22}'=M_{22}-M_{12}M_{21}/M_{11}$; integration in the two
off-diagonal entries contributes $q^{-e}$ and the two diagonal
integrals give $G(\omega,1)^2$.
On the complementary locus, invertibility forces $M_{12}$ to be a
unit.  Parametrize $M_{21}$ by the determinant.  Its determinant
character then averages to zero, since the additive phase does not
depend on $M_{21}$.  This proves the stated value and nonvanishing.

To check the assertion about the double coset, set
$g_0=w_2^\natural n_2(1)$.  It commutes with $a_{-e}$, so
$g_0\in B^1\operatorname{Int}(a_{-e})K(e)^1$ would imply
$g_0\in B^1K(e)^1$.
For an upper triangular symplectic matrix $b$, write the second and
third diagonal entries as $\beta$ and $\beta^{-1}$.  The
$(2,1)$ entry of $bg_0$ is $\beta$, while its $(3,3)$ and
$(3,4)$ entries differ by $\beta^{-1}$.
Membership in $K(e)^1$ would therefore require simultaneously
$\beta\in\varpi^e\mathfrak o$ and
$\beta^{-1}\in\mathfrak o$, which is impossible for $e>0$.
Left multiplication by the torus element defining $g$ does not
change this conclusion.
\end{proof}

This is a counterexample to applying the stated support localization
to this candidate transform, not a counterexample to the newform theorem.
Contributions from these
additional cells could still cancel after multiplication by a
Whittaker function and integration.  Such a cancellation requires an
argument beyond the localization asserted by Okazaki \cite[\S8, preceding (8.4)]{Oka}.

In fact the particular point just exhibited is annihilated by every
co-quasi-paramodular Whittaker function $D$ of level $2e$.
Put $p=\varpi^e$.  Direct conjugation gives
\[
 g^{-1}(-E_{12}+E_{34})g=
 \begin{pmatrix}
 -p^2&p^2&0&0\\-p^2&p^2&0&0\\
 0&0&-p^2&-p^2\\0&0&p^2&p^2
 \end{pmatrix}.
\]
Consequently $g^{-1}n_2(u)g\in K^c(2e;e)$ with its $(3,3)$
entry in $1+\mathfrak p^e$ for every $u\in\mathfrak p^{-e}$.
The compact character of $D$ is trivial on these elements, whereas
$D(n_2(u)g)=\psi(u)D(g)$.  Choosing $u$ with $\psi(u)\ne1$ gives
$D(g)=0$.  Thus this example disproves kernel localization but does
not itself obstruct a localization or cancellation argument for the
product $\widetilde\Phi_m^c(z_0g)D(g)$.

\section{Conclusions and the remaining oldform problem}\label{sec:conclusions}
The split-theta and Klingen constructions, the $L=1$ Hecke theorem,
analytic minimal-level uniqueness, and the normalized comparison on
the exact transfer, including its Speh case, prove the following
assertions for every
irreducible admissible generic representation with arbitrary smooth
central character:
\[
 m_\pi=a(\phi_\pi),\qquad \dim V_\pi(m_\pi)=1,
 \qquad \varepsilon'_\pi=\omega_\pi(-1)
                     \varepsilon(1/2,\phi_\pi,\psi).
\]
The normalized newvector satisfies
\[
 \Xi(s,W_\pi)=L(s,\phi_\pi),\qquad
 \Xi(s,\D_{m_\pi}W_\pi)
   =q^e\omega_\pi(-1)\varepsilon(1/2,\phi_\pi,\psi)
                       L(s,\phi_\pi^\vee).
\]
Equivalently, $\D_m^{\rm std}=\omega_\pi(-1)\D_m$ yields the
usual parameter epsilon factor. These operators remain involutive
between the two models, since $\omega_\pi(-1)^2=1$.

The exact ramified-central-character oldform dimensions and a complete
basis theorem are a further problem. The upper bound proved here,
$\dim V_\pi(n_\pi+d)\le(d+1)(d+2)/2$ for $e>0$, does not establish
the full analogue of Roberts--Schmidt's Oldforms Principle. Neither
the normalized seesaw nor the corrected local-factor comparison is
claimed to prove that further statement. The explicit
$\operatorname{GL}_4$ test-vector calculation examined in the preceding
section remains defective, but is not a dependency of the proved
newform or local-factor results.

\section*{Acknowledgements}
\addcontentsline{toc}{section}{Acknowledgements}
The author is partially supported by a collaboration grant (Award number
MPS-TSM-00007873) from the Simons Foundation. We thank David Loeffler,
Dipendra Prasad, and Ralf Schmidt for useful conversations. The bulk of
this work was done with assistance from ChatGPT 6 Astra which also did the
majority of the writing. Access to ChatGPT 6 Astra was provided through
OpenAI's ChatGPT for Academic Researchers program via Julius Ross, whom
the author thanks.

\bigskip
\noindent{\small\scshape\authoraddress}\par
\smallskip
\noindent\textit{Email address}: \href{mailto:\authoremail}{\texttt{\authoremail}}

\end{document}